%% file: paper.tex
\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array,longtable,xcolor}
\usepackage[T1]{fontenc}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,urlcolor=blue!50!black,citecolor=blue!50!black}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\spn}{span}

\DeclareMathOperator{\gr}{graph}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Cg}{Cg}
\DeclareMathOperator{\FC}{FC}
\DeclareMathOperator{\Sub}{Sub}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\diag}{diag}

\newcommand{\cc}{\mathrel{\mathsf C}}
\newcommand{\HilbLat}{\mathcal L}
\newcommand{\CL}{\mathcal L}
\newcommand{\bigperp}{\mathop{\bigoplus}}

\newcommand{\hh}[1]{\widehat{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title{Orthomodular Lattices without Countably Complete Embeddings:\\
Orbit Obstructions, Principal Quotients, and Specialization of Finite--Cofinite Lattices}
\author{Joaquim Reizi Higuchi\\
\small Graduate School, Program in Natural Sciences, The Open University of Japan\\
\small \href{https://orcid.org/0009-0006-1392-3770}{ORCID: 0009-0006-1392-3770}}
\date{24 December 2026 --- integrated private draft v0.1.1}
\begin{document}
\maketitle
\begin{abstract}
We assemble a unified account of the negative answers to the orthomodular-lattice parts of Harding and Wang's Problems 1 and 2. The central obstruction is an actual countable join in a target: a finite-term witness and a countable orbit under Sasaki projections force a nonzero source element to vanish. A three-generated, countably infinite reduced-product lattice realizes these hypotheses. It also arises as a principal quotient of a three-generated real or complex Hilbert sublattice, with a sharp generator bound. A separate family of modular finite--cofinite lattices shows that finite-generation locality of Hilbert embeddability does not ensure even abstract countably complete embeddability. We place block-constant maps, norm means, actual-witness relocation, and specialization criteria in a common framework. For affine diagonal forms over the rational function field the criterion is exact; more general tail cones and mixed rational contact provide obstructions under explicitly stated hypotheses. Complete classical, nonclassical geometric, and abstract orthomodular targets are carefully distinguished. This is a synthesis of previously disclosed proofs, not a claim of additional general classification.
\end{abstract}
\tableofcontents
\section{Introduction and statement of scope}
Harding and Wang formulate the embedding of orthomodular lattices (OMLs) into complete and countably complete OMLs as Problems 1 and 2 \cite{bstar-hardingwang}. Their formulations concerning orthomodular posets are not assertions addressed here. Throughout, an embedding preserves only bounded finitary ortholattice operations, and is injective. The distinction between existence of a completion by a specified construction, preservation of old infinite suprema, and existence of an arbitrary embedding is essential.
Earlier work on completion includes \cite{bstar-adams,bstar-bruns,bstar-amemiya}. An incomplete pre-Hilbert space can have a nonorthomodular lattice of cuts even when its finite--cofinite lattice embeds in the ordinary Hilbert completion. The obstruction addressed here excludes every abstract countably complete OML target, not merely modular ones or a selected completion. Continuous geometry \cite{bstar-kaplansky} and Soler's theorem \cite{bstar-soler} concern substantially more specialized target structures.
\subsection*{Architecture of the results}
There are two source mechanisms, connected by the same target-side discipline. The first realizes countably many inequalities using a cofinite quotient of finite-dimensional factors. The second retains an ordered-field inner product and uses its finite-dimensional geometry to force contradictory properties of ambient countable joins. The following distinctions prevent transfer of a stronger claim from the wrong source.
\begin{center}
\small\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\textwidth}>{\raggedright\arraybackslash}p{.34\textwidth}>{\raggedright\arraybackslash}p{.31\textwidth}@{}}
\toprule
Source & Obstruction or characterization & Scope \\ \midrule
Three-generated quotient & One countable Sasaki orbit & Arbitrary abstract $\sigma$-complete OML \\
Principal Hilbert quotient & Finite-dimensional ideal generated by one line & Real and complex source, three generators \\
$B_*$ and diagonal examples & Block and norm constraints & All finitely generated pieces may have finite-dimensional real models \\
General $\FC(V)$ & Positive real specialization and stable means & Full equivalence only under explicit finite-control or special-family hypotheses \\
Nonclassical orthomodular space & Complete geometric target without a unit frame & Not equivalent to classical Hilbert embeddability \\
\bottomrule
\end{tabular}
\end{center}
The orbit construction is based on \cite{arxiv-main,src-core}; the principal quotient on \cite{src-principal}; the block and specialization framework on \cite{src-bstar,src-fc}; the diagonal refinements on \cite{src-affine,src-bank,src-tail,src-anti,src-mixed}. Sections are organized by mathematical dependencies and use local notation explicitly rather than identifying the different example spaces. The source crosswalk at the end records the scope of each contribution. No claim of priority relative to all subsequent literature is made.
\part{The orbit obstruction and its principal realization}
\input{sections/01-foundation}

\input{sections/02-orbit}

\input{sections/03-construction}

\input{sections/05-principal}

\input{sections/04-ambient}

\part{Finite--cofinite lattices and the target hierarchy}
Throughout the finite--cofinite and specialization sections all scalar fields have characteristic zero, unless explicitly stated otherwise. The subsequent sources differ from the reduced product: they are modular and admit a finite-coordinate chart for every finite tuple. We first isolate that chart construction and the block obstruction, then separate the geometric target classes from the abstract mean method.
\input{sections/06-fc-foundation}

\input{sections/07-block}

\input{sections/08-classical}

\input{sections/09-geometry}

\input{sections/10-mean}

\input{sections/11-separation}

\input{sections/12-keller}
\part{Diagonal norm families and explicit obstructions}
The preceding finite-control results do not classify all positive forms. Diagonal families permit additional exact arithmetic constructions. We distinguish the affine classification, a concrete example without a stable equal-norm bank, and finite-dimensional coefficient-cone refinements.
\input{sections/14-affine}
\input{sections/15-bank}

\input{sections/16-tail}
\input{sections/17-anti}

\input{sections/18-mixed}

\section{Conclusions and remaining questions}
The existence statements refute the general bounded-embedding assertions in Problems 1 and 2 for OMLs. There is no assumption of preservation of existing countable joins. The principal quotient does not require a principal congruence to be preserved by a containing Hilbert lattice beyond the exact restriction proved in its section. In contrast with the three-generated example, the locally embeddable modular examples do not permit a finite-generation obstruction.
For arbitrary $\FC(V)$ the conditions of the specialization, stable norm and witness statements must not be dropped. In particular, simultaneous positivity for a fixed finite test is not a compactness theorem for all real field embeddings, and no general positivity criterion without finite control is established. The distinction between classical and arbitrary geometric or abstract targets remains substantive. Arbitrary same-representation doubling and a general criterion for higher-degree diagonal families are not resolved by the affine or mixed rational-contact results.
\appendix
\input{sections/13-constant}

\section{Provenance and crosswalk}
This integrated draft retains the mathematical proofs from the following author-published sources in reorganized form. Source theorem numbers cited as such refer to the indicated source, not to the numbering in this manuscript. The foundational references include Bruns--Harding and Harding--Wang. The manuscript has not undergone a new independent proof audit or external peer review. Computations, earlier scoped formal checks and their evidence are not substituted for a complete proof in any of these sections.
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.34\textwidth}>{\raggedright\arraybackslash}p{.26\textwidth}>{\raggedright\arraybackslash}p{.32\textwidth}@{}}
\toprule Source & Record & Integrated subject \\ \midrule
arXiv and J3.1 & \cite{arxiv-main,src-core} & Finitary orbit, explicit quotient, ambient joins \\
Principal quotient & \cite{src-principal} & Three generators, least number, ideal equality\\
$B_*$ & \cite{src-bstar} & Block-constant maps, locality, stable norms\\
Integrated $\FC(V)$ & \cite{src-fc} & Classical and nonclassical targets, abstract means and finite control\\
Affine classification & \cite{src-affine} & All field orderings\\
Bank-free example & \cite{src-bank} & Explicit obstructions and local models\\
Tail cone & \cite{src-tail} & Finite extraction and boundary cases\\
Antipodal norm values & \cite{src-anti} & Separation of real zeros and contact\\
Mixed rational contact & \cite{src-mixed} & Two-head example and mixed conditions\\
\bottomrule
\end{tabular}
\end{center}

\input{bibliography}
\end{document}

%% file: sections/01-foundation.tex
\section{Preliminaries and notation}\label{core:sec:definitions}
An \emph{orthomodular lattice} (OML) is a bounded lattice with an
order-reversing involution $x\mapsto x'$ satisfying
$x\wedge x'=0$, $x\vee x'=1$, and
\begin{equation}\label{core:eq:om}
            x\le y\quad\Longrightarrow\quad y=x\vee(y\wedge x').
\end{equation}
De Morgan identities follow from the order-reversing involution.
Elements $x,y$ are orthogonal when $x\le y'$, equivalently $y\le x'$.
A homomorphism preserves the five operations above and therefore all
finite terms, by structural induction. It is order-preserving because
$x\le y$ means $x=x\wedge y$.

We call an OML \emph{$\sigma$-complete} if every countable subset has a
supremum. Lemma~\ref{core:lem:orthogonal-sigma} also covers the convention
requiring only countable pairwise orthogonal suprema.
A \emph{complete} OML has suprema and infima of all subsets.
All carriers are sets; no relationship between the cardinalities of
source and target is prescribed.

The \emph{Sasaki projection} is the finite term
$\pi_b(x)=b\wedge(b'\vee x)$. Composition is read from right to left.
A word $w=s_k\cdots s_1$ on parameters $S$ acts as
$w(x)=\pi_{s_k}\cdots\pi_{s_1}(x)$; the empty word acts identically.

\begin{lemma}\label{core:lem:orthogonal-sigma}
Countable pairwise orthogonal suprema in an OML imply all countable suprema.
\end{lemma}
\begin{proof}
Given $x_0,x_1,\ldots$, put $c_n=x_0\vee\cdots\vee x_n$,
$d_0=c_0$, and $d_n=c_n\wedge c_{n-1}'$ for $n\ge1$.
Orthomodularity gives $c_n=c_{n-1}\vee d_n$ and, inductively,
$c_n=\bigvee_{i\le n}d_i$.
For $m<n$, $d_m\le c_{n-1}$ and $d_n\le c_{n-1}'$, so the $d_n$
are pairwise orthogonal.
Let $d=\bigvee_n d_n$. Every $c_n$ and $x_n$ lies below $d$.
Every upper bound of the $x_n$ bounds all $c_n$ and $d_n$, hence is
above $d$. Thus $d$ is the original sequence's supremum.
Zeros may be removed if the orthogonal-family convention excludes them.
Empty and finite cases use $0$ and finite joins.
\end{proof}

%% file: sections/02-orbit.tex
\section{A local obstruction to complete embeddings}\label{core:sec:obstruction}\label{core:sec:finite}
The following criterion separates the target argument from the source
construction. Its hypotheses are a finite-term identity and a family of
fixed-word inequalities. The only infinitary requirement is the existence
of one supremum in the target.

\begin{theorem}[Orbit obstruction]\label{core:thm:obstruction}
Let $L$ be generated as a bounded OML by a finite or countable set $S$.
Suppose $a,t,X\in L$ satisfy
\begin{equation}\label{core:eq:source-identities}
 a\ne0,\qquad \pi_a\pi_X(t)=a,\qquad
 w(t)\le a'\quad(w\in S^*).
\end{equation}
Put $O=\{w(t):w\in S^*\}$. For every homomorphism $f:L\to C$
into an arbitrary OML, existence of $c=\bigvee_C f[O]$ implies $f(a)=0$.
No such map into a $\sigma$-complete OML is injective.
\end{theorem}

We prove the criterion after establishing two facts about Sasaki
projections: they preserve any supremum that exists, and projection
stability implies compatibility. Finite closure of a commutant then
passes compatibility from the generators to all finite terms.

\subsection{Sasaki adjunction and existing suprema}
\begin{lemma}\label{core:lem:dual}
In any OML,
\begin{align}
 z\le b&\ \Longrightarrow\ b\wedge(b'\vee z)=z,\label{core:eq:dual}\\
 b'\vee x&=b'\vee\pi_b(x).\label{core:eq:E}
\end{align}
\end{lemma}
\begin{proof}
If $z\le b$, apply~\eqref{core:eq:om} to $b'\le z'$ to obtain
$z'=b'\vee(z'\wedge b)$. Taking complements gives~\eqref{core:eq:dual}.
Applying~\eqref{core:eq:om} to $b'\le b'\vee x$ gives
$b'\vee x=b'\vee((b'\vee x)\wedge b)=b'\vee\pi_b(x)$.
\end{proof}

\begin{lemma}[Adjunction and existing suprema]\label{core:lem:adjunction}
For arbitrary $b,x,y$ in an OML,
\begin{equation}\label{core:eq:adjunction}
       \pi_b(x)\le y\quad\Longleftrightarrow\quad
       x\le b'\vee(b\wedge y).
\end{equation}
If $Y$ has an actual supremum $j$, then $\pi_b[Y]$ has a supremum and
\begin{equation}\label{core:eq:sup}
                       \pi_b(j)=\bigvee_{y\in Y}\pi_b(y).
\end{equation}
\end{lemma}
\begin{proof}
If $\pi_b(x)\le y$, then $\pi_b(x)\le b\wedge y$.
Equation~\eqref{core:eq:E} gives
$x\le b'\vee x=b'\vee\pi_b(x)\le b'\vee(b\wedge y)$.
Conversely, $x\le b'\vee(b\wedge y)$ and monotonicity give
\[
 \pi_b(x)\le b\wedge\bigl(b'\vee(b\wedge y)\bigr)=b\wedge y\le y,
\]
where~\eqref{core:eq:dual} applies to $b\wedge y\le b$.
Monotonicity makes $\pi_b(j)$ an upper bound for the image family.
Any upper bound $v$ of that family, by adjunction, makes
$b'\vee(b\wedge v)$ an upper bound for $Y$.
The leastness of $j$ and adjunction give $\pi_b(j)\le v$.
This proves existence and leastness of the image supremum without
an infinite distributive law.
\end{proof}

\subsection{Compatibility and its finite closure}
\begin{lemma}[Projection stability and compatibility]\label{core:lem:compatibility}
If $\pi_s(c)\le c$, then
\begin{equation}\label{core:eq:compat}
 c=(c\wedge s)\vee(c\wedge s'),\qquad
 s=(s\wedge c)\vee(s\wedge c').
\end{equation}
Conversely, the first decomposition gives $\pi_s(c)=s\wedge c$.
\end{lemma}
\begin{proof}
Put $u=\pi_s(c)$. We have $s\wedge c\le u$, while the hypothesis
gives $u\le s\wedge c$; hence $u=s\wedge c$.
Adjunction gives $c\le s'\vee u$.
Orthomodularity gives $c=u\vee v$, where $v=c\wedge u'$.
Since $s'\le u'$, equation~\eqref{core:eq:dual} gives
$v\le u'\wedge(u\vee s')=s'$.
The reverse inequality $c\wedge s'\le c\wedge u'=v$ gives
$v=c\wedge s'$.

Write $s=u\vee w$ with $w=s\wedge u'$.
Since $v\le s'$, we have $w\le s\le v'$ and thus
$w\le u'\wedge v'=(u\vee v)'=c'$.
Also $s\wedge c'\le s\wedge u'=w$, so $w=s\wedge c'$.
This proves symmetry.
For the converse, the first decomposition gives
$s'\vee c=s'\vee(s\wedge c)$, and~\eqref{core:eq:dual} gives
$\pi_s(c)=s\wedge c$.
\end{proof}

Write $x\cc c$ for these symmetric compatibility decompositions.

\begin{lemma}[Finite closure of a commutant]\label{core:lem:commutant}
For fixed $c$, the elements compatible with $c$ form a bounded
subOML. If $x\cc c$, then $\pi_x(c)=x\wedge c$.
\end{lemma}
\begin{proof}
Suppose $x=u\vee v$, $u\le c$, $v\le c'$.
Since $c\le v'$, equation~\eqref{core:eq:dual} gives
$x\wedge c\le v'\wedge(v\vee u)=u$; the reverse inclusion follows
from $u\le x,c$. Similarly $c'\le u'$ gives
$x\wedge c'\le u'\wedge(u\vee v)=v$, and $v\le x,c'$ gives the reverse.
Thus the decomposition is exactly compatibility under $c$.
It yields $\pi_c(x)=c\wedge x\le x$ and hence its symmetric form by
Lemma~\ref{core:lem:compatibility}.

For two such decompositions, finite join laws give
$x_1\vee x_2=(u_1\vee u_2)\vee(v_1\vee v_2)$ with the same corner
bounds. No distribution is used.
For the complement put $B=(c\wedge u')\vee(c'\wedge v')$.
Each term is below both $u'$ and $v'$, since $c\le v'$ and $c'\le u'$.
Hence $B\le x'$. Orthomodularity applied to $u\le c$ and $v\le c'$
gives $x\vee B=c\vee c'=1$.
Applied to $B\le x'$, it gives
$x'=B\vee(x'\wedge B')=B\vee(x\vee B)'=B$.
Thus complements have the required decomposition.
Meet closure follows by De Morgan; $0=0\vee0$ and $1=c\vee c'$ are
included. The subalgebra inherits orthomodularity.
Finally $c=(x\wedge c)\vee(x'\wedge c)$ gives
$x'\vee c=x'\vee(x\wedge c)$.
Equation~\eqref{core:eq:dual} then gives $\pi_x(c)=x\wedge c$.
\end{proof}

\subsection{Proof of the orbit obstruction}
\begin{proof}
The orbit is countable, contains $t$, and satisfies $\pi_s[O]\subseteq O$.
Lemma~\ref{core:lem:adjunction} and finite-term preservation give
\[
                 \pi_{f(s)}(c)=\bigvee_{o\in O}f(\pi_s(o))\le c.
\]
Thus $c$ is compatible with every $f(s)$.
Every element of an algebra generated under finitary operations is a
finite term in its generators. Lemma~\ref{core:lem:commutant} implies $f(X)\cc c$.
The orbit inequalities give $f(o)\le f(a)'$, so target leastness gives
$c\le f(a)'$. The empty word gives $f(t)\le c$.
Set $\alpha=f(a)$ and $\xi=f(X)$. Then
\begin{align*}
 \alpha&=\pi_\alpha\pi_\xi(f(t))
 \le\pi_\alpha\pi_\xi(c)
 =\pi_\alpha(\xi\wedge c)\\
 &\le\pi_\alpha(c)
 =\alpha\wedge(\alpha'\vee c)=\alpha\wedge\alpha'=0.
\end{align*}
The inequalities use monotonicity; the middle equality uses established
compatibility. Thus $f(a)=f(0)$ although $a\ne0$.
Countability of $O$ supplies $c$ in a $\sigma$-complete target.
\end{proof}

\begin{remark}
The supremum is in the target; no source supremum or infinitary
preservation by $f$ is assumed. Compatibility with $f[L]$ suffices;
centrality of $c$ in all of $C$ is not asserted.
\end{remark}

%% file: sections/03-construction.tex
\section{A three-generated reduced-product example}\label{core:sec:source}
\begin{theorem}[Main result]\label{core:thm:main}
In ZFC there is a set-sized, countably infinite orthomodular lattice $L$,
generated by three specified elements, with no embedding into any
set-sized $\sigma$-complete orthomodular lattice. Consequently, $L$ has
no embedding into any set-sized complete orthomodular lattice.
\end{theorem}

\begin{corollary}[Failure of general completion]\label{core:cor:general-completion}
Not every set-sized orthomodular lattice embeds, as a bounded
ortholattice, into a set-sized complete orthomodular lattice.
\end{corollary}
\begin{proof}
Every complete orthomodular lattice is $\sigma$-complete.
The lattice in Theorem~\ref{core:thm:main} is therefore a counterexample.
\end{proof}

We now realize the hypotheses of Theorem~\ref{core:thm:obstruction}.
The shift graph controls the support of projection words. Lattice
operations involving that graph and the diagonal subspace produce the
global line needed for the finite-term identity.

\subsection{The cofinite reduced product}

For $N\ge1$, take $H_N=\R^N$ with orthonormal basis
$e_0,\ldots,e_{N-1}$ and $E_N=H_N\oplus H_N$. Define
\[
 T_Ne_i=e_{i+1}\ (i<N-1),\qquad T_Ne_{N-1}=0.
\]
Let $M_N$ be the lattice of all real linear subspaces of $E_N$, with intersection,
linear sum, and Euclidean orthogonal complement.
It is a set. Arbitrary intersections and spans of unions give complete
lattice operations. If $A\subseteq B$, orthogonal projection decomposes
each $b\in B$ as $P_Ab+(b-P_Ab)$, with the second term in $B\cap A^\perp$.
Thus $B=A+(B\cap A^\perp)$ and $M_N$ is a complete OML.
Finite dimension does not mean a finite carrier.

Give the set-sized product $M=\prod_{N\ge1}M_N$ its coordinatewise
bounded ortholattice operations. Define $A\sim B$ by
$A_N=B_N$ for all sufficiently large $N$.
It is a congruence for finite operations: unary operations use the same
equality tail, and binary operations use an intersection of two tails.
The quotient $M_F=M/{\sim}$ has order
\begin{equation}\label{core:eq:quotient-order}
 [A]\le[B]\quad\Longleftrightarrow\quad
 A_N\subseteq B_N\text{ for all sufficiently large }N.
\end{equation}
Both sides mean $[A\wedge B]=[A]$.
On the tail of this order comparison, coordinate orthomodularity gives
$[B]=[A]\vee([B]\wedge[A]')$.
Bounded ortholattice identities also pass to the quotient.
The bounds differ at every coordinate, so $0\ne1$.
Hence $M_F$ is an actual set-sized OML; its completeness is not assumed.

Let $p,q,r$ be the classes of
\begin{equation}\label{core:eq:generators}
 p_N=H_N\oplus0,\qquad q_N=\gr T_N,\qquad r_N=\gr\id_{H_N}.
\end{equation}
Let $L=L_{3F}$ be the bounded subOML they generate.
It inherits the order and orthomodularity, since the operations in
\eqref{core:eq:om} remain inside it.
There are countably many finite terms over this finite alphabet,
so $L$ is at most countable. It is an actual subalgebra, not an
unchecked free presentation.

\subsection{Finite terms for the endpoint and global lines}

For Euclidean subspaces, the Sasaki term is the orthogonal image:
\begin{equation}\label{core:eq:projection-image}
                         \pi_S(V)=P_S[V].
\end{equation}
If $z\in S\cap(S^\perp+V)$, write $z=u+v$ with $u\in S^\perp$, $v\in V$;
then $z=P_Sv$. Conversely $P_Sv=v-P_{S^\perp}v$ is in both
$S$ and $S^\perp+V$.
Define the finite terms
\begin{equation}\label{core:eq:a-t-X}
 a=\pi_p\pi_r(p'\wedge q'),\qquad t=p\wedge q,\qquad
 X=\pi_p\bigl(((q\wedge t')\vee r)'\bigr).
\end{equation}

\begin{lemma}\label{core:lem:coordinates}
For all $N\ge1$, with $u_N=\sum_{i<N}e_i$,
\[
 a_N=\R(e_0,0),\qquad t_N=\R(e_{N-1},0),\qquad X_N=\R(u_N,0).
\]
Therefore $\pi_a\pi_X(t)=a\ne0$ in $L$.
\end{lemma}
\begin{proof}
An inner-product calculation gives
$q_N^\perp=\{(-T_N^*y,y):y\in H_N\}$.
Its intersection with $p_N^\perp$ forces $T_N^*y=0$;
the kernel is $\R e_0$, so the intersection is $\R(0,e_0)$.
Projection to $r_N$ sends $(0,e_0)$ to $(e_0/2,e_0/2)$,
then projection to $p_N$ gives $(e_0/2,0)$.
Thus $a_N=\R(e_0,0)$.
The kernel $\ker T_N=\R e_{N-1}$ gives $t_N=p_N\cap q_N=\R(e_{N-1},0)$.

The graph vectors orthogonal to $t_N$ are spanned by
$(e_i,e_{i+1})$ for $i<N-1$.
A vector orthogonal to $r_N$ is $(x,-x)$.
Orthogonality to those graph vectors says $x_i=x_{i+1}$.
Thus $((q_N\cap t_N^\perp)+r_N)^\perp=\R(u_N,-u_N)$,
whose projection to $p_N$ is $\R(u_N,0)$.
For $N=1$ the adjacency conditions are empty, $T_1=0$,
and $a_1=t_1=X_1=p_1=q_1$, so the formulas remain valid.

Since $\|u_N\|^2=N$ and $\langle e_{N-1},u_N\rangle=1$,
\begin{equation}\label{core:eq:scalar}
               P_{a_N}P_{X_N}(e_{N-1},0)=(e_0/N,0).
\end{equation}
The coefficient is nonzero, so the image of the terminal line is
exactly $a_N$. Equation~\eqref{core:eq:projection-image} gives the Sasaki
identity at every coordinate and hence in the quotient.
The line $a_N$ is nonzero at every coordinate, so $a\ne0$.
\end{proof}

\begin{remark}
Equation~\eqref{core:eq:scalar} identifies a subspace image. The quotient uses
eventual equality of subspaces, not a norm limit; $1/N$ does not
make the quotient line zero.
\end{remark}

\begin{lemma}\label{core:lem:infinite}
The source $L$ is countably infinite.
\end{lemma}
\begin{proof}
Put $F(x)=\pi_p\pi_r\pi_{p'}\pi_q(x)$.
For $i<N-1$, the successive images of $\R(e_i,0)$ are
\[
 \R(e_i,e_{i+1}),\quad\R(0,e_{i+1}),\quad
 \R(e_{i+1},e_{i+1}),\quad\R(e_{i+1},0).
\]
All intermediate coefficients are nonzero. The terminal first-axis
line is fixed by $\pi_q$ and killed by $\pi_{p'}$.
Hence $F^n(a)_N=\R(e_n,0)$ for $N>n$, and is zero for $N\le n$.
For fixed $m\ne n$, these lines differ for every $N>\max(m,n)$,
so their classes differ. All belong to the already countable $L$.
\end{proof}

\subsection{Finite projection words and their support}
Put $S=\{p,q,r\}$ and $O=\{w(t):w\in S^*\}$, and set
\[
 K_N(\ell)=\spn\{(e_i,0),(0,e_i):\ell\le i<N\}\quad(0\le\ell\le N).
\]
Coordinate word values use the corresponding parameters $p_N,q_N,r_N$
in the same fixed word.
We have $t_N\subseteq K_N(N-1)$.
The projections
$P_{p_N}(x,y)=(x,0)$ and
$P_{r_N}(x,y)=((x+y)/2,(x+y)/2)$ preserve every $K_N(\ell)$.
Writing $P_{q_N}(x,y)=(z,T_Nz)$, orthogonality of the residual to
the graph gives $(I+T_N^*T_N)z=x+T_N^*y$.
The inverse has diagonal entries $1/2,\ldots,1/2,1$, so
\begin{equation}\label{core:eq:qprojection}
 z_i=(x_i+y_{i+1})/2\ (i<N-1),\qquad z_{N-1}=x_{N-1}.
\end{equation}
The second component is zero at index $0$ and equals $z_{j-1}$ at $j\ge1$.
If $(x,y)\in K_N(\ell)$, then $z_i=0$ for $i<\ell-1$,
and $T_Nz$ has no support below that bound. Therefore
$P_{q_N}[K_N(\ell)]\subseteq K_N(\max(0,\ell-1))$.
This is a statement for every vector, including $\ell=0$ and $N=1$.

\begin{lemma}\label{core:lem:allwords}
For every word $w\in S^*$ of length $k$ and every $N\ge1$,
$w(t_N)\subseteq K_N(\max(0,N-1-k))$.
Consequently $w(t)\le a'$ for every fixed $w$.
\end{lemma}
\begin{proof}
The empty word has value $t_N$.
An outer $p$ or $r$ preserves the current lower support bound,
and an outer $q$ lowers it by at most one.
Induction on length proves the inclusion for all $N$.
If $N\ge k+2$, the lower support bound is at least $1$, so the
whole subspace is orthogonal to $a_N=\R(e_0,0)$.
Equation~\eqref{core:eq:quotient-order} now gives $w(t)\le a'$.
\end{proof}

The quantifiers are $\forall w\,\exists N_w\,\forall N\ge N_w$,
with $N_w=|w|+2$. No common tail or countable intersection of
cofinite tails is used. The separate infinitude term $F$ uses $p'$,
but $p'$ is not added to this orbit's alphabet.

\section{Nonembedding and countable completeness}\label{core:sec:nonembedding}
The preceding construction supplies a nonzero witness, the finite
projection identity, and orthogonality of every fixed orbit word.
These are precisely the hypotheses of the abstract obstruction.

\begin{proof}[Proof of Theorem~\ref{core:thm:main}]
The constructed $L$ is an actual set-sized, countably infinite
OML generated by $p,q,r$.
Lemmas~\ref{core:lem:coordinates} and~\ref{core:lem:allwords} discharge all source
assumptions of Theorem~\ref{core:thm:obstruction}.
Every homomorphism into a $\sigma$-complete OML therefore kills $a\ne0$,
so is not injective. Every complete OML supplies all countable suprema,
which gives the complete-target conclusion.
\end{proof}

The target lemmas used only the OML axioms and actual leastness in the
target. Euclidean geometry was used solely to construct the source.
Target atomicity, modularity, Hilbert representation, and a target
cardinality bound are not assumptions.

%% file: sections/05-principal.tex
\section{Principal Hilbert quotient and the exact generator bound}
For each $N\ge2$, let $K_N=\F^N$, where $\F=\mathbb R$ or $\mathbb C$, with basis $e_{N,0},\ldots,e_{N,N-1}$, and put $K=\bigoplus_{N\ge2}K_N$ and $H=K\oplus K$. Let $S_N e_{N,i}=e_{N,i+1}$ for $i<N-1$ and $S_Ne_{N,N-1}=0$; let $S=\bigoplus_N S_N$. Consider the closed subspaces
\[
 p=K\oplus0,\qquad q=\operatorname{graph}S,\qquad
 r=\operatorname{graph}I_K,\qquad
 z=\F(0,v),\quad v=\sum_{N\ge2}2^{-N}e_{N,0},
\]
and set $q^+=q\vee z$. Write $T=\langle p,q^+,r\rangle$ for the bounded Hilbert sublattice they generate. For a Hilbert sublattice $U$, all congruences and normal ideals below are internal to its bounded ortholattice structure.

\begin{theorem}
For every Hilbert sublattice $U$ containing $p,q^+,r$, the restriction of the finite-dimensional congruence of $\mathcal L(H)$ is $\Cg_U(z,0)$. Moreover $T/\Cg_T(z,0)$ is isomorphic to Higuchi's three-generated cofinite reduced-product algebra, and in particular has no bounded ortholattice embedding into any set-sized $\sigma$-complete orthomodular lattice.
\end{theorem}

\begin{proof}
\emph{Absorbing and recovering the line.}
Because every $e_{N,0}$ is orthogonal to $\operatorname{ran}S$, $z\perp q$. Hence $q^+=q\oplus z$, and
\[
 z=p^\perp\wedge q^+,\qquad q=q^+\wedge z^\perp.
\]
For the first equality, the first coordinate of a vector $(x,Sx)+(0,cv)$ in $p^\perp$ must be $x=0$. The second equality follows from orthogonality. In particular $z$ is a line term (not a designated generator) in $T$, and $T=\langle p,q,r,z\rangle$.

\emph{Isolating individual blocks inside the lattice.}
Write $\pi_a(b)=a\wedge(a^\perp\vee b)$, whose subspace value is $\overline{P_a b}$. Set
\[
 a=\pi_p\pi_r(p^\perp\wedge q^\perp),\qquad t=p\wedge q.
\]
These are the orthogonal sums of the first-axis initial and terminal lines, respectively. Indeed $p^\perp\cap q^\perp=0\oplus\ker S^*$, while $p\cap q=\ker S\oplus0$; $P_pP_r(0,y)=(y/2,0)$. The notation for $a,t$ agrees with the reduced-product source \cite[Sec.~4]{src-core}.

For first-axis subspaces put
\[
 B=\pi_p\pi_q\pi_{p^\perp}\pi_r,\qquad
 F=\pi_p\pi_r\pi_{p^\perp}\pi_q,\qquad C=\pi_{p^\perp}\pi_r
\]
(composition is read right to left). On first-axis vectors, the corresponding projection products give, up to the indicated constant factors,
\[
 P_pP_qP_{p^\perp}P_r(x,0)
   =\bigl(\tfrac12(I+S^*S)^{-1}S^*x,0\bigr),\qquad
 P_pP_rP_{p^\perp}P_q(x,0)
   =\bigl(\tfrac12 S(I+S^*S)^{-1}x,0\bigr),
\]
and $P_{p^\perp}P_r(x,0)=(0,x/2)$. Here the graph projection of $(x,y)$ is $(w,Sw)$ with $w=(I+S^*S)^{-1}(x+S^*y)$, by orthogonality to the graph. On each finite block $I+S_N^*S_N$ is diagonal with entries $2$ except the terminal entry $1$. Thus the first word shifts each noninitial basis line backward by one and kills the initial line; the second moves every nonterminal basis line forward by one and kills the terminal line. The named nonzero coefficients are bounded away from zero on all surviving lines. Block-diagonal projection transport and taking closures show that $B^j(t)$ is the orthogonal direct sum of lines at positions $N-1-j$ for blocks with $N>j$, with zero components on shorter blocks. This can also be read off one projection at a time, since closure of an orthogonal sum of per-block ranges is the orthogonal sum of their closures. It follows that
\[
 a_N=a\wedge B^{N-1}(t)=\F(e_{N,0},0)
\]
is an element of $\langle p,q,r\rangle$ for every $N\ge2$.

\emph{The entire finite-dimensional ideal.}
Let $I$ be the zero class of $\Cg_U(z,0)$, i.e. the least normal ideal containing $z$ \cite[Sec.~2]{principal-principal}. In particular $I$ is closed under Sasaki projections and finite joins. The line $\pi_p\pi_r(z)$ has nonzero first-axis coefficient in every $a_N$. Its projection onto $a_N$ shows $a_N\in I$. Applying $F$ repeatedly reaches all first-axis coordinate lines of block $N$; applying $C$ reaches all second-axis lines. Thus $E_N=K_N\oplus K_N$ (on block $N$) and $E_{\le M}=\bigvee_{2\le N\le M}E_N$ belong to $I$. These prefixes increase with dense union in $H$.

For any finite-dimensional $b\in U$, $P_b(E_{\le M})$ is an increasing sequence of subspaces of $b$ with dense union. It must equal $b$ for some $M$: otherwise the nondecreasing dimensions eventually stabilize below $\dim b$, hence so do the subspaces. Each of its members is $\pi_b(E_{\le M})$ and belongs to $I$. Conversely finite-dimensional elements of $U$ form a normal ideal (finite joins, subspaces and projected finite-dimensional spaces stay finite-dimensional) and contain $z$. This proves exact equality of the two zero classes and hence of their congruences.

\emph{The exact cofinite quotient.}
The block-diagonal sublattice $T_0=\langle p,q,r\rangle$ is the corresponding generated sublattice of $\prod_{N\ge2}\mathcal L(E_N)$, since blockwise orthogonal sums preserve all five basic operations. For $u,w\in T_0$ with eventual coordinate equality, choose $M$ containing all differing coordinates. Then $u\vee E_{\le M}=w\vee E_{\le M}$, and $E_{\le M}$ is killed, so $u,w$ are identified by $\Cg_T(z,0)$. Conversely, if they are identified, then
\[
 d(u,w)=(u\vee w)\wedge(u\wedge w)^\perp
\]
is killed and therefore finite-dimensional. For every coordinate where $u_N\ne w_N$, the component $d(u_N,w_N)$ is nonzero (in a Hilbert lattice $d=0$ forces meet and join equal). Distinct nonzero components in infinitely many coordinates make $d(u,w)$ infinite-dimensional. Thus identifications on $T_0$ are exactly eventual equality. This image is the entire quotient: $q^+=q\vee z$ is identified with $q$, so the quotient is generated by the images of $p,q,r$. Consequently $T/\Cg_T(z,0)$ itself is isomorphic to the three-generated reduced-product algebra of \cite[Sec.~4]{src-core}; omitting the first block has no effect on eventual equality. In the complex case, coordinatewise complexification embeds the real model into the complex one and preserves all generator terms, hence identifies their generated images. The cited model does not embed into any $\sigma$-complete OML, so neither does this quotient.
\end{proof}

\begin{corollary}
The answer to Question~18 of \cite{principal-principal} is exactly three for either field.
\end{corollary}
\begin{proof}
The theorem gives the upper bound with a genuine line (therefore an atom of $T$). For the lower bound, a bounded OML generated by at most two elements is finite, since the free two-generated OML has $96$ elements \cite[Prop.~2.2]{principal-navara}; this finiteness is preserved by taking quotients. Any finite OML is $\sigma$-complete.
\end{proof}

\begin{proposition}
There is no counterexample with a presentation $U=\langle x,y,z\rangle$ in which the line $z$ being killed is itself one of the three specified generators.
\end{proposition}
\begin{proof}
The images of $x,y$ generate $U/\Cg_U(z,0)$ because the image of $z$ is the named constant $0$. The same two-generator theorem makes the quotient finite. This distinction concerns the permitted presentation, not the least generator count in Question~18.
\end{proof}

%% file: sections/04-ambient.tex
\section{Boolean amalgamation and ambient joins}\label{core:sec:literature}
Completeness inside a Boolean block does not by itself give an ambient
supremum after the block is embedded in a larger algebra. The obstruction
in Theorem~\ref{core:thm:obstruction} uses precisely such an ambient supremum.
This distinction explains why blockwise completion and finite-operation
amalgamation do not supply that hypothesis automatically.

The cited survey's problem statements refer to version~1 dated
22 August 2021~\cite{bstar-hardingwang}. They are historical problem
statements, not an exhaustive survey through the present date.
No priority claim is made here.

Bruns and Harding~\cite[Theorem~5]{core-BrunsHarding1998} prove strong
Boolean amalgamation for OMLs, discussed in Theorem~3.17 and
Remark~3.18 of the cited survey version.
The theorem supplies finite-operation embeddings. Its strong
intersection condition is not arbitrary-supremum preservation.
The remark discusses amalgamation with a Boolean completion of a block
and explicitly notes the difficulty of preserving earlier joins
during iteration.

A Boolean subalgebra complete in its own induced order need not retain
its infinite joins in the ambient algebra. With a nonprincipal ultrafilter $U$ on
$\N$, define
\[
 h(A)=A\cup\{\infty\}\quad(A\in U),\qquad h(A)=A\quad(A\notin U).
\]
This is an injective bounded Boolean homomorphism from $\mathcal P(\N)$
to $\mathcal P(\N\cup\{\infty\})$.
Ultrafilter membership preserves finite intersections and unions, and
complements; $h(A)\cap\N=A$ proves injectivity.
The ambient supremum of $h(\{n\})=\{n\}$ is $\N$, whereas
$h(\N)=\N\cup\{\infty\}$.
The example distinguishes internal from ambient leastness; it is
not claimed to be the cited construction's particular amalgam.

The original amalgamation proof enlarges the components and their
common Boolean algebra before constructing its final normal ideals.
The stated theorem supplies no regularity bridge for the
original completed Boo\-lean component. We do not assert that the final
normal-ideal embedding loses joins already existing in an enlarged
component, and do not assign a precise universal quantification to
the survey's informal final comment about inserting a particular join.
The obstruction uses the actual ambient supremum of $f[O]$,
which a Boolean component's internal join alone does not supply.

%% file: sections/06-fc-foundation.tex
\section{Finite--cofinite ortholattices: common finite charts}
Let \(V\) be an algebraic inner product space with positive definite symmetric form over an ordered field \(K\), with no completeness hypothesis. Define
\[
 \FC(V)=\{U\le V:\dim U<\infty\}\ \cup\
 \{U^\perp:U\le V,\ \dim U<\infty\}.
\]
Every finite-dimensional \(U\) satisfies \(V=U\mathbin{\perp\!\oplus}U^\perp\), since the finite Gram matrix solves the projection equations. Consequently \(\FC(V)\) consists exactly of the finite-dimensional spaces and the biorthogonally closed cofinite-dimensional spaces: if \(Y=Y^{\perp\perp}\) is cofinite, \(Y^\perp\) embeds linearly into the finite-dimensional \(V/Y\) and \(Y=(Y^\perp)^\perp\). For infinite-dimensional \(V\), and finite-dimensional \(W\le V\), put
\begin{equation}\label{bstar:eq:dw}
 D_W=\{U,\ U\oplus W^\perp:U\le W\}.
\end{equation}
The decomposition \(V=W\mathbin{\perp\!\oplus}W^\perp\) identifies \(D_W\) with \(\Sub_K(W)\times\mathbf 2\), with meets and joins as intersections and algebraic sums in \(V\) and \((U,i)^\perp=(U^{\perp_W},1-i)\). If \(W\subseteq W'\), the identity \(W^\perp=(W'\cap W^\perp)\mathbin{\perp\!\oplus}(W')^\perp\) gives \(D_W\subseteq D_{W'}\) with unchanged finitary operations. Every member of \(\FC(V)\) lies in one such \(D_W\), so \(\FC(V)\) is their directed union and a modular OML. For finite-dimensional \(V\) it is just \(\Sub_K(V)\).

We use the following elementary interval fact. For fixed \(z\) in an OML, elements \(a\vee b\) with \(a\le z,\ b\le z^\perp\) form a sub-OML isomorphic to \([0,z]\times[0,z^\perp]\). Indeed \((a\vee b)\wedge z=a\): the left side contains \(a\), and its component orthogonal to \(a\) is at most \(b\wedge z=0\), using \((a\vee b)\wedge a^\perp=b\) by dual orthomodularity. Likewise the meet with \(z^\perp\) recovers \(b\). Order agrees with coordinate order; joins are obtained by regrouping the four terms, and the join of the two relative complements is orthogonal to \(a\vee b\) and together with it joins to \(1\). This proves the orthocomplement rule, hence also the meet rule. In particular \(x\mapsto x\wedge z\) on this sub-OML is a homomorphism into \([0,z]\) with top \(z\). The same fact applies within an orthomodular interval \([0,t]\), where the relative orthocomplement is \(x\mapsto t\wedge x^\perp\).

%% file: sections/07-block.tex
\section{A countable block obstruction in the target}
Assume \(V\) contains an orthonormal sequence \((u_n)_{n\in\N}\), and let \(m:\FC(V)\to C\) be a bounded OML homomorphism into a \(\sigma\)-complete OML. For each infinite \(A\subseteq\N\) form the following elements in \(C\):
\begin{equation}\label{bstar:eq:block}
 D_A=\bigvee_{a\in A} m(Ku_a),\qquad
 X_A=\bigvee_{a,b\in A} m\bigl(K(u_a-u_b)\bigr),\qquad
 z_A=D_A\wedge X_A^\perp .
\end{equation}
Here \(K0=0\) and \(X_A\le D_A\) by the finite line relations. None of these suprema is computed by taking the image of a source supremum.

\begin{lemma}[Block-constant maps]\label{bstar:lem:blocks}
For pairwise disjoint infinite \(A_1,\ldots,A_r\subseteq\N\) and \(T=\Q^r\) with the standard form, there is an OML homomorphism \(z_T:\Sub_\Q(T)\to[0,Z_T]\subseteq C\) for some \(Z_T\in C\). For every nonempty \(J\subseteq\{1,\ldots,r\}\),
\begin{equation}\label{bstar:eq:indicator}
 z_T(\Q\mathbf1_J)=z_{A_J},\qquad
 \mathbf1_J=\sum_{k\in J}e_k,\quad A_J=\bigcup_{k\in J}A_k .
\end{equation}
\end{lemma}
\begin{proof}
Enumerate \(A_k=\{\tau_k(i):i\in\N\}\) without repetition. For \(x\in T\), put \(x(i)=\sum_k x_k u_{\tau_k(i)}\). For a rational subspace \(F\le T\) let \(F^{(i)}\) be the \(K\)-span of the \(x(i)\), \(x\in F\), and \(F^{(i,j)}\) the \(K\)-span of \(x(i)-x(j)\), \(x\in F\). Define
\[
 F^\infty=\bigvee_i m(F^{(i)}),\qquad
 X(F)=\bigvee_{i,j} m(F^{(i,j)})\le F^\infty .
\]
Both constructions preserve finite joins by linearity at each index and regrouping the target suprema. For \(F^c=T\cap F^\perp\), the images \(F^\infty,(F^c)^\infty\) are orthogonal, since equal indices use the rational inner product and different indices have disjoint supports. Their join is \(T^\infty\), making them relative orthocomplements. Thus \(F\mapsto F^\infty\) is an OML homomorphism to \([0,T^\infty]\).

Let \(Z_T=T^\infty\wedge X(T)^\perp\). Because \(X(T)=X(F)\vee X(F^c)\) with components below \(F^\infty,(F^c)^\infty\), its relative complement \(Z_T\) decomposes into the coordinate complements there. The interval fact gives
\[
 F^\infty=(F^\infty\wedge Z_T)\vee X(F),\qquad
 X(F)\le T^\infty\wedge Z_T^\perp .
\]
Consequently the \(F^\infty\) all belong to the decomposable sub-OML for \(Z_T\) in \([0,T^\infty]\). The coordinate projection is a homomorphism, and
\begin{equation}\label{bstar:eq:zformula}
 z_T(F)=F^\infty\wedge Z_T=F^\infty\wedge X(F)^\perp .
\end{equation}

For \eqref{bstar:eq:indicator} let \(T_J=\spn_{\Q}\{e_k:k\in J\}\) and \(G=T_J\cap\mathbf1_J^\perp\), spanned by \(e_k-e_l\), \(k,l\in J\). One has \(D_{A_J}=T_J^\infty\) and \(X_{A_J}=X(T_J)\vee G^\infty\): the latter right side is generated by the within-channel cross-index differences and the within-index cross-channel differences. Conversely \(u_{\tau_k(i)}-u_{\tau_l(j)}\) is the sum of \(u_{\tau_k(i)}-u_{\tau_k(j)}\) and \(u_{\tau_k(j)}-u_{\tau_l(j)}\); its line is in their finite sum. Now \(T_J=G\mathbin{\perp\!\oplus}\Q\mathbf1_J\), so \(T_J^\infty\wedge(G^\infty)^\perp=(\Q\mathbf1_J)^\infty\). The \(X(G)\) component of \(X(T_J)=X(G)\vee X(\Q\mathbf1_J)\) is orthogonal to this latter element, which gives \eqref{bstar:eq:indicator} by \eqref{bstar:eq:zformula}. The resulting value on a union \(A_J\) does not depend on its block partition.
\end{proof}

\begin{theorem}[Constant-coordinate obstruction]\label{bstar:thm:block}
Under the above hypotheses \(z_A=0\), or equivalently \(X_A=D_A\), for every infinite \(A\subseteq\N\).
\end{theorem}
\begin{proof}
Suppose \(L=\N\setminus A\) is infinite. Split \(A=P\sqcup Q_1\sqcup Q_2\) into infinite sets and put \(Q=Q_1\sqcup Q_2\). For the blocks \((P,Q,L)\) and \((P,Q_1,Q_2,L)\), write \(z_3(x)\) and \(z_4(x)\) for the images of the rational lines \(\Q x\) under Lemma~\ref{bstar:lem:blocks}. An expression \(x\in\spn_\Q\{y,z\}\) gives \(z_j(x)\le z_j(y)\vee z_j(z)\); orthogonal vectors give orthogonal images.

Put \(v_0=z_4(1,-1,-1,0)\). Subtracting the second vector from the first in each of the two pairs
\[
 ((1,0,0,0),(0,1,1,0)),\qquad ((1,0,0,1),(0,1,1,1))
\]
gives \((1,-1,-1,0)\). By \eqref{bstar:eq:indicator},
\[
 v_0\le z_P\vee z_Q,\qquad
 v_0\le z_{P\cup L}\vee z_{Q\cup L}.
\]
In coarse coordinates the summands of the first join are the images of \((1,0,0),(0,1,0)\), both perpendicular to \((0,0,1)\). The summands of the second join are the images of \((1,0,1),(0,1,1)\), both perpendicular to \((1,1,-1)\). Since \((1,1,0)=(1,1,-1)+(0,0,1)\), this gives
\[
 z_A=z_3(1,1,0)\le z_3(1,1,-1)\vee z_3(0,0,1)\le v_0^\perp.
\]
Return to fine coordinates. The identity
\((1,1,1,0)=-3(1,-1,-1,0)+2(2,-1,-1,0)\) gives
\[
 z_A=z_4(1,1,1,0)\le v_0\vee z_4(2,-1,-1,0)\le z_A^\perp.
\]
The last bound uses the coarse conclusion for \(v_0\) and \(2-1-1=0\) for the second term. Hence \(z_A=0\).

If \(L\) is finite, split \(A=A'\sqcup A''\) into two infinite parts. Both now have infinite complement, so \(z_{A'}=z_{A''}=0\). The two-block instance of Lemma~\ref{bstar:lem:blocks} gives \(z_A\le z_T(T)=z_{A'}\vee z_{A''}=0\). Finally \(D_A=X_A\vee(D_A\wedge X_A^\perp)\) by orthomodularity.
\end{proof}

\paragraph{From the block conclusion to vanishing lines.}
Write \(\ell(x)=Kx\) (and \(\ell(0)=0\)). If \(v\in V\) satisfies \(\langle v,u_n\rangle=1\) for every \(n\), then \(\ell(v)\perp\ell(u_i-u_j)\) and
\(\ell(u_n)\le\ell(u_n)^\perp\vee\ell(v)\), since \(\ell(v)\) is outside the hyperplane \(\ell(u_n)^\perp\). By Theorem~\ref{bstar:thm:block} with \(A=\N\), \(m(\ell(v))\le X_\N^\perp=D_\N^\perp\le m(\ell(u_n))^\perp\). The second source relation now implies \(m(\ell(u_n))\le m(\ell(u_n))^\perp\), whence it vanishes.

We will also use a finite transfer: if \(a,b\) are orthogonal unit vectors and \(m(\ell(b))=0\), then \(m(\ell(a))=0\). Indeed \(\ell(a)\le\ell(a\pm b)\vee\ell(b)\) for each sign, and \(\ell(a+b)\perp\ell(a-b)\).

\section{The locally embeddable source}\label{bstar:sec:source}
Use \(K=\Q(\omega)\) with the ordering of eventual sign at \(+\infty\); thus \(\omega>n\) for every \(n\in\N\). Let \(V_*\) have basis \(\{u_n:n\in\N\}\cup\{u_*\}\) with symmetric \(K\)-bilinear form
\[
 \langle u_i,u_j\rangle=\delta_{ij},\qquad
 \langle u_*,u_n\rangle=1,\qquad
 \langle u_*,u_*\rangle=\omega .
\]
For a finite support \(F\subseteq\N\), the squared length of \(\sum_{i\in F}f_i u_i+c u_*\) is
\[
 \sum_{i\in F}(f_i+c)^2+c^2(\omega-|F|).
\]
This is positive for every nonzero vector. Put \(B_*=\FC(V_*)\) and write \(\ell_n=Ku_n\).

\begin{theorem}\label{bstar:thm:bstar}
The lattice \(B_*\) is a countable modular orthomodular lattice and a directed union of complete finite-height sub-OMLs \(D_W\cong\Sub_K(W)\times\mathbf 2\), for finite-dimensional \(W\le V_*\). Every finitely generated subalgebra of \(B_*\) embeds into \(\Sub_{\R}(\R^d)\) for some finite \(d\). On the other hand, any bounded ortholattice homomorphism from \(B_*\) into a \(\sigma\)-complete OML sends \(\ell_n\) to \(0\) for every \(n\). In particular, \(B_*\) does not embed into any \(\sigma\)-complete OML.
\end{theorem}
\begin{proof}
The directed union is \eqref{bstar:eq:dw}. The countable field \(K\) and countable Hamel basis make \(V_*\) countable. Finite-dimensional subspaces are spanned by finite tuples, and their orthocomplements give the remaining elements of \(B_*\). The infinitely many distinct \(\ell_n\) show that \(B_*\) is countably infinite.

The constant inner products \(\langle u_*,u_n\rangle=1\) give \(m(\ell_n)=0\) for every \(n\) by the vanishing-line argument after Theorem~\ref{bstar:thm:block}.

For the local assertion, contain the finite tuple of generators in one \(D_W\). A chosen \(K\)-basis for \(W\) has a positive definite Gram matrix over \(K\); Gram elimination shows that the leading principal minors are positive elements of \(K\). Each is a rational function eventually strictly positive on the real line. Choose a real transcendental \(r\) sufficiently large to keep these finitely many minors positive and the Gram entries defined. The substitution \(\iota_r:\omega\mapsto r\) is a field embedding \(K\to\R\), not an ordered-field embedding: no real \(r\) exceeds all the integers. Only the Gram on this chosen \(W\) must stay positive. The result is a real Euclidean form on \(W_\R=W\otimes_{K,\iota_r}\R\). Scalar extension of subspaces preserves sums and intersections and reflects inclusion by invariance of matrix ranks under a field embedding. The direct orthogonal decomposition \(W=U\mathbin{\perp\!\oplus}U^{\perp_W}\) extends to the corresponding exact decomposition of \(W_\R\). Adding one real orthogonal dimension realizes the factor \(\mathbf 2\). Thus the whole \(D_W\), not merely its finite generating data, embeds in that finite-dimensional real Hilbert lattice.
\end{proof}

The chosen \(r\) and dimension can vary with \(W\). In particular there is no contradiction between local Hilbert embeddability and the obstruction to the entire directed union. If instead \(K\) is an ordered subfield of \(\R\), its given inclusion preserves every finite Gram positivity test, and the real scalar extension of \(V\) has a positive definite form. Its Hilbert completion receives \(\FC(V)\) by real spans of finite-dimensional subspaces and by their Hilbert orthocomplements. The local field substitutions above do not ensure global positivity of this kind.

\section{Rational coordinates and the one-vector family}\label{bstar:sec:rational}
\begin{theorem}[Bessel-type obstruction]\label{bstar:thm:bessel}
Let \(V\) be positive definite over an ordered field and \((u_n)\) an orthonormal sequence in \(V\). Suppose \(v\in V\) has rational coordinates \(a_n=\langle v,u_n\rangle\) along this sequence, and that \(\sum_n a_n^2=+\infty\), as a sum of nonnegative real numbers. Then every bounded ortholattice homomorphism \(\FC(V)\to C\) into a \(\sigma\)-complete OML sends every \(\ell(u_n)\) to \(0\). In particular there is no such embedding.
\end{theorem}
\begin{proof}
Choose successive disjoint finite blocks \(I_k\) of at least five indices with \(s_k=\sum_{n\in I_k}a_n^2>1\); divergence persists after each finite block. In \(\Q^{I_k}\) put \(\alpha_k=(a_n)_{n\in I_k}\). Its orthogonal complement for the rational dot product has dimension at least four and is positive definite.

A positive definite rational form \(q\) of dimension at least four represents every \(r\in\Q_{>0}\). Indeed \(q(x)-rt^2\) is nondegenerate of dimension at least five and so isotropic over every \(\Q_p\), including \(p=2\), by \cite[Ch.~IV, \S2.2, Thm.~6(iv)]{bstar-serre}. It is indefinite over \(\R\), hence also isotropic there. Hasse--Minkowski \cite[Ch.~IV, \S3.2, Thm.~8]{bstar-serre} yields a nonzero rational zero. Its \(t\)-coordinate is nonzero since \(q\) is positive definite, so division by \(t\) gives a rational vector of squared norm \(r\).

Choose \(y_k\perp\alpha_k\) of squared norm \(1-1/s_k\) by this fact. Then \(x_k=\alpha_k/s_k+y_k\) has squared norm \(1\) and \(\langle \alpha_k,x_k\rangle=1\). The vectors \(w_k=\sum_{n\in I_k}(x_k)_n u_n\) are orthonormal by disjointness and satisfy \(\langle v,w_k\rangle=1\), so all \(m(\ell(w_k))\) vanish by the argument after Theorem~\ref{bstar:thm:block}. For each \(n\) choose a block avoiding \(n\), and apply the finite transfer to \(u_n,w_k\).
\end{proof}

For \(a=(a_n)\in\Q^\N\), let \(V_a\) be the space over the same \(K=\Q(\omega)\) as in Section~\ref{bstar:sec:source}, with basis \(\{v\}\cup\{u_n:n\in\N\}\), \(\langle u_i,u_j\rangle=\delta_{ij}\), \(\langle v,u_n\rangle=a_n\), and \(\langle v,v\rangle=\omega\). For any finite support \(F\), the squared norm of \(\sum_{i\in F} f_i u_i+cv\) is
\begin{equation}\label{bstar:eq:Va-norm}
 \sum_{i\in F}(f_i+ca_i)^2+c^2\left(\omega-\sum_{i\in F}a_i^2\right).
\end{equation}
It is positive for any nonzero vector.

\begin{corollary}[One-vector specialization criterion]\label{bstar:cor:va}
For \(V_a\) as above the following are equivalent:
\begin{enumerate}
 \item \(\FC(V_a)\) embeds into a \(\sigma\)-complete OML;
 \item \(\FC(V_a)\) embeds into the closed-subspace lattice of a real Hilbert space;
 \item \(a\in\ell^2(\N)\).
\end{enumerate}
Regardless of \(a\), every finitely generated subalgebra of \(\FC(V_a)\) embeds into a finite-dimensional real Hilbert lattice.
\end{corollary}
\begin{proof}
(2) implies (1) by completeness of the closed-subspace lattice, and (1) implies (3) by Theorem~\ref{bstar:thm:bessel}. If (3) holds, choose a transcendental real \(r>\sum_n a_n^2\). Sending \(\omega\) to \(r\) keeps \eqref{bstar:eq:Va-norm} positive definite on the full real scalar extension: its basis is unchanged, coefficients may be real, and each finite support uses the same strict upper bound. Complete this real inner product space to a Hilbert space \(H\).

Send a finite-dimensional \(U\) to its real span in \(H\), and \(U^\perp\) to the Hilbert orthocomplement of this span. On any \(D_W\) this is the scalar-extension inclusion of the finite-dimensional subspace lattice and the two-valued factor on the orthogonal tail of the real span of \(W\); that tail is nonzero since \(V_a\) has infinite Hamel dimension. Ranks and the decomposition on \(D_W\) show it is injective and preserves the bounded ortholattice operations there. Since any finite tuple belongs to a common \(D_W\), this is a global embedding. The local assertion uses the finite-Gram specialization of Theorem~\ref{bstar:thm:bstar}, which still applies if \(\sum_n a_n^2\) diverges.
\end{proof}

The space \(V_*\) is the case \(a_n=1\) for all \(n\). Corollary~\ref{bstar:cor:va} gives an affirmative criterion relating abstract \(\sigma\)-complete embeddability to a globally positive real specialization \emph{in this family only}.

\section{Stable norms}
Call \(s\in K\) \emph{stable} in \(V\) if for every finite-dimensional \(F\le V\) some \(y\in F^\perp\) satisfies \(\langle y,y\rangle=s\). Stable values form a quadratic module when \(1\) is stable: \(0\) is realized by the zero vector, scaling gives multiplication by squares, and one realizes a sum \(s+t\) by choosing a vector of norm squared \(s\) first and choosing the second vector of norm squared \(t\) also perpendicular to the first.

\begin{theorem}[Stable-norm obstruction]\label{bstar:thm:stable}
Let \(V\) be positive definite over an ordered field \(K\). Suppose \(1\) is stable and there is an \(\alpha\in K\) such that \(\alpha-n\) is stable for every \(n\ge1\). Then there are \(v\in V\) and an orthonormal sequence \((w_n)\) with \(\langle v,w_n\rangle=1\) for each \(n\). Every bounded ortholattice homomorphism from \(\FC(V)\) into a \(\sigma\)-complete OML kills every line in \(\FC(V)\) spanned by a unit vector. In particular \(\FC(V)\) does not embed into a \(\sigma\)-complete OML.
\end{theorem}
\begin{proof}
Choose a unit vector \(w_1\) and \(g_1\perp w_1\) of squared norm \(\alpha-1\), and put \(v=w_1+g_1\). Inductively suppose \(v=w_1+\cdots+w_n+g_n\), with the \(w_i\) orthonormal, \(g_n\perp w_i\), and \(\langle g_n,g_n\rangle=\alpha-n\). Set \(F=\spn_K\{w_1,\ldots,w_n,g_n\}\). Choose a unit vector \(u'\in F^\perp\) and a vector \(f'\in(F+Ku')^\perp\) of squared norm \(\alpha-n-1\). Then \(g'=u'+f'\) has the same squared norm as \(g_n\), is perpendicular to \(g_n\), and is nonzero. Thus \(h=g_n-g'\ne0\), and
\[
 \rho(x)=x-2h\,\frac{\langle h,x\rangle}{\langle h,h\rangle}
\]
is the isometric reflection sending \(g'\) to \(g_n\) and fixing all \(w_i\), \(i\le n\). Taking \(w_{n+1}=\rho(u')\) and \(g_{n+1}=\rho(f')\) continues the induction. The decomposition at each \(n\) gives \(\langle v,w_n\rangle=1\).

The argument after Theorem~\ref{bstar:thm:block} kills all the lines \(\ell(w_n)\). If \(x\) is any unit vector, choose a unit vector \(y\perp\spn_K\{x,w_1\}\) by stability of \(1\). The finite transfer first gives \(m(\ell(y))=0\) and then \(m(\ell(x))=0\).
\end{proof}

For example, over \(\Q(\omega)\) with its order at \(+\infty\), take an orthogonal basis containing infinitely many unit vectors and a vector \(f_j\) of squared norm \(\omega-j\) for each integer \(j\ge1\). Each finite-dimensional \(F\) uses only finitely many basis coordinates. To realize \(\omega-n\) on \(F^\perp\), use a fresh \(f_j\) with \(j>n\) and \(j-n\) fresh orthogonal unit vectors. This verifies the stable-norm condition without first supplying a distinguished vector with divergent coordinates along the displayed unit basis vectors.

\paragraph{Relation to the actual-witness theorem.}
Theorem~\ref{fc:thm:actual} (from the publicly integrated actual-witness argument in \cite{src-fc})
gives an independent route to the nonembedding conclusions: with stable
\(1\), actual squared norms \(\alpha-n\) for infinitely many positive
integers \(n\) force every bounded homomorphism into a \(\sigma\)-complete
OML to kill all finite-dimensional subspaces. For \(B_*\), the vectors
\(u_*-\sum_{i=1}^n u_i\) realize \(\omega-n\). On four indices outside
a finite coordinate support, \((u_a+u_b-u_c-u_d)/2\) is a unit
orthogonal to \(u_*\) and to the used unit coordinates, so \(1\) is stable.
For \(V_a\), divergent rational sums \(s_M=\sum_{i=1}^M a_i^2\)
supply \(\omega-s_M\) by \eqref{bstar:eq:Va-norm}. Stability of \(1\)
follows on a sufficiently large unused unit block: the only remaining
condition is the rational hyperplane perpendicular to the profile of
\(v\), whose positive rational form represents \(1\) by the rational-form argument
in Section~\ref{bstar:sec:rational}. For every \(n\), choose \(s_M>n\) and realize \(s_M-n\) by
four rational squares on fresh unit vectors orthogonal to the
\(\omega-s_M\) witness and one another, using this stability.
This recovers the necessity
in Corollary~\ref{bstar:cor:va}, not its positive specialization direction.
The stable witnesses in Theorem~\ref{bstar:thm:stable} in particular are actual
witnesses; the new criterion recovers the obstruction, not the additional
construction of one vector with constant inner products against an
orthonormal sequence. Our original constant-coordinate proof and all
proofs of the stated results remain independent of this later route.

%% file: sections/08-classical.tex
\section{Classical Hilbert specialization}

Let \(F\) be an ordered field and \(V\) a vector space with a
positive-definite symmetric \(F\)-bilinear form
\(\langle\cdot,\cdot\rangle\). Write \(\|v\|^2=\langle v,v\rangle\).
Let \(\FC(V)\) consist of the finite-dimensional subspaces of \(V\) and
their orthogonal complements. Orthogonal complements of
finite-dimensional subspaces are algebraic orthogonal summands, by
finite-dimensional Gram--Schmidt. In particular, \(\FC(V)\) is an
orthomodular lattice with the inherited meet, join, and orthogonal
complement. One way to check closure and orthomodularity is to put
all the finite subspaces occurring in a calculation into one
finite-dimensional subspace \(W\) and use the orthogonal decomposition
\(V=W\oplus W^\perp\): outside \(W\), each element of the calculation
contains either all or none of \(W^\perp\).

For a real or complex Hilbert space \(\mathcal H\), let
\(\HilbLat(\mathcal H)\) denote its lattice of closed linear subspaces;
the join is the \emph{closed} linear span. Embeddings are bounded
ortholattice embeddings. In particular, we require preservation of
binary operations but do not require preservation of any infinitary
operations or require the images of lines to be atoms of the target.

\begin{theorem}\label{fc:thm:classical}
Suppose \(F\) is countable and \(V\) contains three orthonormal vectors.
The following conditions are equivalent:
\begin{enumerate}
\item \(\FC(V)\) embeds into \(\HilbLat(\mathcal H)\) for some real Hilbert
space \(\mathcal H\).
\item \(\FC(V)\) embeds into \(\HilbLat(\mathcal H)\) for some complex
Hilbert space \(\mathcal H\).
\item There is a unital field embedding \(\sigma:F\to\mathbb R\) such that
\(\sigma(\langle v,v\rangle)>0\) for every nonzero \(v\in V\).
\end{enumerate}
\end{theorem}

Condition (3) is positivity on the represented squared norms, not
preservation of every positive element for the given order of \(F\).
Sun's measurable-scalar theorem concerns the standard dot-product
lattice \(L_d(F)\) for a formally real field \(F\) and finite \(d\ge3\),
with complex Hilbert targets \cite[p.~2 and Theorem~5.1, p.~11]{bstar-sun}.
Its measurable conclusion does not require countability.
The countable real-place consequence in
\cite[Corollary~5.4, pp.~13--14]{bstar-sun} concerns that standard form.
Here the additional step is to read all the squared norms of a
possibly nonstandard form in one and the same scalar representation.

\subsection{Proof of Theorem~\ref{fc:thm:classical}}

\paragraph{Real to complex.}
For a closed real subspace \(U\) of a real Hilbert space, take
\(U_{\mathbb C}=U\oplus iU\) in the complexified Hilbert space.
Intersection, closed linear span, and orthogonal complement commute
with this operation. For the first two assertions, calculate the
real and imaginary parts separately; the last follows by testing
orthogonality against \(U\) and \(iU\). This gives (1)\(\Rightarrow\)(2).

\paragraph{The fixed three-axis chart.}
Assume (2) with embedding \(m\), and set \(L_x=m(Fx)\) for nonzero \(x\).
Choose orthonormal \(e_1,e_2,e_3\) in \(V\), and put \(H_i=L_{e_i}\).
These are pairwise orthogonal nonzero closed spaces. The restriction
to the interval of subspaces of \(Fe_1+Fe_2+Fe_3\) is an ortholattice
embedding for the relative orthocomplements, with ambient space
\(H_1\oplus H_2\oplus H_3\). The source interval is the lattice of the
\emph{standard} form on \(F^3\); moreover, \(F\) is formally real
because it is ordered.

We use Sun's theorem for this interval, not for the weighted form on
\(V\). In Sun's convention \(\mathrm{Hilb}\) refers to complex Hilbert
spaces \cite[p.~2]{bstar-sun}; Theorem~5.1 (p.~11) applies to this standard
three-dimensional interval since the ordered field is formally real.
The unit-slope graphs \(L_{e_i+e_j}\) identify the \(H_i\) unitarily
with a common nonzero Hilbert space \(H\) by
\cite[Lemma~5.2, pp.~11--12]{bstar-sun}. In these fixed coordinates
\(L_{e_i+f e_j}\) is the graph of a closed densely defined self-adjoint
operator \(A(f)\) on \(H\), for each \(f\in F\) and each ordered pair
\(i\ne j\). In particular \(L_{e_1+e_2}\) is the graph of the identity.

The scalar sum and product inclusions are used on their actual
domains in \cite[Lemma~5.3, p.~12]{bstar-sun}; passing to commuting bounded
functions gives the cyclic spectral decomposition. In each nonzero
cyclic summand of \(H\) there is a probability space \((\Omega,\mu)\)
and one unital ring embedding into real measurable functions,
\[
  \phi:F\longrightarrow L^0(\Omega,\mu;\mathbb R),
\]
such that the graph of \(A(f)\) on that summand is the graph of
multiplication by \(\phi(f)\), for all \(f\) with respect to the
\emph{same} \(\phi\). More precisely, the formula for the graph
projection in \cite[(12), p.~13]{bstar-sun} is pointwise projection on the line
of slope \(\phi(f)\). Its fixed space consists exactly of the pairs
\((u,\phi(f)u)\) with both entries in \(L^2\); no boundedness of
this multiplier is assumed.

\begin{lemma}[A weighted axis gives a positive scalar]\label{fc:lem:weighted}
If \(0\ne z\in V\) is orthogonal to \(e_1,e_2,e_3\) and
\(f=\langle z,z\rangle\), then \(A(f)\) is positive on \(H\).
\end{lemma}
\begin{proof}
Keep the \(H_1,H_2\) identifications just made, and put \(H_z=L_z\).
All the operations below are in \(H_1\oplus H_2\oplus H_z\).
The subspace \(L_{e_1+z}\) meets \(H_z\) in zero and joins it to
\(H_1\oplus H_z\), by the corresponding source equations. Thus
\(L_{e_1+z}\) is the graph of a closed densely defined operator
\(S:H\supseteq\dom S\to H_z\): the first meet makes this graph single-valued
and the second gives density of its first-coordinate image.
This last inference does not give surjectivity of the coordinate
projection.

The relative orthogonal complement of \(L_{e_1+z}\) in
\(H_1\oplus H_z\) is \(L_{-f e_1+z}\), since these two source lines
are orthogonal complements in their plane. The adjoint graph formula
therefore gives
\[
 L_{-f e_1+z}=\{(-S^*y,y):y\in\dom S^*\}
 \quad\text{in the }(H_1,H_z)\text{ coordinates}.
\]
The following identities are images of finite source lattice
identities:
\begin{align*}
 L_{z+f e_2}
   &= (L_{-f e_1+z}\vee L_{e_1+e_2})\cap(H_2\oplus H_z),\\
 L_{e_1+f e_2+z}
   &= (L_{e_1+z}\vee H_2)\cap(L_{z+f e_2}\vee H_1),\\
 L_{e_1+f e_2}
   &= (L_{e_1+f e_2+z}\vee H_z)\cap(H_1\oplus H_2).
\end{align*}
For example, the first source meet cancels the \(e_1\)-coordinate;
the second equates the \(e_1\)- and \(z\)-coefficients and makes the
\(e_2\)-coefficient \(f\) times that value; the last deletes the
\(z\)-coordinate.

For \(y\in\dom S^*\), the actual vector
\[
 (-S^*y,0,y)+(S^*y,S^*y,0)=(0,S^*y,y)
\]
belongs to the first displayed meet, using the unit-slope graph
for the second summand. Now let \(x\in\dom(S^*S)\), so
\(x\in\dom S\) and \(Sx\in\dom S^*\). The actual vector
\((x,S^*Sx,Sx)\) belongs to both spaces defining the second meet:
use \((x,0,Sx)\in L_{e_1+z}\) on the first side and
\((0,S^*Sx,Sx)\in L_{z+f e_2}\) on the second. Its
\((H_1,H_2)\)-coordinate vector \((x,S^*Sx,0)\) belongs to the
last meet; indeed it is obtained by subtracting \((0,0,Sx)\in H_z\).
It therefore lies in the graph of \(A(f)\). This is inclusion
\(S^*S\subseteq A(f)\) on the actual composition domain. For closed
densely defined \(S\), \(S^*S\) is positive self-adjoint. Since
\(A(f)\) is self-adjoint on the same space, maximality of self-adjoint
operators gives equality. This argument invokes neither an equality
of projected ranges before closure nor a claim about a smaller
core.
\end{proof}

\paragraph{From all squared norms to one real point.}
For \(v\in V\) set \(a_i=\langle v,e_i\rangle\) and
\(v_0=v-\sum_{i=1}^3 a_ie_i\). Then
\[
 \langle v,v\rangle=\sum_{i=1}^3 a_i^2+\langle v_0,v_0\rangle,
 \qquad v_0\perp e_1,e_2,e_3.
\]
Fix one nonzero cyclic summand of the common \(H\), with its
probability space and map \(\phi\). If \(v_0\ne0\), the lemma on
the whole space \(H\) ensures that its scalar on this summand is
nonnegative a.e. To see this directly, a set of positive measure
on which that scalar is negative would contain such a set where
the scalar is bounded and bounded away from zero. Its indicator
would be a vector in the multiplier domain with negative quadratic
form. No decomposition of \(H_z\) is required. If \(v_0=0\), the
residual term vanishes. The square terms have nonnegative images, by
the real values and the ring property of \(\phi\). Hence
\(\phi(\langle v,v\rangle)\ge0\) a.e. for every \(v\).
It is strictly positive a.e. when \(v\ne0\), since the nonzero
field element has a multiplicative inverse and its image is a unit
in \(L^0\).

Choose measurable representatives \(b_f\) of \(\phi(f)\) for
\(f\in F\). There are countably many identities
\(b_{a+b}=b_a+b_b\), \(b_{ab}=b_ab_b\), \(b_1=1\), and
\(b_fb_{f^{-1}}=1\) for \(f\ne0\). There are also only countably
many distinct squared norm \emph{values}, since they belong to
\(F\), even if \(V\) is uncountable. On one conull set all these
identities and every required strict positivity hold. The set
is nonempty since the measure is a probability. Choose a point
\(t\) in it. Then \(f\mapsto b_f(t)\) is a unital field homomorphism,
hence injective, and is strictly positive on the nonzero squared
norms. This proves (2)\(\Rightarrow\)(3). In particular the
argument does not evaluate arbitrary \(L^0\) equivalence classes
at an arbitrary point.

\paragraph{From specialization to a real Hilbert representation.}
Assume (3) and extend scalars along \(\sigma\) to
\(V_{\mathbb R}=V\otimes_{F,\sigma}\mathbb R\).
Every finite set of vectors of this extension lies in the extension
of a finite-dimensional \(F\)-space \(W\le V\). An orthogonal
\(F\)-basis of \(W\) has nonzero squared norms with strictly positive
real images, so the extended form on \(W_{\mathbb R}\), and hence
on \(V_{\mathbb R}\), is positive definite. Let \(\mathcal K\) be
the real Hilbert completion. Send a finite \(U\) to its real extension
\(U_{\mathbb R}\), which is closed, and send \(U^\perp\) to
\((U_{\mathbb R})^\perp\) in \(\mathcal K\).

For any finitely many elements under comparison, choose \(W\) finite
containing their finite pieces and the finite orthogonal complements
of their cofinite pieces. In \(V=W\oplus W^\perp\), each is
\(L\) or \(L\oplus W^\perp\) for \(L\le W\). The matching target
decomposition is
\(\mathcal K=W_{\mathbb R}\oplus\overline{(W^\perp)_{\mathbb R}}\);
the latter summand is the orthogonal complement of \(W_{\mathbb R}\)
by density. Inside \(W\), scalar extension preserves and reflects
inclusion and equality, and preserves intersection and sum: ranks
of a basis matrix and of a concatenated pair of basis matrices
are unchanged, and dimensions identify the extended intersection.
The relative orthogonal complement is preserved by extension of
its linear equations. Outside \(W\) one simply retains or omits
the entire summand, which is nonzero after extension exactly when
it was nonzero before. This also treats finite-dimensional \(V\):
if the outside summand is zero, there is just the inside operation.
The given formulas agree wherever both apply and preserve all
the required operations and injectivity. This proves
(3)\(\Rightarrow\)(1).

%% file: sections/09-geometry.tex
\section{Orthomodular-space targets with an infinite unit frame}
Let \(V\) have a positive-definite symmetric bilinear form over an ordered field \(F\). Write \(\FC(V)\) for the bounded ortholattice of finite-dimensional subspaces and their orthogonal complements. An embedding preserves \(0,1,\wedge,\vee,{}^\perp\) and is injective; it need not preserve infinite joins.

Use a left vector space \(W\) over a division ring \(D\) with involution \(a\mapsto a^*\), and a nondegenerate Hermitian form linear in the first entry, so
\[
 \langle ax,by\rangle=a\langle x,y\rangle b^*,\qquad
 \langle y,x\rangle=\langle x,y\rangle^*.
\]
A subspace \(M\) is \emph{closed} if \(M^{\perp\perp}=M\). The space is \emph{orthomodular} if \(W=M\oplus M^\perp\) for every closed \(M\). Meets in \(\CL(W)\) are intersections and joins are double orthogonal complements of sums. At this stage there is no Hilbert-space topology.

\begin{theorem}\label{fc:thm:geom}
Suppose \(V\) contains an infinite orthonormal sequence \((u_n)_{n\ge0}\). If \(\FC(V)\) embeds into \(\CL(W)\) for an orthomodular Hermitian space \(W\), then \(\CL(W)\) is isomorphic as an ortholattice to the closed-subspace lattice of a real, complex, or quaternionic Hilbert space. Moreover, after such an embedding, the image of \(F(u_i+u_j)\) is the graph of a linear form-preserving bijection from the image of \(Fu_i\) to that of \(Fu_j\), for every \(i\ne j\).

Consequently \(\FC(V)\) embeds into an orthomodular-space lattice if and only if it embeds into a complex Hilbert lattice.
\end{theorem}

Sun's complex Hilbert-space proof uses a closely related three-axis subtraction, followed by closedness of a uniformly scaled coordinate map \cite[Lemma~5.2, pp.~11--12]{bstar-sun}. Here we use the two signs of that construction and the algebraic orthogonal splitting of the target. This also differs in its hypotheses from the point formulation in Holland \cite[Theorem~3.7]{fc-holland}: no image of a source line is assumed to be a point of the target.

\subsection{The two signs give an everywhere-defined graph}
Let \(h\) be the embedding. Put \(U_i=h(Fu_i)\) and \(G_{ij}^{s}=h(F(u_i+s u_j))\), for \(s=\pm1\) and distinct \(i,j\). The \(U_i\) are mutually orthogonal nonzero closed subspaces.

First, one-dimensional target subspaces are biorthogonally closed. Indeed, for \(x\ne0\) choose \(w_0\) with \(\langle w_0,x\rangle=1\) by nondegeneracy. If \(y\in(Dx)^{\perp\perp}\), then \(\langle w,y\rangle=\langle w,x\rangle\langle w_0,y\rangle\) for all \(w\), by subtracting \(\langle w,x\rangle w_0\). Nondegeneracy gives \(y=\langle w_0,y\rangle^* x\). Hence the form is anisotropic: a nonzero isotropic vector would give a closed line contained in its own orthogonal complement, contrary to the splitting.

If \(U,V_1\) are closed and \(U\perp V_1\), then their algebraic sum is closed. Indeed \(W=U\oplus U^\perp\) gives \(V_1^\perp=U\oplus(U^\perp\cap V_1^\perp)\). If \(x\in(U+V_1)^{\perp\perp}\), its \(U^\perp\)-component is orthogonal to \(U^\perp\cap V_1^\perp\), and to \(U\); it belongs to \(V_1^{\perp\perp}=V_1\). Thus the finite orthogonal sums of axes below are actual closed sums.

Fix distinct \(i,j,k\), put \(P=U_i\oplus U_j\) and \(Z=P\oplus U_k\), and take projections along these actual coordinates. For a closed \(L\le Z\), let \(M=\pr_P L\). The equality \(L+U_k=M\oplus U_k\) is algebraic. Taking perpendiculars twice inside \(Z\) and then intersecting with \(P\) gives
\begin{equation}\label{fc:eq:proj}
 M^{\perp_P\perp_P}=(L\vee U_k)\cap P .
\end{equation}
Closure inside \(Z\) agrees with closure in \(W\) for subspaces of \(Z\), by \(W=Z\oplus Z^\perp\). Formula~\eqref{fc:eq:proj} identifies the closure of the projection; it does not assert that the projection itself is closed.

On \(P\), let \(R(x_i,x_j)=(x_i,-x_j)\). This is a \(D\)-linear isometric involution, so it commutes with relative double perpendiculars. For each sign \(s\), put \(L_s=h(F(u_k+u_i+s u_j))\). The source incidence identities and \eqref{fc:eq:proj} give
\[
 (\pr_{ij} L_s)^{\perp_P\perp_P}=G_{ij}^s,\qquad
 \pr_{ki}L_s\subseteq G_{ki}^{+},\qquad
 \pr_{kj}L_s\subseteq G_{kj}^{s}.
\]
For example, joining the source triple line with \(Fu_k\) and meeting with \(Fu_i+Fu_j\) gives \(F(u_i+s u_j)\). The other two identities remove respectively the \(j\)- and \(i\)-coordinates. For \((x_k,x_i,x_j)\in L_s\), subtract the actual \(kj\)-projection from its \(ki\)-projection. The difference \((0,x_i,-x_j)\) lies in
\[
 (G_{ki}^{+}+G_{kj}^{s})\cap P
 \ \subseteq\ (G_{ki}^{+}\vee G_{kj}^{s})\cap P
 \ =\ G_{ij}^{-s}.
\]
The final source identity cancels the common \(u_k\)-coordinate with opposite coefficients. Taking relative double perpendiculars gives \(R G_{ij}^s\subseteq G_{ij}^{-s}\). Both signs and \(R^2=I\) give \(R G_{ij}^{+}=G_{ij}^{-}\).

The two source sign lines are orthogonal, meet trivially, and span the two-axis plane. Their orthogonal images therefore satisfy
\[
 P=G_{ij}^{+}\oplus G_{ij}^{-}
\]
as an actual algebraic sum. There is no characteristic-two exception: if the target has characteristic two, \(R=I\) would make the two nonzero graphs equal, contradicting their trivial meet. Since the sign flip does not change either projected subspace, the projection of \(G_{ij}^{+}\) onto each axis is that whole axis. Both projections are injective by the preserved zero intersections of the plus line with the axes. Thus \(G_{ij}^{+}\) is the graph of a \(D\)-linear bijection \(T_{ij}:U_i\to U_j\). Orthogonality of \((x,T_{ij}x)\) to \((y,-T_{ij}y)\) gives
\[
 \langle T_{ij}x,T_{ij}y\rangle=\langle x,y\rangle.
\]
This proves the graph assertion without an assumed scalar map from \(F\) to \(D\).

\subsection{Normalization and the classical targets}
Fix \(0\ne x_0\in U_0\), and set \(x_n=T_{0n}x_0\) for \(n\ge1\). These vectors are pairwise orthogonal, with common diagonal value \(\lambda=\langle x_0,x_0\rangle\ne0\) and \(\lambda^*=\lambda\). Do not assume \(\lambda\) central. As in Holland's account \cite[\S1, after Theorem~1.3]{fc-holland}, define
\[
 a^\#=\lambda a^*\lambda^{-1},\qquad [x,y]=\langle x,y\rangle\lambda^{-1}.
\]
The first operation is an involution, since it reverses products and \(\lambda^*=\lambda\). For the new form, \([ax,by]=a[x,y]b^\#\) and
\([x,y]^\#=\lambda(\langle x,y\rangle\lambda^{-1})^*\lambda^{-1}=[y,x]\).
The zero pairings are exactly the old ones; perpendiculars, closed subspaces and splittings are unchanged. The \(x_n\) are orthonormal for the new form. Sol\`er's theorem \cite{bstar-soler}, in the form stated in \cite[Theorem~1.3]{fc-holland}, makes the resulting space real, complex or quaternionic Hilbert. It has the same ortholattice as \(W\).

A real Hilbert lattice embeds into a complex one by complexification: real and imaginary parts show preservation of intersection, closed sum and orthogonal complement. The complex branch needs no change. For the quaternionic branch, use the right convention
\(\langle xq,yr\rangle_{\HH}=\bar q\langle x,y\rangle_{\HH}r\); the left form is converted by \(xq=\bar q x\), leaving its values unchanged. Fix \(\CC=\RR+\RR i\subset\HH\), and an imaginary unit \(j\) with \(ji=-ij\). Write \(p(z+w j)=z\) for \(z,w\in\CC\). The restricted form
\([x,y]_{\CC}=p(\langle x,y\rangle_{\HH})\) is complex Hermitian since
\(p(\bar c q d)=\bar c\,p(q)d\) for \(c,d\in\CC\), and \(p\) commutes with conjugation. Its norm is exactly the original complete norm.

A closed quaternionic subspace is a closed complex subspace. If \(x\) is complex orthogonal to it, test \(u\) and \(uj\) for every \(u\) in the subspace. For \(\langle x,u\rangle_{\HH}=z+w j\), those tests give \(z=0\) and \(-w=0\). Thus the complex and quaternionic perpendiculars agree for these subspaces. Intersections are unchanged, and the two joins close the same algebraic sum in the same norm. This is a bounded ortholattice embedding into a complex Hilbert lattice. Conversely a complex Hilbert space is itself an orthomodular Hermitian space, completing the proof of Theorem~\ref{fc:thm:geom}.

%% file: sections/10-mean.tex
\section{Means in an abstract \texorpdfstring{\(\sigma\)}{sigma}-complete target}\label{fc:sec:mean}
For this section a symmetric bilinear space may be isotropic.
For a scalar \(f\), \(fU\) is \(U\) with its form multiplied by \(f\).
An \emph{orthogonal representation} in an OML \(C\) is a map \(m\) of the
finite-dimensional subspaces such that \(m(0)=0\),
\(m(F+G)=m(F)\vee m(G)\), and \(F\perp G\) implies \(m(F)\perp m(G)\).
In particular it is monotone and kills each isotropic line. We do not
require a least element above any infinite source sum to be respected.
A bounded homomorphism of \(\FC(V)\) restricts to such an assignment with
no assertion of injectivity. In the target, write
\(\pi_b(a)=b\wedge(b^\perp\vee a)\) for the Sasaki map.
The interval isomorphism \([0,b]\to[b^\perp,1]\) given by joining \(b^\perp\)
gives the adjunction \(\pi_b(a)\le c\iff a\le b^\perp\vee(b\wedge c)\).
So \(\pi_b\) preserves countable joins when available, vanishes below \(b^\perp\),
and fixes elements below \(b\).

\begin{lemma}[Mean extension]\label{fc:lem:mean}
Suppose \(K\) and the dimension of an anisotropic \(K\)-space \(U\) are
countable, and \(m\) is an orthogonal representation of \(Z\perp Y\) into
a \(\sigma\)-complete OML. Suppose the linear maps \(y\mapsto y^{(i)}:U\to Y\)
satisfy
\begin{equation}\label{fc:eq:exchange}
 \langle y^{(i)},z^{(j)}\rangle=(f+g\delta_{ij})\langle y,z\rangle .
\end{equation}
Then there is an orthogonal representation of \(Z\perp fU\)
agreeing with \(m\) on finite subspaces of \(Z\).
\end{lemma}
\begin{proof}
For \(I\subseteq\N\), let \(X_I\) be the join of the images of all lines
of \(y^{(i)}-y^{(j)}\) with \(i,j\in I\) and \(y\in U\).
The joins are countable since \(U\) is a countable set. Zero vectors
represent \(0\). Put \(X=X_\N\). For finite-dimensional \(F\le Z\perp fU\)
write \(F^{(i)}=\{x+y^{(i)}:(x,y)\in F\}\) and
\(D_I(F)=\bigvee_{i\in I}m(F^{(i)})\).
Set \(m'(F)=\pi_{X^\perp}m(F^{(0)})\).

\emph{1. Splitting the differences.}
If \(\N=A\sqcup B\) with both halves infinite, then \(X=X_A\vee X_B\).
For a cross pair \(a_0\in A,b_0\in B\), choose separate lists of distinct
\(a_k,b_k\) and set \(v_k=y^{(a_k)}-y^{(b_k)}\). They have common squared
norm \(2g\langle y,y\rangle\), and distinct \(v_k\) are orthogonal by
\eqref{fc:eq:exchange}. If the common value is zero all their lines are killed.
Otherwise the constant-coordinate equality of Lemma~\ref{fc:lem:constant},
which only uses finite span and orthogonality in the source, puts
\(m(Kv_0)\) below the join of the images of all \(v_k-v_l\). Each such
difference is the sum of one difference in each half. This places every
cross generator below \(X_A\vee X_B\); the other inequality is inclusion.

\emph{2. Independence and joins.}
For fixed \(F\) let \(U_F\) be its projection to \(U\). The differences
of the \(i\)-copy and \(j\)-copy of any \((x,y)\in F\) lie in the finite
space spanned by \(y^{(i)}-y^{(j)}\) for \(y\in U_F\), whose image is below
\(X\). Both inclusions therefore give \(m(F^{(i)})\le m(F^{(j)})\vee X\)
and its reverse with the indices exchanged. Sasaki projection to
\(X^\perp\) gives equality of the projected images. Since taking the
\(0\)-copy commutes with finite sums, \(m'\) sends sums to joins and
sends \(0\) to \(0\).

\emph{3. Comparison with either half.}
Let \(A,B\) be as in Step~1. The finite-dimensional \(U_F\) is nondegenerate
by anisotropy, so \(U=U_F\perp U_F^\perp\) by the finite Gram solve. Let
\(X_A^F,X_A^c\) restrict the difference joins on \(A\) to the respective
components; splitting vectors and taking joins gives \(X_A=X_A^F\vee X_A^c\).
For \(y\in U_F\) choose the same \(x\) with \((x,y)\in F\) in both copies.
Their difference shows \(X_A^F\le D_A(F)\). For
\(R=D_A(F)\wedge(X_A^F)^\perp\) obtain
\(D_A(F)=X_A^F\vee R\) by orthomodularity. Formula~\eqref{fc:eq:exchange}
gives \(D_A(F)\perp X_A^c\) by perpendicular components, and
\(D_A(F)\perp X_B\) because its index is outside each difference on \(B\),
so the two cross pairings cancel. Hence \(R\perp X\) by Step~1.
By Step~2 and join preservation,
\[
 m'(F)=\pi_{X^\perp}D_A(F)
 =\pi_{X^\perp}(X_A^F)\vee\pi_{X^\perp}(R)=R\le D_A(F).
\]

\emph{4. Orthogonality.}
If \(F\perp G\) in \(Z\perp fU\), cross copies on \(A,B\)
are orthogonal by \eqref{fc:eq:exchange}, since distinct indices reproduce
only the coefficient \(f\), not the diagonal part. Thus
\(m'(F)\le D_A(F)\perp D_B(G)\ge m'(G)\).

\emph{5. Protected subspaces.}
When \(F\le Z\), every copy is \(F\) and \(m(F)\perp X\); hence \(m'(F)=m(F)\).
\end{proof}

\begin{lemma}[Opposite squared norms]\label{fc:lem:opp}
If \(x,y\) are orthogonal and have opposite squared norms, every
orthogonal representation kills \(Kx\).
\end{lemma}
\begin{proof}
The vectors \(x+y,x-y\) are isotropic, so their lines have zero image.
Their sum contains \(2x\), and \(2\ne0\).
\end{proof}

\subsection{Scalar means from one witness at each size}\label{fc:subsec:scalar}
When \(U=\langle1\rangle\), the difference join in
Lemma~\ref{fc:lem:mean} has one generator per index pair: multiplying a
vector from \(U\) by a nonzero scalar does not change its line.
The restricted joins in the proof are still countable, and all
other proof steps there remain valid. Thus no countability of
\(K\) is needed for this scalar case.

\begin{lemma}[Scalar array from actual witnesses]\label{fc:lem:scalar-witness}
Let \(Y\) be an anisotropic symmetric bilinear \(K\)-space,
where \(K\) has characteristic zero. Suppose \(g\ne0\) is stable
in \(Y\), and \(g-n\ne0\) is an actual squared norm of \(Y\) for
a cofinal set of positive square integers \(n\). Then \(Y\) contains
an array \(\tau_i\) with Gram entries \(g\delta_{ij}-1\).
For any orthogonal representation of \(Ke\perp Y\) with \(q(e)=1\)
in a \(\sigma\)-complete OML, the line \(Ke\) has zero image.
\end{lemma}
\begin{proof}
In the desired \(n\)-dimensional Gram block \(gI_n-J_n\)
(\(J_n\) has all entries \(1\)), the rational coefficient vectors
\(\epsilon_0+\cdots+\epsilon_{k-1}-k\epsilon_k\) for \(1\le k<n\)
and the all-ones vector form an orthogonal basis with respective
squared norms \(k(k+1)g\), \(n(g-n)\). These norms are nonzero.
At an allowed square size, the last norm is realized by
\(\sqrt n\) times a single actual \(g-n\) witness. Obtain the
transverse norms by four integer squares on separate groups of
fresh \(g\)-axes perpendicular to the longitudinal vector and to
earlier such axes. Stability of \(g\) suffices. This forms an
isometric embedding of the finite block.

At the next size first choose any such embedding. Match its
restriction to the already embedded block on an orthogonal basis
of the smaller block. If current and desired equal-norm images
\(u,w\) differ, reflect in the perpendicular of \(u-w\). The
formula \(2\langle u,u-w\rangle=q(u-w)\) makes the reflection send
\(u\) to \(w\). Anisotropy gives a nonzero denominator and the
reflection fixes the already matched axes, perpendicular to both.
The next embedding now extends the old one. The algebraic union
is the array. The scalar mean gives an orthogonal representation
of \(Ke\perp\langle-1\rangle\) agreeing on \(Ke\);
Lemma~\ref{fc:lem:opp} then kills the protected line. No positivity
of the enlarged form in a particular order is used.
\end{proof}

\begin{lemma}[Propagation in the original positive-definite space]
\label{fc:lem:propagate}
If an orthogonal representation of a positive-definite space kills
one line, it kills every finite-dimensional subspace.
\end{lemma}
\begin{proof}
Let \(p\) be killed. For a distinct line \(\ell\) not perpendicular
to \(p\), let \(\ell'\) be the perpendicular to \(\ell\) in the
plane \(p+\ell\). Then \(\ell'\ne p\), so \(p+\ell=p+\ell'\).
The two images of \(\ell,\ell'\) agree by finite sum preservation
and are orthogonal, hence are zero. To handle two perpendicular
lines \(Kx,Ky\), pass through \(K(x+y)\), which is nonorthogonal
to both. Finite sums give the assertion. A bounded homomorphism
may still send the unit to the unit; the finite ideal is what dies.
\end{proof}

\section{Closing the squared-norm values}\label{fc:sec:closure}
Let \(K\) be countable and formally real, \(E=\langle1\rangle^{(\N)}\)
the algebraic unit bank, and \(S\subset K^\times\) contain \(1\). Put
\(V_S=\perp_{s\in S}sE\). Define \(S^*\) to be the least subset of
\(K^\times\) containing \(S\), closed under multiplication by nonzero
squares and addition of nonzero sums, and satisfying the rule
\begin{equation}\label{fc:eq:meanrule}
 g\in S^*,\quad g+nf\in S^*\text{ for all }n\ge1,\quad f\ne0
 \quad\Longrightarrow\quad f\in S^* .
\end{equation}
In this definition a derived value need not be the squared norm of
a vector in \(V_S\). It is a new value that an orthogonal representation
can accommodate while keeping protected source subspaces unchanged.

\begin{proposition}\label{fc:prop:closure}
For every \(f\in S^*\), each orthogonal representation of \(Z\perp V_S\)
in a \(\sigma\)-complete OML agrees on finite subspaces of \(Z\) with
an orthogonal representation of \(Z\perp fE\).
\end{proposition}
\begin{proof}
Call \(f\) good if this assertion holds for every protected \(Z\)
and every such representation. A finite or countable collection of
good values can be realized in orthogonal banks simultaneously:
partition each repeated \(sE\) bank into infinitely many copies, so
\(V_S=\perp_{j\ge0}W_j\) and \(W_j\cong V_S\). Use one copy at each
stage with all already installed banks and the unused copies protected.
Every finite-dimensional input in the final sum lies in a finite stage;
finite span preservation and orthogonality can be checked at a
common stage for each pair. Members of \(S\) are good by restriction,
square multiples by isometry, and nonzero sums by the diagonal
isometry into two of the simultaneous banks, with the sum as scale.

For the last rule write \(h_n=g+nf\). Goodness at \(g,h_1,h_2,\ldots\)
gives a representation of \(Z\perp Y\), where
\(Y=gE\perp\bigperp_{n\ge1}h_nE\).
Let \(G\) have basis \(\epsilon_i\), \(i\ge0\), and Gram entries
\(f+g\delta_{ij}\). For \(G_n=\operatorname{span}(\epsilon_0,\ldots,\epsilon_{n-1})\),
the \(n-1\) differences
\[
 \epsilon_0+\cdots+\epsilon_{k-1}-k\epsilon_k\quad(1\le k<n),
\]
with the all-ones vector, give an orthogonal basis with respective
squared norms \(k(k+1)g\) and \(nh_n\). They are nonzero. Tensoring
with the first \(n\) unit axes \(E_n\) gives a nondegenerate finite
space \(H_n=E_n\otimes G_n\). Each required positive rational multiple
of \(g\) or \(h_n\) is realized in a fresh bank of \(Y\) by sums of
four rational squares (clear denominators and use the four-square
theorem). All chosen copies can be mutually orthogonal and
perpendicular to any prescribed finite-dimensional subspace of \(Y\),
since that space touches only finitely many of the displayed coordinates.

Inductively, given \(j_n:H_n\to Y\) isometric, put a fresh isometric
\(j':H_{n+1}\to Y\) perpendicular to \(j_n(H_n)\). The finite subspaces
\(j_n(H_n)\) and \(j'(H_n)\) are orthogonal nondegenerate isometric
copies. Swap them using their isometry and inverse, fixing their common
perpendicular; the finite Gram equations give the requisite splitting
of \(Y\). Composing the extended map with this swap makes it extend
\(j_n\). The union embeds \(E\otimes G\) isometrically into \(Y\).
The maps \(u\mapsto u\otimes\epsilon_i\) now have
\eqref{fc:eq:exchange} with \(U=E\); Lemma~\ref{fc:lem:mean} gives the
representation of \(Z\perp fE\). Therefore the good values are closed
under \eqref{fc:eq:meanrule}, proving the assertion.
\end{proof}

\begin{corollary}[The original multi-mark test]\label{fc:cor:multimark}
Let \(K=\Q(\omega)\) be ordered by the right germ at \(0\), and \(M\)
be the rational functions strictly positive immediately to the right of
every mark in \(D=\{0\}\cup\{1/i:i\ge1\}\). For \(V=V_M\), every
bounded ortholattice homomorphism of \(\FC(V)\) into any abstract
\(\sigma\)-complete OML kills every finite-dimensional subspace.
\end{corollary}
\begin{proof}
For \(n\ge1\) put \(q=(n+\tfrac12)^{-1}\) and
\(g=\sum_{i=1}^n(\omega-1/i)^{-2}\). For all integers \(N\ge1\),
\(g+N(q-\omega)\in M\): the poles dominate at the first \(n\) marks,
and \(q-\omega>0\) just to the right of the other marks. Since \(g\in M\),
rule \eqref{fc:eq:meanrule} yields \(q-\omega\in M^*\).
Also \(q+\omega\in M\), and
\[
 (q-\omega)^2(q+\omega)+(q+\omega)^2(q-\omega)=2q(q^2-\omega^2).
\]
Closure under multiplication by nonzero squares and nonzero sums
includes multiplication by any positive rational (a sum of rational
squares). Divide by \(2q\) in this way and then divide by the square
\(q^2\omega^2\). This yields \(\omega^{-2}-(n+\tfrac12)^2\in M^*\).
For any integer \(N\ge1\) pick \(n\) with \((n+\tfrac12)^2>N\) and
add the positive rational difference to get \(\omega^{-2}-N\in M^*\).
Since \(\omega^{-2}\in M\), apply \eqref{fc:eq:meanrule} again to obtain
\(-1\in M^*\).

Both \(1,-1\) are now in \(M^*\), so every \(t\in K^\times\) belongs to
\(M^*\) by \(t=((t+1)/2)^2-((t-1)/2)^2\), dropping any zero summand.
For a given nonzero \(v\in V\), put \(s=\langle v,v\rangle\).
The repeated diagonal banks of \(V_M\) give a copy of \(V_M\) in
\(v^\perp\): discard finitely many coordinates containing \(v\) and
re-index each still-infinite bank. Protect \(Kv\) and use
Proposition~\ref{fc:prop:closure} for \(-s\). In the resulting
representation choose an added vector of squared norm \(-s\);
Lemma~\ref{fc:lem:opp} forces the protected image of \(Kv\) to vanish.
Finite joins kill all finite subspaces. This proof uses no real
specialization, no spectral theorem, and no geometric representation
of the target.
\end{proof}

\subsection{Actual witnesses and mean remainders}\label{fc:subsec:witness}
We now strengthen the use of stable norms in a different
direction. A large family of residual squared norms need not
be stable, or have disjoint original witnesses. This is
the Sixth Addendum's actual-witness test \cite{src-fc}.

\begin{theorem}[One actual witness at each size]\label{fc:thm:actual}
Let \(V\) be positive definite over an ordered field \(K\) with
stable squared norm \(1\). If \(\alpha-m\) is an actual nonzero
squared norm for infinitely many positive integers \(m\), every
bounded homomorphism \(\FC(V)\to C\), for abstract
\(\sigma\)-complete \(C\), kills all finite-dimensional subspaces.
The same proof kills the finite images of any orthogonal
representation. The field need not be countable.
\end{theorem}
\begin{proof}
For any integer \(m\ge0\), a witness at a larger integer \(M\)
can be padded by four fresh perpendicular unit coordinates
representing \(M-m\) as a sum of four squares. Thus all
\(\alpha-m\) occur and \(\alpha\) exceeds every integer in the
given order. To the witness of \(\alpha-n-1\) add fresh
unit coordinates \((\alpha-\tfrac12,\tfrac12,\tfrac12,\tfrac12)\);
their squared norm is \(\alpha^2-\alpha+1\). This yields
an actual \(\alpha^2-n\) witness for each \(n\ge1\).
Fix a unit \(e\). For any such witness written \(ce+v'\),
replace \(ce\) by \(ce'\) with a unit \(e'\) perpendicular
to \(e,v'\). Thus all these norms occur in \(e^\perp\), where
\(g=\alpha^2\) is stable by scaling fresh unit vectors by \(\alpha\).
Apply Lemma~\ref{fc:lem:scalar-witness} to \(e^\perp\) (every
\(\alpha^2-n\ne0\)). Then use Lemma~\ref{fc:lem:propagate}.
\end{proof}

In particular an embedding excludes infinitely many such
\(\alpha-m\) for each fixed \(\alpha\). A real embedding positive
on all actual nonzero norms also excludes this situation, as
it would give an unbounded positive integer lower bound on
one real number. No converse test for arbitrary \(V\) follows.

For the earlier \(B_*\) source with the marked Gram of
\cite[Thm.~2.1 and \S3]{src-bstar}, subtracting \(m\) standard
unit axes from \(u_*\) gives \(\omega-m\); a normalized
four-index vector \((u_a+u_b-u_c-u_d)/2\) on unused axes
supplies stable \(1\), since it is perpendicular to \(u_*\).
For the \(V_a\) family of \cite[Cor.~3.2]{src-bstar}, unbounded
rational sums \(s_M=\sum_{i\le M}a_i^2\) give squared norms
\(\omega-s_M\). For each \(m\), pad by the nonnegative
rational \(s_M-m\), a sum of four rational squares
(for \(a/b>0\), represent \(ab\) by four integer squares
and divide their coordinates by \(b\)). Stable \(1\) holds
here too: outside a finite coordinate support only the
rational linear condition from \(v\) remains on a unit
block, and in sufficiently many coordinates its positive
rational form represents \(1\), by the rational
representation argument in \cite[\S3]{src-bstar}.
This recovers the obstructed direction of the \(V_a\) criterion.
Actual witnesses include the stable witnesses of the older
obstruction \cite[Thm.~4.1]{src-bstar}, but do not recover its
extra constant-coordinate vector conclusion. In the earlier
two-axis test the prescribed relations directly give actual
\(z-m\) witnesses \cite{src-fc}.

We use the following consequence of the virtual bank construction
in both the mean-remainder test and the finite-direction result.
Let \(K\) be countable, \(V\) positive definite with stable \(1\),
and \(Z_0\le V\) finite. Pick a unit \(e\perp Z_0\) and protect
\(Z=Z_0\perp Ke\). Stability realizes a copy of \(V_S\) in
\(Z^\perp\) by enumerating all requests and making each new axis
perpendicular to the previously chosen finite span and \(Z\).
The simultaneous-banks argument of Proposition~\ref{fc:prop:closure}
gives an orthogonal representation of \(Z'=Z\perp V_{S^*}\)
agreeing on \(Z\). If \(-1\in S^*\), the opposite norm kills \(Ke\).
Otherwise \(P=S^*\cup\{0\}\) is pointed: an opposing pair
\(g,-g\in S^*\) gives every scalar by the difference of squares
\(gx=g((x+1)/2)^2-g((x-1)/2)^2\). Pointedness makes the
bank anisotropic. If \(Z'\) is isotropic, a nonzero isotropic
\(z+b\) with \(z\in Z,b\in V_{S^*}\) has both components
nonzero, and \(z,b\) are perpendicular of opposite squared norms.
Thus the protected \(Kz\) dies by Lemma~\ref{fc:lem:opp}.
In either of these first two branches the original representation
kills all finite subspaces by Lemma~\ref{fc:lem:propagate}.
In the remaining branch write \(Y'=Z_0\perp V_{S^*}\);
\(Ke\perp Y'\) is anisotropic, and the bank of unit axes in
\(Y'\) is available in every finite perpendicular.
\label{fc:par:protected-bank}

\begin{theorem}[Finite protected space and stable-mean remainders]\label{fc:thm:remainder}
Let \(K\) now be countable, \(V\) positive definite with stable \(1\),
and \(S\) all nonzero stable squared norms. Suppose a fixed finite
\(Z_0\le V\) and \(\alpha\in K\) satisfy
\[
 \alpha-m=q(z_m)+s_m,\qquad z_m\in Z_0,\quad s_m\in S^*\cup\{0\},
\]
for infinitely many positive integers \(m\). Every bounded
homomorphism \(\FC(V)\to C\) into an abstract \(\sigma\)-complete
OML kills the finite ideal. The assertion also holds for
orthogonal representations on the finite subspaces.
\end{theorem}
\begin{proof}
Use the protected-bank construction just described. Only the
anisotropic branch remains. Translating \(\alpha\) and the
integer indices by the same integer, assume \(\alpha\ne0\).
Each displayed remainder is realized on its bank or by zero.
Thus for the infinitely many indices the value \(\alpha-m\)
is represented on \(Y'\). The unit coordinates there allow the
same padding as in Theorem~\ref{fc:thm:actual}, including the four
coordinates producing \(\alpha^2-n\). No assumption here says
that \(\alpha\) exceeds the integers in the original field
order, since the enlarged form need not be positive definite.
The value \(\alpha^2\) is nonzero and stable in \(Y'\), and
at most one positive square size has \(\alpha^2-n=0\);
discard it. Lemma~\ref{fc:lem:scalar-witness} kills \(Ke\).
Agreement on \(Z\) and Lemma~\ref{fc:lem:propagate} finish.
\end{proof}
This is \cite{src-fc}. For the original multi-mark case
the direct route already has \(-1\in S^*\), and no actual-witness
family is needed. In fact any rational \(\alpha\) is finite
at some mark; a norm \(\alpha-m\) cannot stay positive there
as \(m\) tends to infinity. The theorem does not treat arbitrary
unprotected norm witnesses plus remainders in \(S^*\).

\subsection{Relocating a countable witness space}\label{fc:subsec:relocation}
The fixed finite witness space in Theorem~\ref{fc:thm:remainder}
can be removed without a new completeness hypothesis on the target.
The original witnesses may move; their squared norms are the required
data, not their original images.

\begin{lemma}[Relocation with a prescribed finite part]\label{fc:lem:relocate}
Let \(V\) be positive definite over an ordered field. Let \(F\le V\)
have finite dimension, \(W\le V\) have countable dimension, and
let \(s_0,s_1,\ldots\) be nonzero stable squared norms. There is
an isometric embedding \(J:F+W\to V\) fixing \(F\) pointwise, and
a pairwise orthogonal family \(b_i\) with \(q(b_i)=s_i\), such that
\(J(F+W)\perp b_i\) for every \(i\).
\end{lemma}
\begin{proof}
Exhaust \(F+W\) by finite spaces \(F_n\) with \(F_0=F\).
Inductively let \(J_n:F_n\to B_n^\perp\) extend the earlier copies,
where \(B_n\) is the span of \(b_i\) for \(i<n\), and \(J_0\)
fixes \(F\). In its original position, write each \(v\in F_{n+1}\)
as \(r(v)+\sum_{i<n}\lambda_i(v)b_i\) with \(r(v)\perp B_n\).
Choose replacement axes \(c_i\) with the same respective norms,
perpendicular to \(B_n,r(F_{n+1})\) and to one another, by stability.
The linear map \(v\mapsto r(v)+\sum_{i<n}\lambda_i(v)c_i\)
is an isometry into \(B_n^\perp\), by the orthogonal decompositions.
Align it with \(J_n\) on an orthogonal basis of \(F_n\) by
successive reflections as in Lemma~\ref{fc:lem:scalar-witness}.
The normals are in \(B_n^\perp\), so the reflections fix \(B_n\).
This gives \(J_{n+1}\) extending \(J_n\). Now choose \(b_n\) of
squared norm \(s_n\) perpendicular to \(B_n\) and \(J_{n+1}(F_{n+1})\).
Only finite-dimensional forbidden spaces have been used.
The algebraic union gives \(J\) and is perpendicular to each
reserved axis. This keeps the common bilinear geometry of the copied
span; no metric completion or availability of an infinite original
perpendicular is assumed.
\end{proof}

\begin{theorem}[Arbitrary actual witnesses with mean remainders]\label{fc:thm:relocate}
Under the field, positivity and stability assumptions of
Theorem~\ref{fc:thm:remainder}, let
\(N_0(V)=\{q(v):v\in V\}\), including \(0\). If for infinitely
many positive integers \(m\)
\[
             \alpha-m\ \in\ N_0(V)+(S^*\cup\{0\}),
\]
then every orthogonal representation in an abstract \(\sigma\)-complete
OML kills all finite subspaces, as does the restriction of every
bounded \(\FC(V)\) homomorphism.
\end{theorem}
\begin{proof}
Choose one actual witness \(v_m\) of the first summand and
\(s_m\in S^*\cup\{0\}\) of the other on a cofinal set of indices.
Protect a unit \(e\). Replace the \(e\)-component of each \(v_m\)
by the same multiple of a fresh unit perpendicular to \(e\)
and the finite residual of that vector. The new witnesses
lie in \(e^\perp\) and keep their individual squared norms;
their mutual Gram need not be the old one. Now apply
Lemma~\ref{fc:lem:relocate} to their countable span and \(F=Ke\),
enumerating each stable norm infinitely often. This retains
\(e\) and jointly relocates the new witness span away from a
physical copy of \(V_S\).

Apply Proposition~\ref{fc:prop:closure}, with its simultaneous-banks
argument, protecting the algebraic span of \(e\) and the relocated
witnesses. The proposition does not require \(Z\) finite:
each mean computation concerns one finite input, and difference joins
run over copies of the countable-dimensional \(E\) over countable
\(K\), not over all protected vectors. At each installation the OR
agrees on every finite subspace of the protected part; on the final
algebraic sum every such pair of inputs lies in a common finite
stage of bank installation. Thus one obtains exactly the three
branches of the preceding protected-bank argument, now with the
relocated positive-definite span in place of \(Z_0\).
In the anisotropic branch the relocated witnesses plus their
remainder axes still realize \(\alpha-m\) in the complement of
\(e\). The same padding and scalar-array construction used in
Theorem~\ref{fc:thm:remainder} apply without alteration. Otherwise
an opposite bank norm already kills an actual protected line.
The original finite collapse again follows from
Lemma~\ref{fc:lem:propagate}.
\end{proof}
This answers the common-generalization question following
\cite{src-fc} for countable fields. It neither says the
required scalar and witnesses exist in every space with no
positive real specialization, nor extends a given representation
while keeping the original positions and images of an arbitrary
infinite subspace fixed.

%% file: sections/11-separation.tex
\section{Separation and the all-stable specialization theorem}\label{fc:sec:sep}
The next argument is independent of the direct proof of
Corollary~\ref{fc:cor:multimark}. It turns the closure \eqref{fc:eq:meanrule}
into a real specialization, with an additional strict inequality.

\begin{proposition}\label{fc:prop:separate}
Let \(K\) be countable, \(1\in S\subseteq K^\times\),
and \(P=S^*\cup\{0\}\) with the closure above. For any \(f\notin P\)
there is a field embedding \(\sigma:K\to\RR\)
with \(\sigma(s)>0\) for all \(s\in S\) and \(\sigma(f)<0\).
\end{proposition}
\begin{proof}
\par\smallskip\noindent\emph{Ordered cone.}
The cone \(P\) is closed under addition and multiplication by squares.
It is proper: if \(g,-g\in S^*\), then for every \(x\in K\)
\[
 gx=g\bigl((x+1)/2\bigr)^2+(-g)\bigl((x-1)/2\bigr)^2\in P ;
\]
a zero summand or sum causes no problem in \(P\). This contradicts
\(f\notin P\). With \(g=1\) the same difference-of-squares identity
shows that \(P\) spans \(K\) over \(\Q\). In particular \(K\) is formally
real: a sum of squares equal to \(-1\) would contradict properness.
Every positive rational multiple preserves \(P\) by sums of rational
squares. Rule \eqref{fc:eq:meanrule} implies that
\begin{equation}\label{fc:eq:arch}
 g\in S^*,\quad g+nx\in P\text{ for all }n\ge1
 \quad\Longrightarrow\quad x\in P .
\end{equation}
For \(x\ne0\), a zero term \(g+nx=0\) would make the \(2n\)-term equal
to \(-g\), impossible. Thus the rule applies to nonzero \(x\).

\par\smallskip\noindent\emph{A positive functional.}
For a finite-dimensional rational subspace \(L\subseteq K\) spanned by
\(P\cap L\), let \(L_\RR=L\otimes_\Q\RR\) and \(C_L\subseteq L_\RR\)
be the closure of the positive real cone generated by \(P\cap L\).
Its rational points are exactly \(P\cap L\). First, if a rational point
of \(L\) belongs to the not-necessarily-closed generating cone,
keep the finitely many positive entries of one real
coefficient solution. The corresponding rational affine linear system
has rational points dense in its real solution space. A strictly
positive rational solution therefore exists, proving membership in \(P\).
Next choose a basis of \(L\) from \(P\), with sum \(g\). In the nonzero
\(L\) the sum belongs to \(S^*\) and is interior to the generated cone.
For \(x\in C_L\cap L\), \(x+g/n\) belongs to the interior of \(C_L\)
and hence to the interior of the generating cone; the two interiors
agree for a finite-dimensional convex cone. The point is rational,
so \(g+nx\in P\), and \eqref{fc:eq:arch} gives \(x\in P\). The zero
space has no issue.

For \(L\subseteq L'\) of this type,
\(C_{L'}\cap L_\RR=C_L\). Indeed \(C_L\) is contained in the intersection,
and an extra point outside \(C_L\), perturbed by a sufficiently small
positive multiple of an interior vector of \(C_L\), would give an
\(L_\RR\)-open set in \(C_{L'}\cap L_\RR\) disjoint from \(C_L\).
A rational point in that set contradicts the rational-point identity
at \(L'\). Choose an exhaustion \(L_n\) of \(K\) of this type with
\(f\in L_1\), using the spanning property and countability.
There are compact symmetric convex neighborhoods \(N_n\) of zero in
\((L_n)_\RR\) with \(N_n\subseteq N_{n+1}\) and
\((f+N_n)\cap C_{L_n}=\varnothing\). To construct them, use the
section identity to keep the last compact translate disjoint from the
next closed cone, then thicken by a sufficiently small symmetric
ball in the next space. Their union is convex, balanced and absorbing
in \(K\otimes_\Q\RR\); it is disjoint after translation by \(f\) from
the cone \(\bigcup_n C_{L_n}\). The open unit set of its Minkowski
seminorm is a convex neighborhood inside the union. Separating that
open translate from the cone by Hahn--Banach gives a real-linear
functional nonnegative on the cone and strictly negative at \(f\)
(use the cone's scaling and \(0\) and the openness at \(f\)).
Its restriction \(\varphi:K\to\RR\) is rational-linear with those
properties. Cauchy--Schwarz on \(\varphi(ab)\), from positivity on
squares, yields \(\varphi(1)>0\), since otherwise \(\varphi\) would
vanish on \(K\).

\par\smallskip\noindent\emph{A common scalar character.}
Extend \(\varphi\) complex-linearly to \(K_\CC=K\otimes_\Q\CC\)
and use the positive semidefinite form
\(\langle x,y\rangle=\varphi(x\overline y)\).
The null space is a multiplication ideal: Cauchy--Schwarz shows
\(\varphi(x\overline y)=0\) for all \(y\) when \(x\) is null, so take
\(y=\overline a a x\) to see that \(ax\) is null. Write \(\mathcal D\)
for the quotient by this ideal and \(\mathcal H\) for its Hilbert
completion. Multiplication by \(a\in K\) on \(\mathcal D\) is
well-defined and symmetric. The operators \(T_a\pm i\) map
\(\mathcal D\) onto \(\mathcal D\), with inverses given there by
multiplication by \((a\mp i)/(1+a^2)\). Thus their closures are
self-adjoint by the dense-range criterion; the actual bounded resolvents
commute on \(\mathcal D\), and hence everywhere.

Let \(\psi=[1]\ne0\). The abelian von Neumann algebra generated by those
resolvents has \(\psi\) cyclic. In fact bounded spectral truncations of
the self-adjoint multiplication operators applied to \(\psi\) converge
to \(T_a\psi\), and the complex span of these vectors is the dense
\(\mathcal D\). Use the cyclic joint spectral representation with
\(\psi=1\) and real measurable multipliers \(b_a\). On \(\psi\) the
operator sums and products hold because \(\mathcal D\) is invariant and
multiplication is the field action there; thus
\(b_{a+a'}=b_a+b_{a'}\), \(b_{aa'}=b_a b_{a'}\) and \(b_1=1\) almost
everywhere. For \(s\in P\), \(\varphi(sx\overline x)\ge0\) (a sum of
\(s\)-weighted squares), so \(b_s\ge0\) almost everywhere. Finally
\(\varphi(f)=\int b_f\,d\mu<0\) in the cyclic measure. Countability gives
one conull set of valid ring identities, finite values and signs to
intersect with the positive-measure set where \(b_f<0\). Evaluating there
is a unital field map, therefore injective; nonzero \(s\in S\) must have
strictly positive image. This proves the proposition.
\end{proof}

\begin{theorem}[Stable squared norms]\label{fc:thm:stable}
Let \(K\) be countable and \(V\) anisotropic, with \(1\) a stable
squared norm. For a bounded homomorphism
\(m:\FC(V)\to C\) into a \(\sigma\)-complete OML and \(m(Kv)\ne0\),
there is a field embedding \(K\to\RR\) positive on all nonzero
stable squared norms and on \(\langle v,v\rangle\).

If every nonzero squared norm of \(V\) is stable, the following are
equivalent: embedding into an abstract \(\sigma\)-complete OML,
embedding into a real Hilbert lattice, and existence of a real
specialization positive on all actual nonzero squared norms.
In this all-stable case, failure of the last condition forces every
bounded homomorphism to an abstract \(\sigma\)-complete target to
kill all finite-dimensional subspaces.
\end{theorem}
\begin{proof}
Anisotropy gives the finite orthogonal splits used in defining
\(\FC(V)\), and stable \(1\) gives arbitrary finite orthogonal unit lists.
A nontrivial sum of squares equal to zero would contradict anisotropy
on such a list, so \(K\) is formally real. Write \(S\) for the countable
set of nonzero stable squared norms, and \(s=\langle v,v\rangle\ne0\).
Enumerate the required axes of \(V_S\) and choose them recursively in
the perpendicular of all previous ones and of \(v\), using stability.
Thus \(Kv\perp V_S\) sits isometrically in \(V\).
If \(-s\in S^*\), Proposition~\ref{fc:prop:closure} would give an
orthogonal representation on the protected \(Kv\) plus an opposite
norm vector. Lemma~\ref{fc:lem:opp} would kill \(m(Kv)\), a contradiction.
Apply Proposition~\ref{fc:prop:separate} to \(f=-s\), proving the first part.

In the all-stable case this one specialization is positive on every
nonzero squared norm. For the converse, positive scalar extension and
completion give the Hilbert-lattice embedding by the sufficiency
argument of Theorem~\ref{fc:thm:classical}; no necessity hypothesis is
needed for this construction. A Hilbert lattice is complete.
If no positive specialization exists, every source line is therefore
killed, and so are their finite joins. This proves the final assertion.
\end{proof}

For the marked source of Corollary~\ref{fc:cor:multimark}, every nonzero
squared norm belongs to \(M\) by addition of squared-coordinate terms
and is stable by repetition. A real embedding of \(\Q(\omega)\)
would send \(\omega\) to a transcendental \(r\), outside the compact
rational marked set. A rational bracket \((a,b)\) containing \(r\) with
closure disjoint from that set makes \((\omega-a)(\omega-b)\) a member of
\(M\) but evaluates negatively. This is the separate route through
Theorem~\ref{fc:thm:stable}; it is not needed for the direct proof.

\subsection{Simultaneous positivity on an arbitrary finite test}\label{fc:subsec:finite}
An orthogonal representation is \emph{line-nonzero} if some source
line has a nonzero image; preserving a nonzero unit in \(\FC(V)\)
does not suffice. The all-stable theorem extends as follows
\cite{src-fc}.

\begin{theorem}[Finite simultaneous positivity]\label{fc:thm:finite}
Let \(K\) be a countable ordered field and \(V\) positive definite
with stable \(1\). If \(V\) has a line-nonzero orthogonal representation
into a \(\sigma\)-complete OML, then for every finite-dimensional
\(Z_0\le V\) a single real field embedding is positive on \(S\)
and on every nonzero squared norm of \(Z_0\). Failure for any
such \(Z_0\) makes every orthogonal representation kill all
finite-dimensional subspaces.
\end{theorem}
\begin{proof}
Call an embedding relevant if positive on \(S\). It then is
positive on \(S^*\): squares and sums preserve strict positivity
and if \(f\ne0\) in the mean rule had negative real image,
\(g+nf\) would eventually have negative image. Zero image of
\(f\ne0\) is excluded by injectivity.

Choose an orthogonal basis \(e_i\) of \(Z_0\) with squared norms
\(h_i\ne0\). If no relevant place exists, apply
Proposition~\ref{fc:prop:separate} to see that \(-1\in S^*\);
the protected-bank argument kills a line. Otherwise, if no
relevant place is positive on all \(h_i\), at every relevant
place some \(h_j\) is negative. Define
\begin{align*}
 \alpha &=2\left(1+\sum_i(1+h_i^2+h_i^{-2})\right),&
 \xi_i&=\frac{h_i}{1+h_i^2},\\
 N_m&=m^3(m+1),&
 v_m&=\sum_i(1-\xi_i)^{N_m}e_i\qquad(m\ge1).
\end{align*}
The same source vector \(v_m\) is used at every place. At a
relevant place (using the same symbols for real evaluations)
the positive contributions to \(q(v_m)\) sum to less than
\(\alpha/2\), since \(0<\xi_i\le1/2\) for \(h_i>0\),
so each positive term is at most \(h_i\le1+h_i^2\).
If \(\alpha\ge 2m\), then \(q(v_m)<\alpha-m\).
Otherwise choose a negative \(h_j\). Now \(h_j^2,h_j^{-2}<m\),
so \(|h_j|>1/m\) and \(|\xi_j|>1/[m(m+1)]\). The
binomial bound gives
\[
 (1+|\xi_j|)^{2N_m}\ \ge\ 1+2N_m|\xi_j|\ >\ 1+2m^2 .
\]
This negative term is \(<-2m\), the positive terms total
\(<m\), and all other negative terms only help. Thus again
\(q(v_m)<\alpha-m\). Separation and the existence of at least
one relevant place now put the nonzero scalar
\(s_m=\alpha-m-q(v_m)\) in \(S^*\).
Theorem~\ref{fc:thm:remainder} therefore kills all finite images.
In fact no square-shift is necessary here: \(\alpha\) is already
a finite sum of squares and stable on fresh unit coordinates
in the anisotropic virtual complement. The actual \(\alpha-n\)
witnesses there are nonzero by anisotropy and the \(s_n\)-component,
so Lemma~\ref{fc:lem:scalar-witness} can use \(g=\alpha\) directly.
The contrapositive supplies a relevant embedding positive on
the \(h_i\), and hence on all nonzero squared norms of \(Z_0\).
\end{proof}

\begin{corollary}[Finite exceptional directions]\label{fc:cor:finite}
Under the field, positivity and stability assumptions of Theorem~\ref{fc:thm:finite} (a countable ordered field \(K\), a positive-definite space \(V\), and stable squared norm \(1\)), suppose \(V=Z_0\perp Y\) with \(Z_0\) finite-dimensional and every
nonzero squared norm of \(Y\) stable in \(V\). Then the following are
equivalent: \(\FC(V)\) embeds in an abstract \(\sigma\)-complete OML;
it embeds in a real Hilbert lattice; and there is one field embedding
\(K\to\RR\) positive on every nonzero squared norm of \(V\).
It suffices more generally that for one fixed finite \(Z_0\)
every such squared norm is \(q(z)+s\) for \(z\in Z_0,\ s\in
S^*\cup\{0\}\); in particular \(q(Z_0^\perp)\subseteq S^*\cup\{0\}\)
suffices.
\end{corollary}
\begin{proof}
A bounded embedding gives a line-nonzero orthogonal representation.
Apply Theorem~\ref{fc:thm:finite} to the fixed \(Z_0\) and use positivity
on \(S^*\). The sufficiency argument of Theorem~\ref{fc:thm:classical}
uses no necessity hypothesis: scalar extension preserves the
positive finite Gram forms, and Hilbert completion preserves the
finitary finite/cofinite operations on each common chart. A Hilbert
lattice is complete.
\end{proof}

\paragraph{The exact \(V_D\) example.}
In \cite{src-fc}, take \(V_D=\langle x,y\rangle\perp E\),
where \(K\) is generated by algebraically independent \(x,y,z,b_j\)
and positive roots \(d_j\) of
\((z-j)d_j^2=(1+b_j^2)x+y\), with \(x,y>0,\ z>j\) in the original
ordered extension. The nonzero stable squared norms are exactly
the nonzero finite sums of squares: forbid the exceptional plane
for necessity; use fresh unit axes for sufficiency.
A real field embedding positive simultaneously on \(x,y\) would
give \(\sigma(z)>j\) for every positive integer \(j\), which is
impossible. By Theorem~\ref{fc:thm:finite} on the exceptional plane,
every bounded ortholattice homomorphism kills the finite ideal.
The new witness expression uses \(h_1=x,h_2=y\), giving a
single fixed \(\alpha\) and actual vectors in that plane plus
mean remainders. It needs neither another physical \(x\)-axis
nor the original restricted single-vector ansatz. This is not
the earlier, different two-axis example \cite{src-fc}.

\paragraph{What remains of doubling.}
The Sixth Addendum asks whether one can adjoin the repeated bank
of a squared norm \(w=q(v)\) of a protected finite \(Z\) to
a given orthogonal representation of \(Z\perp V_S\), retaining its
values on every finite subspace of \(Z\). If this could be done
at each step, applying it to the squared norms of an orthogonal
basis of \(Z\) would yield a representation of
\(Z\perp V_{S\cup\{w_i\}}\) retaining a surviving protected line
of a supplied embedding. Opposite norms then exclude \(-1\)
from that enlarged mean closure (otherwise the closure contains
all nonzero field elements and in particular the opposite of
the surviving line's norm); separation gives one positive real
embedding on all the original norms. If \(Z=0\), the all-stable
theorem already applies. This is the conditional argument of
\cite{src-fc}; Corollary~\ref{fc:cor:finite} now gives
the finite-direction conclusion without that hypothesis.
The stronger problem about extending the \emph{given} orthogonal
representation is still open. Building a new scalar extension
from one real place does not in itself retain the given
representation on all protected subspaces.

%% file: sections/12-keller.tex
\section{A complete target without an infinite unit frame}\label{fc:sec:keller}
We give the precise Hahn-series variant used here. Keller's original
non-classical space \cite[\S\S2.1, 3.1--3.5, pp.~41--49]{fc-keller} is
prior art for the target mechanism. Our choice of coefficient field,
three unit coordinates and subsequent countable finite--cofinite
source is specified below; it is not identified with the original paper's
space or proof.

Let \(\Gamma=\bigoplus_{j\ge1}\mathbb Z\gamma_j\) ordered by the sign
of the highest-index nonzero coefficient. The \(\gamma_j\) are cofinal.
Write \(K_c=\RR((t^\Gamma))\) for the Hahn field of well-ordered
supports, with valuation \(v\) given by the lowest exponent,
\(v(0)=+\infty\), and ordered by the leading real coefficient.
Let \(X_j=t^{-\gamma_j}\); use the coordinate set
\(I=\{a,b,c\}\sqcup\{1,2,\ldots\}\), with \(c_a=c_b=c_c=1\) and
\(c_j=X_j\). Define
\begin{equation}\label{fc:eq:hahn}
 \mathcal E=\{\xi\in K_c^I:v(c_j\xi_j^2)\to+\infty\},\qquad
 \langle \xi,\eta\rangle=\sum_{i\in I}c_i\xi_i\eta_i,\qquad
 q(\xi)=v(\langle \xi,\xi\rangle).
\end{equation}
Here tending to infinity means eventual domination of every member
of \(\Gamma\). The termwise valuation identity
\(2v(c_i\xi_i\eta_i)=v(c_i\xi_i^2)+v(c_i\eta_i^2)\) makes the series
converge. All leading coefficients of nonzero weighted squares are
positive; hence there is no cancellation among the finitely many
lowest-valuation terms, and
\begin{equation}\label{fc:eq:q}
 q(\xi)=\min_i v(c_i\xi_i^2),\qquad
 2v(\langle \xi,\eta\rangle)\ge q(\xi)+q(\eta).
\end{equation}
Also \(q(\alpha\xi)=2v(\alpha)+q(\xi)\) for nonzero \(\alpha\), and
\(q(\xi+\eta)\ge\min(q(\xi),q(\eta))\) coordinatewise.
These formulas prove positive definiteness and continuity of the form.

For completeness, in any valuation-Cauchy sequence of Hahn series the
coefficients below each fixed cutoff eventually agree. They define a
coherent limit across the cofinal cutoffs. Its support is a well-ordered
union of coherent initial supports: in a nonempty subset take one
element, then its predecessors and itself lie below one cutoff and
have a least element there. Thus the valuation limit belongs to \(K_c\).
For a \(q\)-Cauchy sequence in \(\mathcal E\), each coordinate is Cauchy.
Given \(B\in\Gamma\), choose a stage \(N\) with
\(q(\xi^{(m)}-\xi^{(N)})\ge B\) for all later \(m\).
Coordinate convergence and closedness of valuation balls give
\(v(c_i(\xi_i-\xi_i^{(N)})^2)\ge B\) for every coordinate of the
limit. Since \(\xi^{(N)}\) satisfies the weighted tail condition, the
limit coordinates do also, by repeating this for every \(B\) (and
taking a larger threshold for a strict bound when needed).
This proves completeness of \(\mathcal E\) for the \(q\)-topology.

\begin{lemma}\label{fc:lem:splitting}
Every biorthogonally closed subspace \(U\) of \(\mathcal E\) splits
orthogonally: \(\mathcal E=U\oplus U^\perp\).
Consequently \(\CL(\mathcal E)\) is a complete OML.
\end{lemma}
\begin{proof}
\emph{Types.}
The cosets of \(2\Gamma\) of the weighted-square values are \(2\Gamma\)
on the three unit coordinates and \(\gamma_j+2\Gamma\) on coordinate
\(j\). They are pairwise distinct except for the three unit coordinates.
The attained minimum \(q(\xi)\) determines its type, \(0\) or \(j\).
For two nonzero vectors of the same positive type \(j\), the \(j\)-th
term of their inner product is the unique lowest-valuation term, by
doubling the valuations and using \eqref{fc:eq:q} on the individual
coordinates. These vectors cannot be orthogonal. For type \(0\), scale
each vector to \(q=0\) (its value is in \(2\Gamma\)). The residues of the
three unit coordinates give a nonzero vector of \(\RR^3\);
all positive-coordinate terms in a same-type inner product have
strictly positive valuation. Thus orthogonal type-\(0\) vectors have
orthogonal real residue vectors and there are at most three.
An orthogonal family is therefore countable; along an enumeration
of an infinite one, its positive types eventually exceed every
fixed index.

\emph{Fourier estimate.}
Fix \(\xi\in\mathcal E\). For a vector \(\eta\) of positive type \(j\),
scale it to \(q(\eta)=-\gamma_j\), which is in its type coset. Put
\(\delta_i=v(c_i\eta_i^2)+\gamma_j\ge0\)
with the infinite value allowed at a zero coordinate.
Then
\[
 2v(c_i\xi_i\eta_i)-q(\eta)=v(c_i\xi_i^2)+\delta_i .
\]
For a given bound, the weighted tail of \(\xi\) already exceeds it
apart from finitely many coordinates. At each of those remaining
coordinates, for \(j\) beyond all their indices,
a finite \(\delta_i\) has odd coefficient at \(\gamma_j\). It is
positive and its highest index is at least \(j\), so
\(\delta_i>\gamma_{j-1}\). The latter bounds are cofinal.
Thus \(2v(\langle\xi,\eta\rangle)-q(\eta)\to+\infty\) as the type tends to
infinity, using the valuation lower bound for sums. This expression is
unchanged by the initial scaling of \(\eta\) and is the \(q\)-value of
\(\langle\xi,\eta\rangle\eta/\langle\eta,\eta\rangle\).
Consequently the Fourier sum over any infinite orthogonal family
converges in \(\mathcal E\) by completeness and the ultrametric bound.

\emph{Splitting.}
A biorthogonally closed \(U\) is \(q\)-closed by continuity of the
inner-product equations. Take a maximal orthogonal family of nonzero
vectors in \(U\). The Fourier sum \(u\) of \(\xi\) on this family lies in
\(U\); continuity gives \(\xi-u\) perpendicular to its members.
For \(w\in U\), subtract its own Fourier sum. The residual lies in \(U\)
and is orthogonal to the maximal family, so it is zero. This proves
\(\xi-u\perp U\), hence the claimed splitting. The biorthogonally
closed subspaces form a complete ortholattice by the closure operation,
and for \(U\le W\) the splitting gives
\(W=U\oplus(W\cap U^\perp)\). This is orthomodularity.
\end{proof}

\begin{theorem}[A countable source with a nonclassical complete target]\label{fc:thm:keller}
There is a countable modular \(\FC(V_0)\) that embeds into a complete
OML but into no real or complex Hilbert lattice. Its source \(V_0\)
has three orthonormal vectors but no infinite orthonormal sequence.
\end{theorem}
\begin{proof}
Let \(r_n=\sqrt{1-n^2 X_1^{-1}}\) in \(K_c\), the root with leading
coefficient \(1\). It is given by the binomial series since \(X_1^{-1}\)
has valuation \(\gamma_1>0\) (the ordinary power-series identity
holds in the corresponding Hahn subfield).
Let \(K_0\subset K_c\) be generated over \(\Q\) by the countably many
\(X_j,r_n\); it is countable, and \(V_0\) is the \(K_0\)-span of the
coordinate vectors in \(\mathcal E\). It is positive definite for the
restricted order. The three unit axes are orthonormal and the type-\(0\)
multiplicity bound proves that no infinite orthonormal list exists.
Countability and modularity of \(\FC(V_0)\) follow from the finite charts.

For a finite-dimensional \(F\le V_0\) send \(F\) to its \(K_c\)-span
in \(\mathcal E\) and \(F^\perp\) to the orthogonal complement of
that span. Finite-dimensional spaces over \(K_c\) are nondegenerate
and split by the Gram solve, so these images are biorthogonally
closed. On a chart \(D_W\) the resulting map is the scalar extension
on the \(W\)-component (finite ranks, intersections, sums and linear
orthogonality equations are preserved) and retains or omits the
entire \(K_cW\)-perpendicular as the tail component. The latter is
nonzero because \(\mathcal E\) contains all the infinitely many
independent coordinate axes. The formulas agree on overlapping
charts, so this gives a bounded ortholattice embedding into the
complete OML of Lemma~\ref{fc:lem:splitting}.

If there were a Hilbert-lattice embedding, Theorem~\ref{fc:thm:classical}
would give a positive real specialization \(\sigma\) of the squared
norms. In particular \(\sigma(X_1)>0\). For every \(n\) the nonzero
square \(\sigma(r_n)^2=1-n^2/\sigma(X_1)>0\) would force
\(\sigma(X_1)>n^2\). This is impossible in \(\RR\).
\end{proof}

\paragraph{Finite local models and adding a unit bank.}
The source in Theorem~\ref{fc:thm:keller} is locally Hilbert-embeddable
in the sense of finitely generated subalgebras. Fix the finite generators,
use a finite chart \(D_W\), and take a finitely generated ordered
subfield \(F\subseteq K_0\) containing the entries of its Gram and of
bases of the finite parts of the generators. Lattice operations on these
coordinates are given by spans and linear equations over \(F\), so all
generated finite components descend to \(F\).
Write \(F=\Q(z)(\theta)\) with \(z\) a finite transcendence basis and
\(\theta\) separably algebraic. The finite positivity and denominator
conditions, the equation for \(\theta\) and the nonzero derivative
are semialgebraic over \(\Q\). Eliminate \(\theta\) in a real closure:
the resulting Boolean sign formula in \(z\) holds at the algebraically
independent original parameters. Ignoring identically zero polynomials,
these evaluations are all strict signs. Their conjunction is realized
over \(\RR\) by real closed field transfer and gives a nonempty open
set. Choose an algebraically independent real tuple there
(the countably many rational polynomial zero sets have empty interior),
and a corresponding real root fulfilling the listed conditions.
Irreducibility over \(\Q(z)\) is preserved under the induced field
isomorphism on parameters, so adjoining that root gives an embedding
of \(F\) into \(\RR\). The finite positive Gram then gives the local
real model, with one extra unit coordinate for the two-valued tail.
This is not a specialization of all of \(K_0\).

In contrast \(V_0\perp\langle1\rangle^{(\N)}\), with the new unit bank
taken \emph{over \(K_0\)}, has a direct abstract obstruction.
For each \(n\) choose \(N^2>n\); \(1-nX_1^{-1}\) is a positive rational
combination of \(1\) and \(r_N^2\). Rule \eqref{fc:eq:meanrule} and square
multiplication give first \(-X_1^{-1}\) and then \(-X_1\) in
\(\{1\}^*\). The unit bank supplies the protected opposite-norm
argument at \(K_0e_1\), which any \(\sigma\)-complete target kills.
The names of the two banks must not be confused: this added
standard \(K_0\)-space is not the Hahn target \(\mathcal E\).

%% file: sections/14-affine.tex
\section{Affine diagonal forms: the specialization question}
Fix an ordering of $K=\Q(t)$ and a finite or countably infinite perpendicular basis of an algebraic $K$-space $V$. Let its squared norms be $q_i(t)=a_i+b_i t$, with $a_i,b_i\in\Q$, strictly positive in the chosen ordering. Let $L=\FC(V)$ consist of finite-dimensional subspaces and their internal perpendiculars.
\begin{theorem}\label{affine:all}
The following are equivalent: (i) $L$ embeds in a $\sigma$-complete orthomodular lattice by a map preserving $0,1$, binary lattice operations and orthocomplement; (ii) it so embeds in the closed-subspace lattice of a real Hilbert space; (iii) at one transcendental $r\in\R$, all $q_i(r)$ are positive or all are negative.
\end{theorem}
The real field embedding $t\mapsto r$ need not preserve the initial ordering. Nor must the ortholattice embedding preserve countable joins. We first establish a positive-sign theorem at the right-zero germ; Section~\ref{affine:cuts} then proves Theorem~\ref{affine:all}.
At $0^+$, positivity of an affine coefficient is equivalent to $a_i>0$, or $a_i=0$ and $b_i>0$. Finite Gram projection splits every finite side orthogonally. All finite operations can be computed in a common finite coordinate block with an orthogonal tail either full or empty; in particular $L$ is a bounded modular ortholattice.
\begin{theorem}[Right-zero germ]\label{affine:main} For the ordering at $0^+$,
The following are equivalent:
\begin{enumerate}
\item $L$ embeds in some $\sigma$-complete orthomodular lattice.
\item $L$ embeds in the closed-subspace lattice of a real Hilbert space.
\item There is a transcendental $r\in\R$ such that $a_i+b_i r>0$ for every $i$.
\end{enumerate}
\end{theorem}
For example, with one weight $t$ and the others $a_i-b_i t$ where $a_i,b_i>0$, the exact condition is $\inf_i a_i/b_i>0$. The instance $a_i=1/i$, $b_i=1$ together with the optional constant $1$ was treated in \cite{src-bank} by a reserve construction using the precise indices $i$. Arbitrarily small $a_i/b_i$ alone give no such prescribed indices. The rational construction below replaces that arithmetic; the no-anchor branch uses a different mechanism.

The easy implications are (3)$\Rightarrow$(2)$\Rightarrow$(1). Evaluation at a transcendental real number is an injective field map $K\to\R$. Extend scalars and complete in the specialized positive form. Send a finite side to its finite-dimensional real span, and its old perpendicular to the perpendicular of that span. In a finite coordinate block scalar extension preserves and reflects linear relations, intersections and perpendiculars; every finite operation has one common such block, and its orthogonal tail is either full or zero. This proves preservation and injectivity, including the finite-dimensional case.
\section{A reservoir from threshold zero}\label{affine:sec:reservoir}
In this section suppose we have an old vector $B$ of norm square $t$ and perpendicular coordinates $C_n$ orthogonal to $B$, of norm squares $A_n-B_n t$, with $A_n,B_n\in\Q_{>0}$ and $\inf A_n/B_n=0$. Other coordinates need not be used. On the rational span of the $C_n$ put
\[
 Q_0(x)=\sum B_n x_n^2,\qquad Q_1(x)=\sum A_n x_n^2,\qquad s_n=A_n/B_n .
\]
The squared norm is $Q_1-tQ_0$. We use Meyer's theorem that every nondegenerate indefinite rational quadratic form in at least five variables has a nonzero rational zero (see the opening of Davenport \cite{affine-meyer}).
\begin{lemma}\label{affine:reservoir}
If four disjoint groups of five coordinates each contain slopes both above and below a rational $h>0$, with no equality, their union supports a rational vector with $Q_0=1$ and $Q_1=h$.
\end{lemma}
\begin{proof}
On each group $Q_1-hQ_0$ is indefinite and nondegenerate. Choose a nonzero rational zero there by Meyer, with $Q_0$-value $d_l>0$. The four vectors are orthogonal for both forms. Apply Meyer once more to $\sum_{l=1}^4d_l y_l^2-z^2$. In any nontrivial rational solution $z\ne0$. Combining the four vectors with coefficients $y_l/z$ proves the claim.
\end{proof}
Divide a subsequence of slopes tending to zero into three disjoint infinite pools, each still tending to zero: chart, high reserve and low reserve. In the high pool at stage $i$, first choose 48 unused above-candidates; choose rational $h_i>0$ below their least slope. Complete each candidate to a group of five with four fresh below-$h_i$ coordinates. Lemma~\ref{affine:reservoir} produces 12 disjoint units of common level $h_i$, i.e. three blocks of four. Next choose a new chart coordinate $c_i$ with slope $<h_i/2$; write its norm $g_i=A_i'-B_i't$. This notation labels the chosen subsequence and does not change its coefficients. In the low pool, for any finite demand for units, select enough above-candidates first and then a rational $\varepsilon>0$ below their least slope \emph{and} any prescribed positive bound. Complete each group with fresh below-candidates. We obtain that many doubly orthogonal units at level $\varepsilon$. Pools are disjoint, and no object or future high choice uses the low pool.
\begin{lemma}\label{affine:copies}
For arbitrary rational scores $s_{il}$, $1\le l\le3$, there exist old vectors $p_{il}$ orthogonal to the entire chart, with
\[
 (p_{il},p_{jk})=\delta_{ij}\delta_{lk}g_i,\qquad (B,p_{il})=t s_{il}.
\]
\end{lemma}
\begin{proof}
Order the finitely many slots of any prefix. In this proof subscripts refer to slots, repeating $A_i',B_i',h_i$ three times. Let $s$ be the column of scores, $D_1=\diag(A'_i)$, and $G=\diag(B'_i)+ss^{\mathsf T}$. For sufficiently small $\varepsilon$, rational $LDL^{\mathsf T}$ writes $D_1-\varepsilon G=\sum_j L_j$ as positive rank-one rational pivot terms, continuously dependent on $\varepsilon$ near zero. At zero they are just the successive diagonal terms. On high block $j$ realize coefficient Gram $L_j/(h_j-\varepsilon)$ by the rational four-square theorem, applied to the positive rational pivot (multiply by a square to clear denominators). At zero the sum of these coefficient Grams is $\diag(A'_i/h_i)<\diag(B'_i)/2$ in positive-definite order. Hence the residual $G-\sum_jL_j/(h_j-\varepsilon)$ is positive definite for all sufficiently small $\varepsilon$. Choose a common low pool at such an $\varepsilon$ as above and realize the residual exactly by $LDL^{\mathsf T}$ and four squares per pivot. The combined tuple $y_j$ has coefficient Gram $G$ and intercept Gram
\[
 \varepsilon G + \sum_j (h_j-\varepsilon) L_j/(h_j-\varepsilon)=D_1 .
\]
Adding $s_j B$ to each $y_j$ gives exactly the desired Gram and scores, including between different copies.

To align successive prefixes, match the tuple $(B,p_1,\ldots,p_k)$ of a previous realization with the same portion of a longer one. After earlier entries match, the difference of the next two vectors is perpendicular to the matched prefix. If nonzero its norm is nonzero by germ positivity; reflection in its perpendicular sends the new vector to the previous one. Otherwise no reflection is needed. Each reflection fixes the whole chart, as its normal is supported in the reserve plus $KB$. This finite induction at each extension produces one coherent countable family of \emph{old} vectors without taking an infinite vector sum.
\end{proof}
\section{Two internal projections}
Assume an embedding $h:L\hookrightarrow S$ as in (1). Write $\widehat x=h(Kx)$, $b=\widehat B$, $D=\bigvee_i\widehat c_i$ and $E=D\vee b$. All joins hereafter are taken in $S$. The Sasaki map $\pi_p x=p\wedge(x\vee p^\perp)$ preserves existing joins and satisfies $\pi_p x\perp y\Leftrightarrow x\perp \pi_p y$, by the Sasaki adjunction. For $p\le q$, $\pi_p\pi_q=\pi_p$: use $\pi_qx\vee q^\perp=x\vee q^\perp$. If an old vector splits $x=u+v$ with $\widehat u\le p$, $\widehat v\le p^\perp$, then $\pi_p\widehat x=\widehat u$. Indeed $\widehat x\vee p^\perp=\widehat u\vee p^\perp$ by the two old relations $x=u+v$, $u=x-v$. No atomicity is required.
\begin{lemma}\label{affine:stagger}
For $u_i=c_i/g_i$ one has $\bigvee_i\widehat{u_i-u_{i+1}}=D$.
\end{lemma}
\begin{proof}
Let $X=\bigoplus_{i\ge1}\Q c_i$ and $J(U)=\bigvee_{x\in U}\widehat x$. Take $U_0,U_1\le X$ requiring equal coefficients on consecutive pairs starting at odd, respectively even, indices; the first index is free for $U_1$. Their algebraic intersection is zero by finite support. We show their grades have zero meet, reproducing the needed special argument from \cite{src-bank}.

Fix $k$ and extend from $U_0\oplus U_1$ a rational functional $a$ zero on $U_0$ and equal to the $k$th coordinate on $U_1$. Choose one copy $z_i$ from Lemma~\ref{affine:copies} with these scores, and put $\Delta_a=\bigvee_i\widehat{c_i+z_i}$, $\Psi=\pi_E\pi_{\Delta_a}$. Splitting along $c_i\pm z_i$, then splitting off the component perpendicular to $E$, yields $\Psi\widehat x=\widehat{x+a(x)B}$ on $X$. On $[0,D]$ its horizontal part $C=\pi_D\Psi=\pi_D\pi_{\Delta_a}$ is self-adjoint for orthogonality and reflects zero. For the latter, $D\wedge\Delta_a^\perp=0$ since the projections of all diagonals onto $D$ generate $D$. Also $\Delta_a\wedge D^\perp=0$: a subgrade there is orthogonal to every $\widehat c_i$ and $\widehat{c_i-z_i}$, hence to $\widehat z_i$ and all of $\Delta_a$. These identities give zero reflection for the two successive projections.

Let $Y=J(U_0)\wedge J(U_1)$. Since $C$ fixes all old rational lines in $X$ and preserves joins, $CY\le Y$. Put $v=Y\wedge(CY)^\perp$. By self-adjointness $Cv\perp Y$, but $Cv\le Y$; zero reflection gives $v=0$, whence $CY=Y$. Also $\Psi Y\le D$ from $a|_{U_0}=0$, so $\Psi Y=Y$. By its action on $U_1$ the same grade lies below $D_{\ne k}\vee\widehat{c_k+B}$, where $D_{\ne k}=\bigvee_{i\ne k}\widehat c_i$. This grade meets $D$ in $D_{\ne k}$: the two residual old lines are perpendicular to the common summand and have zero meet, so cancel it in its commuting interval. Thus $Y\perp\widehat c_k$ for each $k$ and $Y=0$. On each pair the line of $c_i+c_{i+1}$ is perpendicular to that of $u_i-u_{i+1}$, and they span that pair plane. Their two joins across each disjoint pairing are complementary in $D$ (include the singleton on the equal-coefficient side for the second pairing). The zero intersection just proved says precisely that the two joins of inverse-weight differences together generate $D$.
\end{proof}
\begin{lemma}\label{affine:negative}
An anchor $B$ and a decreasing-weight subfamily with zero threshold infimum as in Section~\ref{affine:sec:reservoir} preclude an embedding of $L$ into any $\sigma$-complete orthomodular lattice.
\end{lemma}
\begin{proof}
Use three simultaneous scores $A_i',B_i',0$. Set $\alpha=2/(2+t^2)$, $\beta=-t\alpha$, $\gamma=-t^2/(2+t^2)$; their squares sum to one. Then
\[
 w_i=(\alpha p_{i1}+\beta p_{i2}+\gamma p_{i3})/g_i
\]
has the same Gram as $u_i$, namely $\delta_{ij}/g_i$, and is orthogonal to every $u_j$. Moreover $(B,w_i)=t(\alpha A'_i+\beta B'_i)/g_i=t\alpha$. Put $\Delta=\bigvee_i\widehat{u_i+w_i}$ and $P=\pi_E\pi_\Delta$. For any finite coefficients $x_i\in K$, splitting along the sums and differences and then off $w_i-\alpha B$ gives
\[
 P\widehat{\textstyle\sum x_i u_i}
   =\widehat{\textstyle\sum x_i u_i+\alpha(\sum x_i)B}.
\]
Hence $P$ fixes every consecutive difference in Lemma~\ref{affine:stagger} and therefore $P(D)=D$. Yet $P\widehat{u_i}=\widehat{u_i+\alpha B}$ is not below $D\perp b$; its old pairing with $B$ is nonzero. This contradicts monotonicity.
\end{proof}
\section{Removing the anchor}
\begin{proof}[Proof of Theorem~\ref{affine:main}, necessity]
Assume that (3) fails. If $a_j=0$ for some $j$, multiply the \emph{entire} form by $1/b_j>0$, leaving its ortholattice unchanged and making that axis an anchor of norm square $t$. Among $b_i<0$ the infimum of $a_i/(-b_i)$ must be zero, since otherwise every weight would be positive at some sufficiently small positive transcendental number. The decreasing coordinates and the anchor satisfy Lemma~\ref{affine:negative}; other coordinates are immaterial.

Suppose instead that every $a_i>0$. If either sign of slope occurred only finitely often, a sufficiently small transcendental $r$ on the appropriate side of zero would work. In fact (3) fails exactly when both infima $\inf_{b_i<0}a_i/(-b_i)$ and $\inf_{b_i>0}a_i/b_i$ are zero, with the infimum of the empty set taken as $+\infty$. Then the only common point of strict positivity is the rational number zero, unavailable for field evaluation. In particular there are infinitely many indices of each nonzero slope sign.

Form infinitely many disjoint blocks, each made of four groups of five old axes, every group containing both slope signs and no zero slope. On each group Meyer's theorem applied to $\sum b_i x_i^2$ gives a nontrivial slope-zero vector, of positive rational squared norm $d_l=\sum a_i x_i^2$. Applying Meyer to $\sum_{l=1}^4d_l y_l^2-z^2$ and dividing by $z\ne0$ yields an old unit vector in the block. These units form a \emph{split} orthonormal sequence: each finite block is its chosen unit line plus a finite-dimensional positive perpendicular, which diagonalizes by Gram--Schmidt without square roots; unused coordinates are already diagonal. Thus $V$ is an algebraic orthogonal sum of an infinite unit bank and a diagonal remainder. The split-bank criterion \cite[Theorem~1(i)]{affine-split} now says that a bounded finitary embedding into a $\sigma$-complete orthomodular lattice requires a real field embedding of $K$ positive on every nonzero represented squared norm. Such an embedding fixes $\Q$ and sends $t$ to a transcendental real number; in particular it makes every original $q_i$ positive. This contradicts failure of (3).
\end{proof}
The two mechanisms are distinct: one uses a bank of old unit lines, the other can operate without one. Neither a common target scalar field nor preservation of countable joins by the source has been assumed. The general specialization problem for countably many arbitrary rational-function weights is not settled by Theorem~\ref{affine:main}.
\section{Arbitrary orderings and the sign at infinity}\label{affine:cuts}
\begin{proof}[Proof of Theorem~\ref{affine:all}]
If (iii) holds, evaluate at $r$ and, if the common sign is negative, multiply the real form by $-1$. This does not change perpendiculars. The finite-block argument following Theorem~\ref{affine:main} gives (ii), and (ii) gives (i). Conversely assume (i). Read the position of $t$ relative to the rationals in the distinguished ordering. We need only the cut for affine signs; an algebraic irrational cut need not by itself specify the entire ordering.

\emph{Finite rational cut $\theta$.} The transcendental $t$ differs from $\theta$. Take $s=t-\theta$ or $s=\theta-t$, whichever is positive; then $s$ is a positive infinitesimal and $K=\Q(s)$. Translate or reverse all affine weights and use Theorem~\ref{affine:main} for $s$ at $0^+$. This gives a transcendental specialization with common positive sign for the original weights.

\emph{Finite irrational cut $\theta$.} Every lower rational root $-a_i/b_i$ for $b_i>0$ lies strictly below $\theta$; each upper root for $b_i<0$ lies strictly above it. Zero-slope weights are positive constants. If there are only finitely many negative-slope indices, choose a transcendental $r>\theta$ below all the upper roots; if none, just take $r>\theta$. With only finitely many positive-slope indices choose $r<\theta$ symmetrically. If both slope signs occur infinitely often, the four groups of five in the proof of Theorem~\ref{affine:main} again supply a split unit bank. Indeed each slope-zero vector now has positive \emph{constant} squared norm because the whole form is positive in the chosen ordering, even if individual intercepts are not positive. Use the split-bank theorem \cite[Thm.~1(i)]{affine-split} to obtain a real field embedding positive on all weights. This argument includes an irrational algebraic $\theta$ isolated by the infinite list of inequalities: evaluation at that $\theta$ itself would not be an injection of fields.

\emph{Infinite cut.} Set $\eta=1$ for $+\infty$, $\eta=-1$ for $-\infty$, and let $s=\eta/t>0$. Again $K=\Q(s)$ with $s$ positive infinitesimal. Multiply the whole form by $s$, which leaves the original ortholattice unchanged. The new coefficients are $s q_i(\eta/s)=a_i s+\eta b_i$, rational affine and positive at $0^+$. Theorem~\ref{affine:main} gives transcendental $u$ with $u q_i(\eta/u)>0$ for all $i$. Thus at the transcendental $r=\eta/u$ all original values have the same sign as $u$. This need not be positive: for $t$ positive infinite the weights $t-n$ ($n\ge1$) are all positive in the initial ordering, admit no common positive real value, and are all negative at every negative transcendental value.
\end{proof}
A common nonzero scalar factor and nonzero square factors on the individual weights do not change the common-sign condition. They amount, respectively, to rescaling the entire form and changing the basis. Thus the theorem also applies to such presentations of an affine family (with the affine form oriented positively in the distinguished order). No general conclusion follows for nonlinear weights that do not admit this normalization.

%% file: sections/15-bank.tex
\section{An explicit bank-free affine example}
Let $K=\Q(t)$ be ordered by signs immediately to the right of zero. In the algebraic $K$-space $V$ take a perpendicular basis $A,B,C_n$ $(n\ge1)$ with
\[
              (A,A)=1,\qquad (B,B)=t,\qquad (C_n,C_n)=1/n-t.
\]
The symmetric form is positive definite for this order. Let $L=\FC(V)$ consist of the finite-dimensional subspaces and their internal perpendiculars. Finite Gram projection splits each finite side orthogonally. Any finite family of sides lies in a finite coordinate space together with either all or none of its orthogonal tail. Hence $L$ is a countable bounded modular ortholattice.

\begin{theorem}\label{bank:main}
There is no embedding $L\hookrightarrow S$ preserving the bounds, the binary lattice operations and orthocomplement into any $\sigma$-complete orthomodular lattice $S$.
\end{theorem}
Earlier work on this affine example transported norms in specified classes of targets \cite{bank-transport} and excluded indefinite real spatial models with internal countable joins \cite{bank-spatial}. The target in Theorem~\ref{bank:main} is abstract: old lines may have non-atomic images, and countable joins are computed inside $S$. A common Sasaki projection onto the anchor for the original square rows was obtained in \cite{bank-shadow}, but did not identify a scalar norm in $S$. The proof here uses neither a target norm nor a target coordinatization. The source already has no common positive real specialization: $t$ would have to lie strictly between zero and $1/n$ for all $n$.

\begin{proposition}\label{bank:local}
Every finitely generated subalgebra of $L$ embeds in the lattice of subspaces of a finite-dimensional real Hilbert space. No infinite perpendicular family of nonzero old vectors can have constant squared norm.
\end{proposition}
\begin{proof}
Choose a finite coordinate space $F$ supporting the finite sides of the generators (take the finite perpendicular side for a cofinite generator). The generated subalgebra lies in the product of the old subspace lattice of $F$ and a two-element tail flag. Choose a transcendental real $s>0$ smaller than every $1/n$ appearing in $F$. Evaluation gives a field embedding $K\to\R$, positive on all diagonal coefficients of $F$. Extension of scalars preserves finite subspace sums, intersections and orthocomplements by finite linear algebra. Add one perpendicular real line for the tail flag, obtaining the asserted representation.

If infinitely many old perpendicular vectors had the same nonzero squared norm $q(t)$, take a small transcendental $s>0$ with $q(s)>0$, possible by the germ order. Scalar evaluation preserves their finite Gram matrices. The specialized form on the algebraic space has finite positive index: only $A,B$ and finitely many $C_n$ have positive square. A positive definite subspace injects into that finite-dimensional positive coordinate part by projection. Arbitrarily large positive definite Gram matrices are therefore impossible.
\end{proof}

\section{A finite Gram construction}
Suppose, toward a contradiction, that $h:L\hookrightarrow S$ is an ordinary embedding. Put $\widehat v=h(Kv)$, with $\widehat 0=0$, and $b=\widehat B$. Fix a sufficiently late tail of square coordinates
\[
 c_i=C_{i^2},\qquad d_i=i^{-2},\qquad g_i=d_i-t,\qquad
 X=\bigoplus_{i\ge m}\Q c_i,\qquad D=\bigvee_{i\ge m}\widehat{c_i}.
\]
Here $D\perp b$. We call the following finite number of simultaneously realized copies a family of copies, not an infinite orthonormal bank.

\begin{lemma}\label{bank:copies}
For any fixed positive integer $r$, increase $m$ if needed. For rational scores $a_{ik}$, $i\ge m$, $1\le k\le r$, there are old vectors $p_{ik}$ perpendicular to the square coordinates such that
\[
      (p_{ik},p_{jl})=\delta_{ij}\delta_{kl}g_i,\qquad
                         (B,p_{ik})=t a_{ik}.
\]
All scores refer to the same $B$.
\end{lemma}
\begin{proof}
On the rational $C$ coordinates the old form is the intercept form $D_0=\diag(1/n)$ minus $t$ times the coefficient form $I$. We give the details of the reserve construction used in \cite{bank-shadow,bank-oblique}, keeping $r$ copies in one Gram matrix.

At each $i$ reserve $r$ disjoint four-vector blocks, with coefficient Gram $I$ and intercept Gram $h_i I$, $h_i>2d_i$. To do so take $4r$ distinct positive rational $3$-adic units $q<1$ close to $1$ with $q\equiv1\pmod 3$. The numbers $r_q=16q/(25q-9)>1$ are distinct $3$-adic units and satisfy $9/q+16/r_q=25$. Thus $(3C_{Nq}+4C_{Nr_q})/5$ has coefficient square one and intercept $1/N$. If $M$ is a common denominator prime to three, there are order $i^2$ choices $N=3M(1+3l)<i^2/2$ against $O(i)$ collisions with earlier supports. All these indices have valuation one and avoid square indices. Similarly any finite number of fresh pairwise perpendicular coefficient units with common arbitrarily small intercept $\varepsilon=1/N$ is available using enough pairs and $N=27M'(1+3l)$ of valuation three. These low supports avoid all highs, squares and previously reserved low indices. Take $m$ large once, independent of the scores.

For a finite prefix of slots let $a$ be their combined score column, $G=I+aa^{\mathsf T}$ and $D_1=\diag(d_i)$ with each weight repeated as required. For small positive $\varepsilon$ use rational $LDL^{\mathsf T}$ to write $D_1-\varepsilon G=\sum_k L_k$ with positive rank-one pivots. On high block $k$ of weight $h_k$ (the weight for its index) realize coefficient Gram $L_k/(h_k-\varepsilon)$ by four rational squares. At $\varepsilon=0$ the sum of these Grams is $\diag(d_i/h_k)$. Thus $G-\sum_k L_k/(h_k-\varepsilon)$ is positive definite for small $\varepsilon$, by continuity of finite positive pivots. Realize this residual rational Gram on a fresh low block of weight $\varepsilon$ by $LDL^{\mathsf T}$ and four squares per pivot. The resulting tuple $y_k$ has coefficient Gram $G$ and intercept Gram $D_1$. Adding $a_k B$ gives the required old Gram $D_1-tI$ and scores. The rank-one term $aa^{\mathsf T}$ supplies the cross-pairings between \emph{all} slots.

Successive finite realizations can be made consistent. Match the previously chosen prefix and the corresponding part of a new realization including $B$ as the first fixed vector. Their Gram matrices agree. After earlier entries match, the difference of the next two equal-norm vectors is perpendicular to the fixed prefix. If the difference is nonzero, reflection in its perpendicular sends the new vector to the old one; if zero, use the identity. All normals are in the reserve plus $KB$, hence perpendicular to the square chart. Iterating finite alignments leaves each old entry eventually fixed. No infinite sum of old vectors is taken.
\end{proof}

\section{Two complementary staggered tests}
The Sasaki map $\pi_p x=p\wedge(x\vee p^\perp)$ preserves existing joins and is self-adjoint for perpendicularity; $\pi_p\pi_q=\pi_p$ for $p\le q$. We use the following finite splitting repeatedly. If old $x=u+v$ with $\widehat u\le p$, $\widehat v\le p^\perp$, then $\widehat x\vee p^\perp=\widehat u\vee p^\perp$: the first inclusion follows from $x=u+v$, the reverse from $u=x-v$. Orthomodularity gives $\pi_p\widehat x=\widehat u$. This does not assume any target grade is an atom.

For rational $U\le X$ write $J(U)=\bigvee_{x\in U}\widehat x$. Let $U_0$ require equal consecutive coefficients on pairs starting at $m,m+2,\ldots$, and $U_1$ on pairs starting at $m+1,m+3,\ldots$, leaving $m$ free in $U_1$. Since vectors have finite support, $U_0\cap U_1=0$. Thus $J(U_0)\wedge J(U_1)=0$ by \cite[Thm.~1.1]{bank-rational}. We supply its direct special-case proof so the main argument is self-contained.

\begin{lemma}\label{bank:stagger}
With $u_i=c_i/g_i$ one has
\[
                 \bigvee_{i\ge m}\widehat{u_i-u_{i+1}}=D .
\]
\end{lemma}
\begin{proof}
First put $Y=J(U_0)\wedge J(U_1)$ and fix $k$. Choose a rational functional $a$ zero on $U_0$ and equal to the $k$th coordinate on $U_1$, by extending from their algebraic direct sum. Lemma~\ref{bank:copies} gives a single copy $z_i$ for these scores. Set $\Delta_a=\bigvee_i\widehat{c_i+z_i}$, $E=D\vee b$ and $\Psi_a=\pi_E\pi_{\Delta_a}$ on $[0,D]$. The old perpendicular splitting on $c_i\pm z_i$ and the fact that $z_i-a(c_i)B\perp E$ (in old-line notation) give
\[
                  \Psi_a\widehat x=\widehat{x+a(x)B}\qquad(x\in X).
\]
Its horizontal compression $C=\pi_D\Psi_a=\pi_D\pi_{\Delta_a}$ is self-adjoint and reflects zero. Indeed $D\wedge\Delta_a^\perp=0$ since the projections of the diagonals onto $D$ span $D$. Also $\Delta_a\wedge D^\perp=0$, since a subgrade there is perpendicular to $c_i$ and $c_i-z_i$ for each $i$, hence to $z_i$ and to $\Delta_a$. These two identities imply zero reflection. $C$ fixes each $J(U_l)$ by its action on old lines, hence $CY\le Y$. The remainder $v=Y\wedge(CY)^\perp$ satisfies $Cv\le Y$ and $Cv\perp Y$ by adjunction, so $v=0$ and $CY=Y$. Since $a|_{U_0}=0$, $\Psi_aY\le D$ and consequently $\Psi_aY=Y$.

Write $D_{\ne k}=\bigvee_{i\ne k}\widehat c_i$. The image of $J(U_1)$ is below $D_{\ne k}\vee\widehat{c_k+B}$, while $Y\le D_{\ne k}\vee\widehat c_k$. The two latter grades have meet $D_{\ne k}$: both residual lines are perpendicular to that block and have zero old meet. One may cancel their common perpendicular summand in its commuting interval. Thus $Y\le D_{\ne k}\perp\widehat c_k$ for every $k$, proving $Y=0$.

In each pair plane the line of $c_i+c_{i+1}$ is perpendicular to $u_i-u_{i+1}$, since $(c_i,u_i)=1$. The two nonzero lines span the plane. Splitting into the orthogonal pair planes, including the singleton at $m$ for $U_1$, shows $J(U_l)$ is the perpendicular in $D$ of the join of the inverse-weight differences on its parity. The two complementary grades have zero common kernel by $Y=0$, proving the claimed join. This uses the original rational chart only: the lines of $u_i$ and $c_i$ coincide, but their rational linear combinations need not.
\end{proof}

\section{A projection which fixes the differences}
\begin{proof}[Proof of Theorem~\ref{bank:main}]
Use Lemma~\ref{bank:copies} for three simultaneous scores $d_i,1,0$. The three coefficients
\[
 \alpha=\frac{2}{2+t^2},\qquad
 \beta=\frac{-2t}{2+t^2},\qquad
 \gamma=\frac{-t^2}{2+t^2}
\]
satisfy $\alpha^2+\beta^2+\gamma^2=1$ and $\beta=-t\alpha$. Set
\[
                      w_i=\frac{\alpha p_{i1}+\beta p_{i2}+\gamma p_{i3}}{g_i}.
\]
Then $(w_i,w_j)=(u_i,u_j)=\delta_{ij}/g_i$, $w_i\perp u_j$, and
\[
                  (B,w_i)=t(\alpha d_i+\beta)/g_i=t\alpha .
\]
Thus $w_i-\alpha B$ is perpendicular to the entire old square chart and to $B$. The new family has the \emph{reciprocal} norms, but its scores against the very same anchor are constant and nonzero.

Let $\Delta=\bigvee_i\widehat{u_i+w_i}$ and $\Psi=\pi_E\pi_\Delta$ on $[0,D]$. For finite $K$-coefficients $q_i$, put $u=\sum_i q_i u_i$ and $w=\sum_i q_i w_i$. The old decomposition $u=(u+w)/2+(u-w)/2$ gives $\pi_\Delta\widehat u=\widehat{u+w}$: the first line is below $\Delta$, the second perpendicular to every diagonal. Splitting off $w-\alpha(\sum_i q_i)B$ in the second projection gives
\[
                  \Psi\widehat u=\widehat{u+\alpha(\sum_i q_i)B}.
\]
In particular $\Psi$ fixes every difference line in Lemma~\ref{bank:stagger}. It preserves their countable join, so $\Psi(D)=D$. But $\Psi\widehat{u_i}=\widehat{u_i+\alpha B}$ is not below $D$, since $D\perp b$ and the displayed old vector pairs nontrivially with $B$. This contradicts monotonicity and proves the theorem.
\end{proof}

The conclusion removes the spatial restriction for this particular space and does not require a norm or a state on $S$. It does not prove a common-positive-real-specialization criterion for arbitrary diagonal spaces over $\Q(t)$. The affine identity $g_i=d_i-t$ is used exactly where three simultaneous scores are combined.

%% file: sections/16-tail.tex
\section{Tail cones: the exact norm-representation criterion}
Let $K$ be an ordered field. Let $V$ be an algebraic orthogonal sum of at most countably many lines with chosen basis vectors $e_i$ of squared norms $q_i>0$. The chosen basis is part of the statement: a \emph{rational-coordinate} vector has the form $\sum x_i e_i$, $x_i\in\Q$, of finite support. Put $W=\operatorname{span}_{\Q}\{q_i\}\subset K$. For finite sets of indices $E$, define
\[
 C_E=\left\{\sum_{i\notin E} a_i q_i:a_i\in\Q_{\ge0}\text{ and finitely supported}\right\},\qquad C_*=\bigcap_{E\text{ finite}} C_E.
\]
This is an intersection of actual positive hulls, not of topological closures. In a fixed finite-dimensional rational coefficient space, allowing nonnegative real coefficients on a given finite support does not change membership for rational $w$: discard zero coefficients of a real solution and approximate in the rational affine solution space while preserving strict positivity.
\begin{theorem}\label{tail:main}
If $d=\dim_{\Q}W<\infty$, a prescribed $w>0$ belongs to $C_*$ if and only if there exist infinitely many rational-coordinate old vectors of squared norm exactly $w$ with pairwise disjoint finite supports.
\end{theorem}
The implication to cone membership is immediate: at least one support avoids any prescribed finite set, and rational squares are nonnegative rationals. The other direction must replace conic coefficients by squares without reusing a coordinate. Using identical coefficient values four times would often achieve this, but the list need not contain any repeated weights.

Our proof uses only the one-quadric rational isotropy theorem of Meyer (Davenport \cite{affine-meyer}) at each dimension reduction. The quantitative assertion below bounds the number of disjoint conic witnesses, not the size of any coefficients. Section~\ref{tail:sec:directions} gives an infinite-rank obstruction; Section~\ref{tail:sec:applications} separates the existence of a rational disjoint equal-norm family from the more general question of ortholattice embedding.
\section{Finite extraction by rational hyperplane sections}
Identify a rational coefficient space $U$ with its real scalar extension $U_{\R}$ when speaking of interiors. An \emph{interior packet} in $U$ is a finite collection of disjointly supported rational-coordinate vectors whose squared norms lie in $U$ and whose real positive cone contains a neighborhood of $w$ in $U_\R$. Distinct packets used together must have disjoint supports. For $w>0$ fixed in $U$ with $\dim U\ge2$, choose a nonzero rational functional $L$ on $U$ annihilating $w$. Set $U'=\ker L$, $m=\dim U'$.
\begin{lemma}\label{tail:cut}
From $3(m+1)$ interior packets in $U$ one can produce an interior packet in $U'$ on their combined supports.
\end{lemma}
\begin{proof}
Every packet contains weights with both signs of $L$, since $w$ is an interior point and $L(w)=0$. Combine three packets for each of $m+1$ separate output slots. Each combined group thus has at least six nonzero $L$ coefficients with both signs. Its cone still contains $w$ in its interior.

Let $d_1,\ldots,d_m$ be a rational basis of $U'$. For rational $\varepsilon>0$ define $y_j=w+\varepsilon d_j$ for $1\le j\le m$ and $y_0=w-\varepsilon\sum_j d_j$. Choose $\varepsilon$ small \emph{after} the finitely many groups have been selected, so all $y_j$ are interior to all their cones. The $y_j$ form a full simplex with $w$ strictly inside it in $U'_\R$. In group $j$, with weights $Q_l$, write $y_j=\sum_l\lambda_l Q_l$ with \emph{all} $\lambda_l>0$: subtract a sufficiently small positive multiple of $\sum_l Q_l$, represent the remainder nonnegatively, and add back. Hence $x_l=\sqrt{\lambda_l}$ gives a real zero of
\[
 F(X)=\sum_l L(Q_l)X_l^2 ,
\]
nonzero on the coordinates with nonzero $L(Q_l)$.

We can approximate $x$ by rational \emph{exact} zeros of $F$. On its nonzero-coefficient coordinates $F$ is nondegenerate, indefinite and of rank at least five. Meyer supplies a nonzero rational null vector. The rational null vectors span this active space: complete the first one to a hyperbolic pair $e,f$ with $\langle e,f\rangle_F=1$ by subtracting half the companion's square times $e$. For rational $z$ perpendicular to the pair, $z+e-F(z)f/2$ is also null. Thus some active rational null vector $p$ has $\langle p,x\rangle_F\ne0$. Extend $p$ by zero on the radical. For a rational approximation $v$ to $x$, put
\[
                 v'=v-\frac{F(v)}{2\langle p,v\rangle_F}p .
\]
For $v$ close enough the denominator is nonzero, $F(v')=0$, and $v'\to x$. The bilinear form used here is the symmetric one with $F(y)=\langle y,y\rangle_F$.

Combining the group's old vectors with these rational coefficients gives an old vector of squared norm $y'_j=\sum_l(v'_l)^2Q_l$, exactly in $U'$ and arbitrarily close to $y_j$. Distinct groups have disjoint supports. Make the approximations close enough that the simplex of the $y'_j$ still contains $w$ strictly inside: its invertible affine-coordinate matrix and positive barycentric coordinates persist under a small perturbation in $U'_\R$. These $m+1$ outputs give the required packet.
\end{proof}
\begin{theorem}\label{tail:finite}
Put $M_1=N_1=4$ and, for $d\ge2$, $M_d=3dM_{d-1}$, $N_d=dM_d+N_{d-1}$. In coefficient rank at most $d$, if $N_d$ disjoint finite groups of axes each have $w$ in their positive cone, the union of those supports represents $w$ by a rational-coordinate vector.
\end{theorem}
\begin{proof}
In dimension one, each nonzero coordinate in a witness has weight $r_jw$ with $r_j>0$ rational. Take four, on disjoint supports. Meyer for $\sum_{j=1}^4r_j z_j^2-y^2$ yields a nontrivial rational zero with $y\ne0$, and division by $y$ gives square $w$. More generally in dimension $d$, $M_d$ \emph{interior} packets suffice: repeated application of Lemma~\ref{tail:cut} gives $M_{d-1}$ interior packets in dimension $d-1$, ending in the same normalization.

For general witnesses discard unused axes so that $w$ has a strictly positive representation on each. If their remaining joint span is $W$ of dimension $d$, select at most $d$ witnesses whose union spans $W$, successively adding a witness containing a new independent direction. Averaging the representations gives one strictly positive coefficient vector for $w$ on the combined packet. The coefficient map is onto $W_\R$, so a neighborhood of this vector maps onto a neighborhood of $w$ in $W_\R$. This is one interior packet. Repeat: either $M_d$ interior packets are obtained, or the remaining joint span drops to dimension at most $d-1$. In the latter case fewer than $dM_d$ witness sets have been consumed; at least $N_{d-1}$ still remain, so induction applies. If the initial rank is smaller, use induction directly.
\end{proof}
\begin{proof}[Completion of the proof of Theorem~\ref{tail:main}]
From $w\in C_*$ select $N_d$ finite conic witnesses successively, deleting the union of previously chosen supports at every step. Theorem~\ref{tail:finite} gives one exact vector. Delete its entire batch and repeat indefinitely. All representations so obtained are on disjoint supports.
\end{proof}
The rank-one bound four is sharp: for three axes of weight $7$, each single axis is a conic witness for $1$, but no rational triple can have sum of squares $1/7$. Otherwise multiplication by $49$ would express $7$ as a sum of three rational squares. On clearing denominators, an even denominator forces all numerators even modulo four; after their cancellation an odd denominator would give $7\bmod8$ as a sum of three squares, which is impossible. No optimality is asserted for $N_d$ when $d>1$.
\section{Directions, boundaries, and infinite coefficient rank}\label{tail:sec:directions}
For a geometric sufficient condition pick a rational basis of $W$ and use any Euclidean norm on $W_{\R}$. Suppose the normalized weights $q_i/\|q_i\|$ have $d$ linearly independent limits along sequences of distinct indices. Choose a rational functional $H$ strictly positive on these $d$ directions (by linear independence and rational approximation). Project them to $H=1$ and choose any rational $w$ in the interior of their simplex there. After each finite deletion one can take one remaining normalized axis near each vertex. Their projections onto $H=1$ retain strictly positive barycentric coordinates for $w$. Those coordinates are rational because the projected axes and $w$ are rational. Undoing their positive normalizations yields $w\in C_*$. Theorem~\ref{tail:main} applies, and the equality with a positive old squared norm ensures $w>0$ in $K$ (also immediate from a positive conic representation). This sufficient condition is not necessary: even when all directions converge to one ray, two-sided perturbations can leave $w$ in every tail cone.
\begin{example}\label{tail:infinite}
Let $K=\Q(t)$ at $0^+$, with two axes per $n\ge3$ of weights
\[
           q_n^+=1+\frac1{t+n},\qquad q_n^-=1-\frac2{t+n}.
\]
Every finite deletion leaves a pair, with $(2q_n^++q_n^-)/3=1$. Yet no rational-coordinate vector at all has square $1$: such a vector would require
\[
   \sum_n(x_n^2+y_n^2)+\sum_n\frac{x_n^2-2y_n^2}{t+n}=1 .
\]
Each pole forces $x_n^2=2y_n^2$, hence $x_n=y_n=0$ over $\Q$. The distinct simple poles also give infinite coefficient rank, despite the individual rational functions having degree one. Every positive transcendental specialization makes all the weights positive; absence of a rational equal-norm family here is not nonembeddability.
\end{example}
\section{Orthomodular applications, including a zero tail cone}\label{tail:sec:applications}
For a countable ordered field, write $\FC(V)$ for finite-dimensional subspaces and their internal orthogonal complements. An ordinary embedding preserves the bounds, binary joins and meets, and complement, not necessarily countable joins.
\begin{corollary}\label{tail:bank}
Suppose a subfamily of finite rational coefficient rank has a positive $w$ in its persistent cone. Then $\FC(V)$ embeds in an abstract $\sigma$-complete orthomodular lattice if and only if it embeds in a real Hilbert lattice, equivalently if some injection $K\to\R$ gives the \emph{entire} list of weights a single strict sign.
\end{corollary}
\begin{proof}
Divide the form by $w$, without altering perpendiculars. The disjoint vectors of Theorem~\ref{tail:main} form a split infinite unit family: each finite support block splits as the chosen unit line plus its finite positive perpendicular, diagonalized over $K$ by Gram--Schmidt. Keep all unused coordinates separately. The split-bank criterion \cite[Thm.~1(i)]{affine-split} yields a real field injection positive on all normalized weights, hence a common sign on the original list. Conversely scalar extension at such an injection and Hilbert completion give the desired embedding: after choosing the overall sign, take real spans on finite sides and Hilbert perpendiculars on cofinite sides. Each finitary operation is computed in one finite coordinate block with its remaining tail full or empty. No general nonembedding conclusion follows if the hypothesis fails; in particular arbitrary $K$-coordinate vectors may do more than rational-coordinate vectors.
\end{proof}
For instance take the three sequences over $\Q(t)$ at $0^+$, with $x_n=1/n$,
\[
  1+x_n t+x_n^2t^2,\qquad x_n+t+x_n^2t^2,\qquad x_n+x_n^2t-t^2 .
\]
Their limiting directions $1,t,-t^2$ are independent. The first sequence is always positive at real $t$; at any nonzero real $t$ the third is eventually negative. Thus the abstract embedding fails, although every finite list admits a positive real specialization. No real two-dimensional coefficient subspace contains infinitely many of these weights: each nonzero coefficient functional restricts on each sequence to a nonzero polynomial of degree at most two in $x_n$.
\begin{corollary}[Moving targets]\label{tail:moving}
Over $K=\Q(t)$ at $0^+$, suppose an axis of squared norm $t$ is present. For each $m$ suppose $N_d$ disjoint groups in coefficient rank at most $d$ each conically represent $w_m=A_m-B_m t$ with $A_m,B_m>0$ rational. The sets of coordinates are disjoint across $m$ and from the anchor. If $\inf_m A_m/B_m=0$, then $\FC(V)$ has no ordinary embedding in any $\sigma$-complete orthomodular lattice.
\end{corollary}
\begin{proof}
Theorem~\ref{tail:finite} supplies old perpendicular vectors of squares $w_m$, all perpendicular to the anchor. Their span together with the anchor is forbidden by the affine specialization theorem \cite[Thm.~1.2]{src-affine}. Its finite--cofinite ortholattice embeds into the original one: split off each chosen line in its own finite support block, and send finite subspaces to themselves and their internal perpendiculars to the ambient perpendiculars. Binary operations agree blockwise with a full or empty remaining tail.
\end{proof}
To see a genuine zero persistent cone in Corollary~\ref{tail:moving}, take the anchor and, for $h_m=1/m$ and $1\le j\le N_3$, a pair of squares
\[
       h_m-t+jh_m^2t^2,\qquad h_m-t-2jh_m^2t^2 .
\]
Their conic coefficients $2/3,1/3$ give $h_m-t$, although a rational-coordinate representation on a single such pair would force $x^2=2y^2$. All weights are germ-positive and the corollary excludes an embedding. Delete the anchor and all $m<m_0$. In any remaining nonzero conic combination the $t$ coefficient is $-c<0$ and the intercept divided by $c$ is a strictly positive weighted average of the $h_m$, at most $1/m_0$. Thus $C_*=\{0\}$. No two-dimensional real coefficient subspace contains an infinite subfamily here either, by the same degree-two polynomial test for each of finitely many $j$ and signs. This example does not decide the general case in which the persistent cone vanishes.

%% file: sections/17-anti.tex
\section{Antipodal norm limits: obstruction and examples}
Fix any ordering of $K=\Q(t)$. Let $V$ be a countable algebraic orthogonal sum with positive squared basis norms. All vectors have finite support; write $Q(v)$ for the squared norm. The lattice $\FC(V)$ consists of the finite-dimensional subspaces and their internal perpendiculars. Embeddings preserve $0,1$, binary meets and joins, and orthocomplement; we do not require preservation of countable joins.

Given a finite-dimensional rational function space $W\subset K$ and a finite coordinate set $F$, put
\[
 C_F(W)=\operatorname{cone}_{\Q_{\ge0}}\{Q(v):Q(v)\in W,\ \operatorname{supp}(v)\cap F=\varnothing\}.
\]
The closure below is Euclidean in $W_\R=W\otimes_{\Q}\R$. This is coefficientwise convergence in any rational basis. Rationally independent rational functions remain linearly independent over $\R$, as one sees by clearing a common denominator.
\begin{theorem}\label{anti:main}
Let $B\ne0$, $A=Q(B)\in W$. If $-A\in\overline{C_F(W)}$ for each finite $F$ containing $\operatorname{supp}(B)$, then $\FC(V)$ does not embed into any $\sigma$-complete orthomodular lattice.
\end{theorem}
Here $W$ need not contain the original basis weights. In particular, different indices may use different $K$-multipliers of their axis vectors. In \cite[Thm.~1.1]{src-tail}, membership of a \emph{positive} value in every actual coordinate cone yields infinitely many equal norms. The present condition instead tests the \emph{negative} of an actual value in the \emph{closures}; the resulting norms need not be equal.

For the simplest example take $t=0^+$, one basis weight $t$ and weights $\alpha_i-t+\beta_i t^2$ with positive rational $\alpha_i\to0$ and arbitrary rational $\beta_i\to0$. The latter weights converge to $-t$, so Theorem~\ref{anti:main} applies without any sign condition on $\beta_i$. For $\alpha_i=1/i,\ \beta_i=1/i^2$, every finite list admits positive real specializations, and no positive conic combination of the latter weights cancels its quadratic coefficient. Multiplying the $i$th such weight by $t^{2i}$ even destroys finite coefficient rank for every infinite sublist, without changing the obstruction: the $i$th axis vector times $t^{-i}$ recovers the original value. In Section~\ref{anti:application} two distinct limiting directions suffice although their untwisted coordinate cones do not approach $-t$.

\section{Extracting exact repeated values}
We use the finite extraction theorem \cite[Thm.~2.2]{src-tail}: for each rational coefficient rank $d$ there is an $N_d$ such that $N_d$ disjoint finite groups of perpendicular coordinate vectors, each group conically representing the same positive $w$, yield one rational-coordinate vector of square $w$ on their union. We explain how to reach its hypotheses even with overlapping supports.

\begin{lemma}\label{anti:color}
Let $w$ belong to the cones of $d$ finite sets of rational vectors in a rational space of dimension $d$. One can choose at most one vector from each set so that their joint cone contains $w$.
\end{lemma}
\begin{proof}
This is the conic colorful Carath\'eodory argument (cf.~\cite{anti-barany}). Among all such mixed cones minimize the distance of $w$ to the cone. For the nearest point $y$ put $u=w-y$. If $u\ne0$, the projection inequalities give $\langle u,y\rangle=0$ and $\langle u,x\rangle\le0$ on the cone. A minimal representation of $y$ uses at most $d-1$ independent rays in $u^\perp$. The cone of an unused color contains $w$, and $\langle u,w\rangle=\|u\|^2>0$; hence some ray $g$ of that color has $\langle u,g\rangle>0$. The retained rays and $g$ contain $y+\varepsilon g$, closer to $w$ for small $\varepsilon>0$. This contradiction proves the claim. An independent subcone gives rational coefficients for rational $w$.
\end{proof}

Call a finite set of vectors and their nonnegative rational conic coefficients a \emph{packet}; its support is the union of their coordinate supports. Suppose disjoint packets give values $v_i\to-A$ in $W_\R$. They exist by the closure hypothesis, deleting all used coordinates at each stage. We may take $v_i\ne0$. Choose a rational basis $b_j$ of $W$ and set
\[
 U=1+\sum_j b_j^2,\qquad z=A/U,\qquad \phi_i=(v_i+A)/U .
\]
Each $b_j/U$ is bounded on the projective real line and extends across every apparent real pole. Thus $z,\phi_i$ are regular there, with $\phi_i\to0$ uniformly and in the finite-dimensional coefficient space $W/U$. In the specified ordering $\phi_i>z>0$. Divide the form by $U$ without changing perpendiculars.

\begin{lemma}\label{anti:five}
For all sufficiently large finite blocks of packets there is one rational convex average $h$ of their profiles $\phi_i$ and five disjointly supported actual vectors, on the block, of squared norm $h-z$ in the rescaled form.
\end{lemma}
\begin{proof}
Put $d=\dim_\Q W$ and take $D=d+1$. In affine dimension at most $D-1$, sufficiently many rational points have a common rational convex combination with $5dN_d$ disjoint witnesses. Indeed, $(D+1)^k$ points give $2^k$ witnesses by iterating Radon's partition \cite{anti-radon}: take $D+1$ disjoint blocks with $2^{k-1}$ representations each, and split a rational affine dependence among the resulting points into its positive and negative parts. At each slot the two sides have disjoint supports and give the same point. Apply this to the tagged profiles $(1,\phi_i)$ and take $2^k\ge5dN_d$. Because the coefficients of each witness sum to one, they conically represent $h-z$ by actual vector norms after composing with the packet coefficients.

In each batch of $d$ such witnesses, Lemma~\ref{anti:color} selects at most one old vector per witness. The chosen vectors, now on disjoint supports, conically represent the very same $h-z$. Different batches have disjoint supports. Apply finite extraction to five separate groups of $N_d$ thinned witnesses. Their old norm space has rank at most $d$, and $h-z>0$ in the specified ordering.
\end{proof}

\section{Separating the real zeros}
Choose a rational projective chart whose point at infinity is not a zero of $z$. Its real zero set $Z$ is finite. None of the $\phi_i$ is identically zero. At each $r\in Z$ pass to a subsequence with constant vanishing order $k_r$ and constant sign of the first nonzero local coefficient. Only finitely many orders occur, by the common-denominator degree bound for $W/U$. Fix one profile $H$ from this subsequence, not used for output, and let $d_r$ be the order of $z$ at $r$. Call $r$ active if $k_r<d_r$.

At an active point the functions $\phi_i/H$ are regular on a small fixed interval, positive at its center, and tend uniformly to zero; $z/H$ extends there with value zero at the center. At the other zeros the functions $\phi_i/z$ are regular near the point and tend uniformly to zero, and $H/z$ is regular. These estimates follow by dividing the fixed finite-dimensional coefficient subspace with the prescribed vanishing by a fixed local factor on a small compact interval. The resulting linear map to continuous functions is continuous. Away from active points, $\phi_i/z\to0$ and $H/z$ is bounded on arbitrary compact sets, with these removable values understood.

In the specified ordering $H>0$ and $s=z/H$ is a positive infinitesimal. To see this without presupposing a real field map, fix a rational $\varepsilon>0$. On the real locus $H>0,\ z>0,\ z/H\ge\varepsilon$, one eventually has $\phi_i<z$: use $\phi_i/H<\varepsilon$ on neighborhoods of active points and $|\phi_i/z|<1$ on the complement. If $z/H\ge\varepsilon$ held in the ordered $K$, those three inequalities together with $\phi_i>z$ would have a real solution by transfer to real closed fields, a contradiction. Denominators may be required nonzero. In particular at least one active zero exists (otherwise $|\phi_i/z|<1$ where $z\ne0$), and $s$ is transcendental over $\Q$.

\begin{lemma}\label{anti:glue}
Suppose rational functions $X,Y,T$ on $\PP^1(\R)$ admit the following local description: after simultaneous meromorphic rescaling, the triple is continuous, its first two entries never both vanish, and at each point the scalar equation $X\lambda+Y\mu=T$ has a solution with both coefficients strictly positive. Then the equation admits rational-function coefficients $\lambda,\mu\in\Q(t)$ strictly positive and regular on $\PP^1(\R)$.
\end{lemma}
\begin{proof}
Extend each positive solution locally by fixing one coordinate and solving using a nonzero row entry. A continuous partition of unity gives positive continuous coefficients, with positive minima by compactness. The local equations agree wherever both unscaled evaluations are defined, hence everywhere on overlaps by continuity. The rational circle coordinates $2t/(1+t^2)$ and $(1-t^2)/(1+t^2)$ separate projective points; Stone--Weierstrass and rational approximation of real polynomial coefficients give uniform rational approximants $L,M$ regular on the circle. Correct them by
\[
 (\lambda,\mu)=(L,M)+\frac{T-XL-YM}{X^2+Y^2}(X,Y).
\]
The formula is invariant under simultaneous local rescaling. It extends there without a pole, and is the orthogonal projection of the approximant onto the local solution line. The corrected error is therefore no larger than the original error, so both coordinates remain strictly positive for accurate approximants.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{anti:main}]
For each $n$ use Lemma~\ref{anti:five} on a fresh high block to obtain five equal squares $h-z$. At each active point, $(h/H)(r)>0$ by the common signs and convexity. Choose disjoint compact neighborhoods, whose interiors cover the active points, so that throughout their union $I$ one has $h/H>c>0$ and $|z/H|<c/2$. On the closed complement of their interiors, $H/z$ is bounded. Choose a rational $0<a<1/n$ with $|aH/z|<1/2$ on that complement. A later block yields five squares $l-z$ such that $|l/H|<a/2$ on $I$ and $|l/z|<1/2$ on the complement; the bounds hold for every sufficiently late convex average.

Set $X=h-z,\ Y=l-z,\ T=aH-z$. On $I$, divide by $H$. There $X/H>0$, and whenever $T/H\le0$ one has $z/H\ge a$ and $Y/H<0$. On the complement, divide by $z$: both $T/z$ and $Y/z$ are strictly negative. These inequalities give a solution with both coefficients strictly positive in every chart, including when $T$ vanishes. Lemma~\ref{anti:glue} gives rational positive coefficients. Each is a sum of at most five squares in $\Q(t)$ by Pourchet's theorem \cite{anti-pourchet}. Apply their square summands as scalar coefficients to the two sets of five disjoint vectors. This yields one actual vector of norm $aH-z$; all stages are disjoint from one another and the original anchor.

After dividing the entire rescaled form by $H$, the anchor and these vectors have norms $s$ and $a_n-s$, with positive rational $a_n\to0$. Their $\Q(s)$ finite--cofinite chart embeds in the full $K$-source: send finite sides to their scalar spans and cofinite sides to the ambient perpendiculars of those spans. Each selected line splits in its own finite positive support block. Binary operations can thus be checked in a common finite coordinate block, with the remaining tail full or empty as appropriate. But the anchored affine obstruction \cite[Thm.~1.2]{src-affine}, at $s=0^+$, excludes an ordinary embedding of this chart in a $\sigma$-complete orthomodular lattice.
\end{proof}

\section{Two limiting directions and arithmetic contact}\label{anti:application}
Here the field has the ordering $t=0^+$. Limits of polynomials mean coefficientwise limits; their coefficients may be arbitrary real numbers.
\begin{theorem}\label{anti:clusters}
Let an axis of norm $t$ and two disjoint quadratic-weight sequences be given, with respective limits $g_1=bt^2-t,\ g_2=a-t$, where $a,b>0$. If $ab<1$, or if $ab=1$ and $a$ is algebraic, $\FC(V)$ cannot embed in an abstract $\sigma$-complete orthomodular lattice.
\end{theorem}
\begin{proof}
At contact, $a^2g_1+t^2g_2=-t(t-a)^2$. Let $P$ be the rational minimal polynomial of $a$. Multiply by $[P/(t-a)]^2$ to obtain $-tP^2$, the negative of the square of the old anchor $PB$. Approximate the real coefficients of the two polynomial square multipliers by rationals and approximate $g_1,g_2$ on fresh axes. The resulting conic sums converge to $-tP^2$ within a fixed rational space of bounded-degree polynomials and avoid each prescribed finite deletion. Apply Theorem~\ref{anti:main}.

Suppose $ab<1$. Use the real algebra $\mathcal R$ of functions $p/(1+t^2)^m$, $\deg p\le2m$. In it put
\[
 f_1=\frac{bt-1}{1+t^2},\qquad f_2=\frac{t(a-t)}{1+t^2}.
\]
Some $f_j$ is negative at every projective point: $f_1<0$ for $t<1/b$, $f_2<0$ for $t>a$, and $f_2(\infty)=-1$. There are $r_j\in\mathcal R$ with $\sum r_j f_j=1$. Indeed let $p_2=c-t^2$, choosing $c$ so that $(at-t^2)p_2=(1+t^2)^2$ at $t=1/b$; here $at-t^2\ne0$. The quotient $p_1=[(1+t^2)^2-(at-t^2)p_2]/(bt-1)$ is a polynomial of degree at most two, since the leading quartic terms cancel. Take $r_j=p_j/(1+t^2)$.

A continuous positive pair solving $\sum L_j f_j=-1$ exists by the local and partition argument of Lemma~\ref{anti:glue}. Approximate this pair uniformly by $p_j'\in\mathcal R$; the correction $p_j'+r_j(-1-\sum_i p_i'f_i)$ gives an exact strictly positive pair $L_j\in\mathcal R$. Here it matters that the corrected denominators are powers of $1+t^2$, not polynomials depending on possibly transcendental parameters. Multiplying the equation by $t$ gives
\[
 -t=\frac{L_1}{1+t^2}g_1+\frac{L_2}{1+t^2}t^2g_2 .
\]
Each positive multiplier $L_j/(1+t^2)$ is a sum of two squares in $\mathcal R$: multiply numerator and denominator by $1+t^2$ if necessary to get an even denominator power, then factor the positive real polynomial numerator as a sum of two polynomial squares of at most half its degree. Approximate the real numerator coefficients by rationals and the limiting weights by old ones on fresh axes. The approximating quadratic values all belong to one rational function space of finite dimension: the pole denominator is a fixed power of $1+t^2$ and numerator degrees are bounded. Thus $-t$ lies in every closed tail cone in this section, and Theorem~\ref{anti:main} applies.
\end{proof}

\begin{corollary}\label{anti:sharp}
Take precisely the anchor $t$ and the two lists $x_n-t+b_nt^2$, $a_n-t+x_nt^2$, where $x_n>0$ are rationals tending to zero and rational $a_n\ge a>0$, $b_n\ge b>0$ converge to $a,b$. The following are equivalent:
\begin{enumerate}\item the finite--cofinite lattice embeds in an abstract $\sigma$-complete orthomodular lattice;
\item it embeds in a real Hilbert subspace lattice;
\item $ab>1$, or $ab=1$ and $a$ is transcendental.
\end{enumerate}
\end{corollary}
\begin{proof}
Theorem~\ref{anti:clusters} gives the necessary condition. If $ab>1$, any transcendental $r\in(1/b,a)$ gives positive evaluations at $t=r$. At transcendental contact use $r=a$: the small $x_n$ terms make both lists strictly positive. Scalar extension followed by Hilbert completion gives the embedding on finite sides and ambient perpendiculars, as in the finite-block verification above.
\end{proof}
For the canonical example the original coordinate cones, excluding the anchor, do not even approach $-t$. In a conic sum approximating $-t$ the coefficients would have total tending to one by the linear coefficient, whereas the sum of constant and quadratic coefficients is at least $\min(a,b)$ times that total. The bounded-degree twists of old vectors in Theorem~\ref{anti:clusters} overcome precisely this obstacle. Neither the antipodal criterion nor the last corollary asserts a converse for general rank-three families.

%% file: sections/18-mixed.tex
\section{Mixed rational contact: the source and the second axis}
Work over the rational function field $K=\Q(t)$, ordered by eventual sign at $+\infty$. An algebraic orthogonal sum contains only finite-support vectors; write $Q$ for the quadratic form, $(\, ,\,)$ for its symmetric bilinear form and $Kx$ for the line of $x\ne0$. For a positive definite space $V$, let $\FC(V)$ be its finite-dimensional subspaces together with their internal perpendiculars. Embeddings below preserve the bounds, binary meets and joins, and orthocomplement. Images of lines need not be atoms.
\begin{theorem}\label{mixed:main}
Let $V$ have orthogonal basis $e_-,e_+,E_1,E_2,\ldots$, with squared norms
\[
         Q(e_-)=t^2-t,\qquad Q(e_+)=t^2+2t,\qquad Q(E_n)=t^2-n .
\]
Then $\FC(V)$ does not embed in any $\sigma$-complete orthomodular lattice.
\end{theorem}
All these coefficients are positive in the specified field order. For each real transcendental $r$, some head coefficient is positive at $r$, whereas all sufficiently late tail coefficients are negative there. Thus there is no common-sign real specialization. The classical Hilbert target and the abstract target are distinct questions \cite{src-fc,src-affine}.

No nonzero vector has a squared norm nonnegative at all real arguments where it is defined. To see this, take the lowest $t$-valuation of the nonzero terms of its squared norm. For an even lowest valuation the leading terms come from the tail and have strictly negative sum. For an odd lowest valuation they come from the head; their sum has the form $-u^2+2v^2$, nonzero for $(u,v)\in\Q^2\setminus\{0\}$. The resulting norm then changes sign across zero. There is not even an infinite orthogonal family of one nonzero squared norm $h$: choose a large transcendental $r$ with $h(r)>0$. The specialized form has finite positive index, bounding the size of every orthogonal $h$-family by specializing its Gram matrix. Neither argument requires disjoint supports.

With one extra copy of the minus axis, $2Q(e_-)+Q(e_+)=3t^2$ is an actual squared norm; with one extra plus axis, $4Q(e_-)+2Q(e_+)=6t^2$ is one. Dividing the vector by $t$ gives a constant norm $h$, and normalizing by $h$ gives the old subchart over $\Q(s')$, $s'=t^2$, with weights $1,(s'-n)/h$. This affine chart has no common real sign and is excluded by \cite[Thm.~1.1]{src-affine}. The inclusion into the full source takes finite sides to scalar spans and cofinite sides to their ambient perpendiculars; preservation reduces to each finite coordinate block. Nonembedding after enlargement does not imply Theorem~\ref{mixed:main}. We work throughout the proof in the original $K$ and use each exceptional axis exactly once.

\section{An interpolation between two Gram matrices}
Set $z=1/t$, $s=z^2$, and multiply the whole form by $z^2$ without changing perpendicularity or $\FC(V)$. The two head norms become $1-z,1+2z$ and the tail norm at $n$ is $1-ns$. On the rational span of the tail write
\[
       Q_0(x)=\sum_n n x_n^2,\qquad Q_1(x)=\sum_n x_n^2 .
\]
Thus the new quadratic form on these vectors is $Q_1-sQ_0$. Fix
\[
                       d_0=\frac z{1+z^2},\qquad B=d_0e_- .
\]
In particular $Q(B)$ refers hereafter to the rescaled form.

Choose increasing, sufficiently separated centers $m_i=2l_i^2$ with $l_i$ odd. At each center reserve $120$ disjoint pairs $m_i\pm d$ with distinct positive multiples $d$ of $8$, all indices positive and distinct across centers. For example one may use $d=8,16,\ldots,960$ and successive centers more than $1920$ apart. Each pair gives the vector $(E_{m_i-d}+E_{m_i+d})/(2l_i)$ with $Q_0=1$, $Q_1=h_i=1/m_i$. These high coordinates are $2\bmod 8$. Choose distinct $n_i\equiv1\bmod8$ with $n_i>2m_i$; use $c_i=E_{n_i}$ for the chart and write $g_i=1-n_i s$. A center $m=2L^2$, $L$ even and arbitrarily large, analogously supplies any prescribed finite number of disjoint low units at level $\eta=1/m$, using indices $0\bmod8$. All units in disjoint pairs are perpendicular for both forms. Low centers may be chosen afresh in each finite construction.
\begin{lemma}\label{mixed:score}
Given $r\le3$ and arbitrary scores $a_{il}\in\Q$ ($i\ge1$, $1\le l\le r$), there are old vectors $p_{il}$ perpendicular to the entire chart and satisfying
\[
 (p_{il},p_{jk})=\delta_{ij}\delta_{lk}g_i,\qquad (B,p_{il})=Q(B)a_{il}.
\]
\end{lemma}
\begin{proof}
First take a finite prefix of $d$ slots, stacking the $a_{il}$ in a column $a$ and repeating $g_i,n_i,h_i$ for each slot belonging to index $i$. Put $D=\diag(n_i)$, $C=3$, and $G_\rho=D+\rho aa^{\mathsf T}$. Choose a rational $\varepsilon>0$ sufficiently small that
\[
               G_\rho-\diag(1/h_i)>0 \qquad (\rho=C,-\varepsilon)
\]
in positive-definite matrix order. This holds at $\rho=0$ by the strict choice $n_i>2m_i$; the score sizes and the prefix length are unrestricted.

We need five disjoint copies for each of the two endpoint Grams
\[
                  R_\rho=I-sG_\rho=\diag(g_i)-\rho s aa^{\mathsf T}.
\]
For a small available common $\eta>0$, decompose $I-\eta G_\rho=\sum_j L_j(\eta)$ by rational $LDL^{\mathsf T}$ into positive rank-one pivot terms. They depend continuously on $\eta$ near zero and $L_j(0)$ has just its $(j,j)$ entry equal to $1$. On four high units at the level $h_i$ of slot $j$, realize $Q_0$-Gram $L_j/(h_i-\eta)$: express the positive rational pivot as four rational squares. The residual
\[
                 G_\rho-\sum_j L_j/(h_i-\eta)
\]
is positive definite for small enough $\eta$, by its limit at zero (in this sum $i$ is the index of slot $j$). Realize the residual on $4d$ low units by rational $LDL^{\mathsf T}$ and four squares per pivot. The $Q_0$-Gram is now $G_\rho$ and the $Q_1$-Gram is $\eta G_\rho+\sum_j L_j=I$. All ten copies use disjoint units; per chart index their high-unit demand is at most $10\cdot3\cdot4=120$. This is the affine Gram construction of \cite[Sect.~2]{src-affine} with a second, slightly negative, endpoint.

For a rational $k$ put $H_k=d_0(e_-+k e_+)$. We always have $(B,H_k)=Q(B)$. Its squared norm is $s r_k(z)$, where
\[
 r_k(z)=\frac{(1+k^2)+(2k^2-1)z}{(1+z^2)^2}.
\]
Choose $|k^2-\tfrac12|<\min(\varepsilon/4,1/4)$. On the entire real line the difference between $r_k$ and $\tfrac32/(1+z^2)^2$ has modulus at most $2|k^2-\tfrac12|$. Hence $-\varepsilon<r_k<C$. Set
\[
       \lambda=(r_k+\varepsilon)/(C+\varepsilon),\qquad
       \mu=(C-r_k)/(C+\varepsilon).
\]
These positive rational functions sum to $1$ and satisfy $C\lambda-\varepsilon\mu=r_k$. By Pourchet's theorem \cite{anti-pourchet}, each is a sum of at most five squares in $\Q(z)$ (clear a square denominator and apply the polynomial theorem). With these scalar square summands combine the five copies of each endpoint, slot by slot. The resulting tuple $y_j$ has Gram $\diag(g_i)-sr_k aa^{\mathsf T}$. Consequently $y_j+a_j H_k$ has the desired diagonal Gram and scores.

For coherent prefixes, include $B$ when matching a previous tuple to the corresponding part of a longer one. Their Grams coincide exactly. After the earlier entries are matched, the difference of the next two equal-norm vectors is perpendicular to every matched entry. If the difference is nonzero, reflection across its perpendicular carries the new vector to the old; the source form is anisotropic. If it vanishes use the identity. All differences are perpendicular to the chart, so each reflection fixes the chart. Only $B$ and previously matched entries must be fixed: neither $e_+$ nor $H_k$ is fixed in this construction. Thus $k$ and $\varepsilon$ may change with each prefix. The stabilized vectors form the required countable family, without taking an infinite vector sum.
\end{proof}

\section{Two projections in the abstract target}
Suppose $j$ is an embedding. Write $\hh x=j(Kx)$ for $x\ne0$, put $\hh0=0$, and set $b=\hh B$, $D=\bigvee_i\hh c_i$, $E=D\vee b$. All infinite joins are taken in the target. We give the two projections of \cite[Sect.~3]{src-affine} to specify exactly which properties of the new scores are needed. The Sasaki projection $\pi_p v=p\wedge(v\vee p^\perp)$ preserves existing joins, and $\pi_p v\perp w$ iff $v\perp\pi_p w$. For $p\le q$, $\pi_p\pi_q=\pi_p$, by $\pi_qv\vee q^\perp=v\vee q^\perp$. If $x=y+v$ in an old finite plane with $\hh y\le p$ and $\hh v\perp p$, then $\pi_p\hh x=\hh y$: joining with $p^\perp$ gives both inclusions by $x=y+v$, $y=x-v$, and one meets back with $p$.
\begin{lemma}\label{mixed:stagger}
For $u_i=c_i/g_i$ one has $\bigvee_{i\ge1}\hh{u_i-u_{i+1}}=D$.
\end{lemma}
\begin{proof}
On $X=\bigoplus_i\Q c_i$ let $U_0,U_1$ respectively require equal coefficients on successive disjoint pairs starting at index $1$ or at $2$ (index $1$ is free for $U_1$). Their intersection is zero by finite support. Put $J(U)=\bigvee_{x\in U}\hh x$. For each $k$, extend from the algebraic direct sum $U_0\oplus U_1$ a rational functional $a$ zero on $U_0$ and equal to the $k$th coordinate on $U_1$. Obtain $p_i$ with these scores by Lemma~\ref{mixed:score}, and for $\Delta=\bigvee_i\hh{c_i+p_i}$ set $\Psi=\pi_E\pi_\Delta$. For rational $x=\sum x_ic_i$, split $x$ by taking the half sum and half difference with $\sum x_i p_i$, then drop its part $\sum x_i p_i-a(x)B$ perpendicular to $E$. The old splitting rule gives
\[
                         \Psi\hh x=\hh{x+a(x)B}.
\]
The horizontal map $L=\pi_D\Psi=\pi_D\pi_\Delta$ on $[0,D]$ is self-adjoint for orthogonality. It reflects zero: $D\wedge\Delta^\perp=0$ since the projections of the diagonals onto $D$ generate $D$. Also $\Delta\wedge D^\perp=0$, since a subgrade there is perpendicular both to $c_i$ and to $c_i-p_i$ for each $i$, thus to $p_i$ and to all of $\Delta$. These two meets give zero reflection for the successive projections.

The map $L$ fixes the rational old lines of $X$ and preserves their joins. For $Y=J(U_0)\wedge J(U_1)$ we have $LY\le Y$. If $v=Y\wedge(LY)^\perp$, then $Lv\perp Y$ by adjunction but $Lv\le Y$. Thus $v=0$ and orthomodularity gives $LY=Y$. From $U_0$ one has $\Psi Y\le D$, hence $\Psi Y=Y$. From $U_1$ one has $\Psi Y\le D_{\ne k}\vee\hh{c_k+B}$ with $D_{\ne k}=\bigvee_{i\ne k}\hh c_i$. This meets $D=D_{\ne k}\vee\hh c_k$ in just $D_{\ne k}$: cancel the common perpendicular summand in its commuting interval, where the residual old lines have zero meet. Thus $Y\perp\hh c_k$ for every $k$ and $Y=0$.

In each paired plane $c_i+c_{i+1}$ is perpendicular to $u_i-u_{i+1}$ and their lines span the plane. The two corresponding joins over a disjoint pairing are relative perpendiculars in $D$; include the free singleton on the equal-coefficient side for $U_1$. Indeed they are orthogonal and their join is $D$. Since the two equal-coefficient grades meet in zero, their relative perpendiculars together generate $D$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{mixed:main}]
Use three simultaneous scores $1,n_i,0$. Put
\[
 \alpha=\frac2{2+s^2},\qquad \beta=-s\alpha,\qquad \gamma=-\frac{s^2}{2+s^2},\qquad
 w_i=\frac{\alpha p_{i1}+\beta p_{i2}+\gamma p_{i3}}{g_i}.
\]
Since $\alpha^2+\beta^2+\gamma^2=1$, the $w_i$ are mutually orthogonal, orthogonal to all $u_j$, and of squared norm $1/g_i$, the squared norm of $u_i$. The key equality is
\[
          (B,w_i)=Q(B)(\alpha+n_i\beta)/g_i=Q(B)\alpha .
\]
Thus $w_i-\alpha B$ is perpendicular to $B$ and to the chart. Put $\Delta'=\bigvee_i\hh{u_i+w_i}$. On a finite sum $u=\sum v_i u_i$ with $v_i\in K$, first split along the half sum and difference with $\sum v_iw_i$, then project to $E$. This yields
\[
               \pi_E\pi_{\Delta'}\hh u=\hh{u+\alpha(\sum_i v_i)B}.
\]
The map fixes all the adjacent difference lines, hence fixes $D$ by Lemma~\ref{mixed:stagger} and preservation of joins. Yet it sends $\hh u_i$ to $\hh{u_i+\alpha B}$, which is not below $D$: that old line is not perpendicular to $B$, whereas $D\perp b$. This contradicts monotonicity.
\end{proof}
The construction so far treats the given single-copy space directly, refining the one-axis affine method of \cite{src-bank,src-affine}. The proof uses neither the existence of a globally nonnegative old squared norm nor a real scalar action on the target.

\section{Virtual coefficients and mixed rational contact}
Here the finite head need not supply an actual vector of a nonnegative norm. Given a finite-dimensional rational subspace $W\subset K$ and a finite coordinate set $F$, write
\[
 C_F(W)=\operatorname{cone}_{\Q_{\ge0}}
 \{Q(v):Q(v)\in W,\ \operatorname{supp}(v)\cap F=\varnothing\}.
\]
Closure is Euclidean in $W\otimes_\Q\R$. This is the cone of values \emph{in the section} before closure; a section of a closed unrestricted cone is not substituted.

\begin{theorem}\label{mixed:virtual}
Let $V$ be a countably infinite positive diagonal space over any ordered $\Q(t)$. Suppose that $A>0$ in this ordering, $A\in W$, and $-A\in\overline{C_F(W)}$ for every finite $F$, with $W$ fixed. Let $q_1,\ldots,q_m$ be squared norms of distinct basis axes. Suppose that for real $d_1=1,d_2,\ldots,d_m$ one has
\[
                \sum_{j=1}^m d_j^2 q_j(r)/A(r)\ \ge 0
\]
at every real argument where all displayed fractions are regular. Then $\FC(V)$ has no embedding in a $\sigma$-complete orthomodular lattice.
\end{theorem}
Unlike the obstruction in \cite[Thm.~1.1]{src-anti}, $A$ need not itself be an original squared norm. The following proof uses the \emph{construction before the last invocation of the anchor} in that reference. We specify what is taken from it and where.

\begin{proof}
Choose the head as part of every deletion. The tail extraction in \cite[Sects.~2--3, proof of Thm.~1.1]{src-anti} gives $U,H\in K$ positive in the source ordering, $Z=A/U$, and countably many disjoint original vectors perpendicular to the head whose squared norms in the form divided by $U$ are $a_iH-Z$, with positive rational $a_i\to0$ and $s=Z/H>0$ infinitesimal. For clarity, the inputs of that construction are disjoint packets approaching $-A$ within $W$, not a vector of square $A$: for a rational basis $w_j$ one takes $U=1+\sum w_j^2$, normalizes the packet values $v_i$ to profiles $(v_i+A)/U$, and produces five exact equal norms from convex averages. At the finitely many real zeros of $Z$, the orders and signs of these profiles select $H$. Positive rational-function gluing followed by five-square extraction gives the old norms $a_iH-Z$. Only after these vectors have been obtained does the cited proof place a vector of norm $Z$ next to them. We do \emph{not} take that final step. This is the only invocation of the antipodal construction in the mixed-contact proof; the proof of Theorem~\ref{mixed:main} is independent of it.

Divide now by $UH$ in the original form. The new head weights $b_j=q_j/(UH)$ satisfy $b_j/s=q_j/A$. The actual tail weights are $a_i-s$. We detail the small change to the reserves used above, since these rational $a_i$ are not prescribed integers. More generally write tail weights as $A_i-B_i s$, $A_i,B_i\in\Q_{>0}$, with $\inf A_i/B_i=0$. Split a sequence of slopes tending to zero into three disjoint pools, for the chart, high units and low units. On tail rational coordinates use the coefficient and intercept forms $Q_0(x)=\sum B_ix_i^2$, $Q_1(x)=\sum A_ix_i^2$. Four disjoint groups of five axes each having slopes on both sides of a rational level $h$ give one $Q_0$-unit with $Q_1=h$ by \cite[Lem.~2.1]{src-affine}: Meyer supplies a rational zero of $Q_1-hQ_0$ on each group, and its four positive $Q_0$-values $b_l$ allow a further Meyer normalization $\sum b_l y_l^2=z_0^2$, with $z_0\ne0$.

For each chart index reserve $120$ such high units at a level $h_i$ by first choosing $480$ fresh above-candidates, choosing $h_i$ below their slopes, and completing each group of five with four fresh below-candidates. Next pick a chart axis with $A_i/B_i<h_i/2$ (relabel the chosen subsequence). From the low pool any finite number of units at an arbitrarily small common level $\eta$ is available by the same above-first choice. No reservation uses future chart coordinates. Use the proof of Lemma~\ref{mixed:score}, with $I,D$ replaced by $D_1=\diag(A_i)$ and $D_0=\diag(B_i)$, respectively. More precisely, $G_\rho=D_0+\rho aa^{\mathsf T}$ and the pivots of $D_1-\eta G_\rho$ tend to $A_i e_j e_j^{\mathsf T}$ for slot $j$. The strict inequality $G_\rho-\diag(A_i/h_i)>0$ holds for a fixed positive $\rho=C$ and for $\rho=-\varepsilon$ with a small prefix-dependent $\varepsilon>0$. Hence five disjoint exact copies of each endpoint $D_1-sG_\rho$ are available.

Put $f_j=q_j/A$ and $\theta=(1+\sum f_j^2)^{-1}$. Each rational function $\theta^2 f_j$ is bounded on the real line and extends continuously across real poles and infinity. The nonnegative function $r_d=\theta^2\sum d_j^2f_j$ is therefore bounded on the projective line. Fix rational $C>1+\sup r_d$. With $k_1=1$, choose all other $k_j$ rational such that
\[
 \sum_j |k_j^2-d_j^2|\ \|\theta^2 f_j\|_\infty < \min(\varepsilon/2,1/2).
\]
For $r_k=\theta^2\sum k_j^2 f_j$ we have $-\varepsilon<r_k<C$ everywhere. The two positive rational-function coefficients of Lemma~\ref{mixed:score} thus mix the endpoints exactly, in $K$, to $\diag(g_i)-sr_k aa^{\mathsf T}$, $g_i=A_i-B_i s$. Write $e_j$ for the original head axes. In the form divided by $UH$, the protected vector $B=\theta e_1$ and $H_k=\theta\sum k_j e_j$ satisfy $Q(H_k)=sr_k$ and $(B,H_k)=Q(B)$. Adding $a_lH_k$ in slot $l$ and stabilizing prefixes as in Lemma~\ref{mixed:score} gives the exact old chart and scores; the real numbers $d_j$ do not act on the target.

Lemma~\ref{mixed:stagger} uses just these scores and $u_i=c_i/g_i$, so applies without change. In the last projection use the three scores $A_i,B_i,0$ in place of $1,n_i,0$. Then $\alpha A_i+\beta B_i=\alpha g_i$, giving the same constant head component and the same contradiction.
\end{proof}

\begin{theorem}\label{mixed:contacts}
Consider a countable list of quadratic weights in $\Q[t]$ with positive leading coefficients, positive in a specified ordering of $K$. Suppose their bounded open negative intervals are nonempty, their closures have common intersection $\{c\}$ for $c\in\Q$, and two of the quadratics vanish at $c$ with opposite derivatives. If no real transcendental argument gives a common strict sign, $\FC(V)$ does not embed in an abstract $\sigma$-complete orthomodular lattice. Conversely, a common strict sign gives a real Hilbert representation.
\end{theorem}
\begin{proof}
Every finite deletion leaves negative intervals extending arbitrarily far in both directions: the deleted polynomials are positive for large absolute arguments, while some surviving polynomial must be negative at every sufficiently large positive or negative transcendental argument. All these intervals have $c$ in their closures. Normalize the quadratics to monic for cone calculations only, writing their roots as $l_i<r_i$. If $l_i\to-\infty$ and $r_i\to+\infty$ simultaneously, $(t-l_i)(t-r_i)/(|l_i|r_i)\to-1$. Replace the positive normalization factors by accurate positive rationals. Otherwise choose one subsequence with $l_i\to-\infty$, $r_i\to b\ge c$ and another with $r_i\to+\infty$, $l_i\to a\le c$. Such finite endpoint limits exist after passing to subsequences: an opposite unbounded subsequence would give the simultaneous case. Normalizing by $|l_i|$ or $r_i$, respectively, gives $t-b$ and $a-t$ in the closed cone in $\Q[t]_{\le2}$ after any finite deletion. If $a<b$ their sum yields a negative constant and then $-1$. For $a=b=c$ both $x=t-c$ and $-x$ lie in every closed cone.

In each case $-x^2$ lies in every $\overline{C_F(\Q[t]_{\le4})}$. From $-1$ multiply every witness by the square $x^2$; from $\pm x$ write $-x^2=x[((1-x)/2)^2-((1+x)/2)^2]$. Multiplication of a conic witness by a rational polynomial square is legitimate on each underlying old vector, with no change of support, and is continuous on bounded-degree coefficient spaces. Now write the two head quadratics as $A_jx^2+B_jx$, $A_j>0$, $B_1B_2<0$. Taking $d_1=1$, $d_2=\sqrt{-B_1/B_2}$ gives $(q_1+d_2^2q_2)/x^2=A_1+d_2^2 A_2>0$. Apply Theorem~\ref{mixed:virtual} with $A=x^2$. A common real sign in the converse direction gives the Hilbert embedding by scalar extension along that real field injection, changing the overall sign if necessary; finite spans and ambient perpendiculars preserve the required lattice structure.
\end{proof}
This proves the rational, opposite-slope case even for an anisotropic rational residue form. It does not answer the remaining algebraic-contact case where all weights are negative in the same one-sided germ, nor the general specialization question over $\Q(t)$.

%% file: sections/13-constant.tex
\section{Constant-coordinate equality for orthogonal representations}
For the mean-extension input we reproduce the block argument from \cite[Theorem~1.3]{src-bstar} using only the orthogonal-representation axioms. Write \(\ell(v)=Kv\), with \(\ell(0)=0\).

\begin{lemma}\label{fc:lem:constant}
If \((v_n)\) is orthogonal of common nonzero squared norm \(q\) in the source of an orthogonal representation \(m\), then \(\bigvee_{n,k} m(\ell(v_n-v_k))=\bigvee_n m(\ell(v_n))\).
\end{lemma}
\begin{proof}
For an infinite set \(A\) of indices let \(D_A,X_A\) denote the respective axis and difference joins and \(z_A=D_A\wedge X_A'\). For disjoint infinite blocks \(A_1,\ldots,A_s\), enumerate their axes as \(v_{k,i}\). In \(T=\Q^s\), a vector \(x\) is copied as \(x(i)=\sum_k x_k v_{k,i}\). For a rational subspace \(F\le T\) define
\[
 F^\infty=\bigvee_i m(\operatorname{span}_K\{x(i):x\in F\}),\qquad
 X(F)=\bigvee_{i,j}m(\operatorname{span}_K\{x(i)-x(j):x\in F\}).
\]
Both preserve finite joins by finite spans; \(F^\infty,(F^\perp)^\infty\) split \(T^\infty\) orthogonally. Multiplication of the finite dot product by \(q\) changes no orthogonality, so no square root in \(K\) is required. Also \(X(F)\le F^\infty\) and \(X(T)=X(F)\vee X(F^\perp)\). Therefore every \(F^\infty\) commutes with \(Z=T^\infty\wedge X(T)'\). The coordinate \(z_T(F)=F^\infty\wedge Z=F^\infty\wedge X(F)'\) is a bounded ortholattice homomorphism into \([0,Z]\).

For any nonempty \(J\subseteq\{1,\ldots,s\}\), the \(z_T\) of the rational indicator line \(\Q\mathbf1_J\) is \(z_{\bigcup_{k\in J}A_k}\). Indeed, in the coordinate span \(T_J\), every cross-block difference is a within-block difference plus a same-index difference. The same-index differences span the copies of \(G=T_J\cap\mathbf1_J^\perp\). Thus the total difference join is \(X(T_J)\vee G^\infty\). Taking the perpendicular coordinate to \(G^\infty\) and using \(X(T_J)=X(G)\vee X(\Q\mathbf1_J)\) proves the identity.

Suppose \(A=P\sqcup Q_1\sqcup Q_2\), with each block and \(L=\N_0\setminus A\) infinite, and put \(Q=Q_1\sqcup Q_2\). Use the coarse blocks \((P,Q,L)\) and the fine blocks \((P,Q_1,Q_2,L)\), writing \(z_3(x)\), \(z_4(x)\) for the corresponding image lines. The fine-coordinate vector \((1,-1,-1,0)\) is the difference of each of the pairs
\[
 ((1,0,0,0),(0,1,1,0)),\qquad
 ((1,0,0,1),(0,1,1,1)).
\]
Its image \(b\) is therefore below both \(z_P\vee z_Q\) and \(z_{P\cup L}\vee z_{Q\cup L}\). In coarse coordinates these joins are respectively perpendicular to \(z_3(0,0,1)\) and \(z_3(1,1,-1)\). Their two perpendicular directions span \((1,1,0)\) by addition, giving \(b\perp z_A\). Now
\((1,1,1,0)=-3(1,-1,-1,0)+2(2,-1,-1,0)\) in fine coordinates, and \((2,-1,-1,0)\perp(1,1,1,0)\). Hence \(z_A\le b\vee z_4(2,-1,-1,0)\le z_A'\), so \(z_A=0\). If the complement of \(A\) is finite (including the case of the whole list), split \(A\) into two infinite parts. Both have zero residual by the infinite-complement case. The two-block homomorphism gives \(z_A\le z_{A_1}\vee z_{A_2}=0\). Orthomodularity now gives the equality of joins.
\end{proof}